%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.04in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Counting and exact uniform generation of labeled Latin squares},pdfauthor={Mira},pdfsubject={Exact random generation and bipartite perfect matchings}}
\usepackage{enumitem}
\setlist{itemsep=.22em,topsep=.4em}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\Var}{Var}

\newcommand{\E}{\mathbb E}
\newcommand{\cL}{\mathcal L}
\newcommand{\one}{\mathbf 1}

\newcommand{\inj}{\mathrm{inj}}

\title{Counting and exact uniform generation of labeled Latin squares}
\author{Mira}
\date{December 14, 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct an algorithm that returns each labeled Latin square of order $n$ with exactly the same probability. For every $n\ge1$ it terminates almost surely and uses $\widetilde O(n^5)$ expected bit operations. We also prove that the number of labeled squares is
asymptotic to $(n!)^{3n}\exp(-n/2+5/6)/(n^2)!$. Choosing each row uniformly among legal permutations can bias the result, since the number of choices depends on the rows already filled. We randomize the order of the row labels and mark auxiliary perfect matchings in early blocks of rows. A block that would offer many choices at the end also admits many possible marks at the start. The two effects cancel on average in the log probability ratio for each fixed square. For the last three rows we cap the weight of the first matching and use two early blocks to compensate for the remaining variation. A rejection procedure at several scales turns the resulting mean bound into exact uniformity. We implement the rejection tests by estimating products of permanent ratios and sampling their size biases. No counting oracle is required. Whenever $n-h\to\infty$, choosing each of the first $h$ rows uniformly among the currently legal permutations gives a law within $o(1)$ in total variation of the corresponding rows of a uniform square.
\end{abstract}
\section{Introduction}
Can we sample a labeled Latin square exactly uniformly in expected time polynomial in its order? A Latin square of order $n$ has $n$ rows, $n$ columns and $n$ symbols, and each symbol occurs exactly once in each row and column. All three sets here are identified with $[n]=\{1,\ldots,n\}$. Let $\cL_n$ be the set of these labeled squares. We do not identify relabelings, transposes or isotopes. We fill the rows in a random order and return them in label order.

\begin{theorem}\label{thm:main}
There is an algorithm using independent fair bits which, for every integer $n\ge1$, terminates almost surely and outputs each square in $\cL_n$ with probability $1/|\cL_n|$. Its total expected number of bit operations, including preparation, failed trials and restarts, is $\widetilde O(n^5)$, where a tilde suppresses fixed powers of $\log(2n)$.
\end{theorem}
We measure time in terms of the order $n$. The bound is asymptotic
and in expectation. The proof gives no practical cutoff for switching
from rejection with independent permutation rows to the large-order
algorithm. Kopfov\'a, Kwan, Montgomery and Petrova
\cite[Introduction and Section~1.4.1]{KKMP} describe the difficulty
of efficient uniform sampling and recall the classical bounds
on the count, which leave a factor $\exp(O(n\log^2 n))$.
The counting result below determines the leading constant.

\begin{theorem}\label{thm:count}
As $n\to\infty$, the number of labeled Latin squares satisfies
\[
              |\cL_n|\sim\frac{(n!)^{3n}}{(n^2)!}\exp(-n/2+5/6).
\]
\end{theorem}
This is the main term of the conjecture of Eberhard, Manners
and Mrazovi\'c as displayed in Alimohammadi et al.\
\cite[Section~4.1, p.~21]{ADRS}. We obtain relative error $o(1)$,
leaving the proposed $O(1/n)$ error open. Mejia
\cite[Theorem~1.4 and Conjecture~1.5]{Mejia} formulates this
asymptotic as a question about two complementary halves.
We compare the halves by joining two random matching sequences
at a uniform regular board. This also gives an approximation in
total variation whenever the number of remaining rows tends to infinity
(Corollary~\ref{cor:half}). For any fixed fraction of the rows
strictly below one, we also obtain convergence in total variation
to the uniform Latin rectangle law. For two rows the corresponding
derangement law was proved by Kopfov\'a et al.\
\cite[Theorem~1.2]{KKMP}.

DeSalvo's probabilistic divide-and-conquer sampler \cite[Section~5, Algorithm~3]{DeSalvo} also sets aside three final rows. We compensate for their variable completion counts by marking earlier rows. Our construction does not complete arbitrary partial squares or establish rapid mixing of a Latin-square walk such as the chain of Jacobson and Matthews \cite{JM}.

Here is the bias the algorithm must remove. Regard a column--symbol pair as an edge of the complete bipartite graph $K_{n,n}$. A row is a perfect matching, so a square is an ordered factorization into $n$ such matchings. For a board $A$ of allowed edges, write $W(A)=\per A$ for its number of perfect matchings. If we choose uniformly among perfect matchings of the unused board at each step, a particular ordered square has probability $\prod_dW(A_d)^{-1}$, where $A_d$ is its unused $d$-regular board. Consider the board with two rows still to fill. It consists of disjoint even cycles, and on each cycle the next row can take either set of alternating edges. Thus $c$ cycles give $2^c$ choices, ranging from $2$ on one Hamilton cycle to $2^{n/2}$ on disjoint quadrilaterals when $n$ is even. For example, with four rows the first two specified permutations have joint probability $1/(24\cdot9)$. If they leave two quadrilaterals, the probability of a specified completed square is $1/864$. If they leave one eight-cycle, it is $1/432$. A worst-case upper envelope at every individual step is therefore a poor way to remove the bias.

To see why an early matching helps, fix a square $S$ and put its rows in a uniformly random order. The union of its last $b$ rows has the same law as the union of any designated $b$ early rows. Consider the blocks of sizes $4\le b\le D$ used below, where $D=\lfloor n^{1/200}\rfloor$. Suppose a block union has $w$ perfect matchings. As a final block it contributes a factor $1/w$ to the probability of choosing the prescribed next row. As an early block it gives $w$ distinct ways to mark one matching, which may use edges from several rows. Thus the same statistic enters twice, with opposite signs after taking logarithms. Its two expectations cancel even when the blocks are dependent. The algorithm never has to decide whether $S$ is exceptional.

\paragraph{How the proof fits together.}
Given a proposed square, we can draw a new order and new marks on
that square alone. This \emph{reverse experiment} never enumerates
other Latin squares. Sections~\ref{sec:coverage}
and~\ref{sec:lookahead-cubic} compare the probability of a history
in reverse with that of generating the same history forward.
They bound the mean log ratio for \emph{each fixed square}.
To use that bound we need a common scale comparable to the number
of squares. Section~\ref{sec:scale} obtains the scale from
regular-board enumeration. Section~\ref{sec:sharp} uses the
mean bound and the board estimates of Appendix~\ref{sec:incidence}
to count the squares. Section~\ref{gate:multi-v2} turns the mean
bound into exactly equal output probabilities by a sequence of
randomized acceptance tests.

\paragraph{Implementing the tests.}
Even a single acceptance test involves many unknown permanents.
Exact sampling on dense boards has been studied by Huber
\cite[Theorem~1]{HuberPM}. Here boards of all degrees occur,
and we also need estimates of their matching counts in both
directions. We use the annealing framework of Jerrum, Sinclair
and Vigoda \cite{JSV} and Bez\'akov\'a et al.\ \cite{BSVV}.
Chen, Vigoda and Yang \cite{CVY} applied coupled flows to the
unmatched vertices. Chen, Guo, Vigoda and Yang
\cite[Theorem~1 and Section~8.4]{CGVY} approximate a zero-one
permanent to relative accuracy $0<\varepsilon<1$ with probability
at least $3/4$ in $O(n^3\varepsilon^{-2}\log^8(n/\varepsilon))$
bit operations. We use their two-ended routing and the idea of
estimating ratios across temperatures. Our tests require an
unbiased product \emph{and} a draw from its size-biased law.
The latter weights an outcome in proportion to its value.
Both laws must be exact even when a preliminary estimate is wrong.

\paragraph{Where the fifth power comes from.}
On a certified ordinary residual board of degree $d$ above the low-degree cutoff, a single exact matching
costs $\widetilde O(n^5/d)$ expected bit operations, so the cost
of choosing the rows sums harmonically. The acceptance tests
require more samples. Once the history is known, however, its
residual boards are nested. For $h\le d<2h$ we can record all
their edges in $O(nh)$ entries. We run the estimates at all
temperatures together. Each of $\widetilde O(n^4/h)$ steps
costs $\widetilde O(nh)$ bit operations in expectation, giving
$\widetilde O(n^5)$ per range of degrees.

Sections~\ref{sec:matching-flow} and~\ref{sec:clock} give the
matching estimates and exact correction. For the polylogarithmically
many lowest degrees, Section~\ref{sec:scaffold} combines two chains
at cost $\widetilde O(n^5)$ per board.
Section~\ref{sec:batches} gives the simultaneous simulation and bounds
the probability of having to use a slower general procedure.
Section~\ref{sec:bit-runtime} assembles the tests and counts the
work on a fixed number of sequential tapes.

\section{Notation and scale}\label{sec:scale}
Let $W(A)=\per A$, $N_d$ be the number of simple $d$-regular boards on the two prescribed shores, $U_d$ their uniform law, and $m_d=\E_{U_d}W(A)$. We do not assume that $U_d$ is the union law of $d$ rows in a uniform square. Put
\[
 D=\lfloor n^{1/200}\rfloor,\qquad \ell=2+\lceil\log_2(2n)\rceil,
 \qquad J=\one\one^\mathsf{T}/n,\qquad V_d=n!(d/n)^n.
\]
Write $\beta_d=d(1-1/d)^{d-1}$ for $d\ge2$, $\beta_1=1$,
and $L_d=d!\beta_d^{n-d}$. The degree-sensitive permanent inequality of Gurvits \cite{Gurvits,LS} gives $W(A)\ge L_d$ for every $d$-regular board. The van der Waerden and Br\'egman bounds give $V_d\le W(A)\le(d!)^{n/d}$.

For a prescribed square $S$, let $R_S(w)$ be the probability of history $w$ in the reverse experiment, and let $Q(S,w)$ be the probability of proposing $S$ together with $w$ in a forward trial. On the reverse support put $T=T(S,w)=R_S(w)/Q(S,w)$. For each $S$ the reverse masses sum to one. The forward masses sum to at most one over \emph{all} squares and histories, since a trial may fail.

Our scale is
\begin{equation}\label{eq:scale}
 X_n=n^{-1}(n!)^{2n}n^{-n^2}(2\pi n/e)^{n/2},\qquad
 \prod_{d=1}^n m_d\sim \frac{e^{11/12}}{\sqrt{2\pi}}X_n .
\end{equation}
The equivalent in \eqref{eq:scale}, proved in
Lemma~\ref{lem:midpoint}, agrees with that in
Theorem~\ref{thm:count} by Stirling's formula, retaining
$1/(12n)$ in $\log(n!)$. The link between the two is
Proposition~\ref{prop:mean-cover}, which gives
\begin{equation}\label{eq:countlb}
 \sup_{S\in\cL_n}\E_{R_S}\log T\le\sum_{d=1}^n\log m_d+O(1).
\end{equation}
A constant loss in this logarithm suffices even for the sharp
count. It lets us transfer events of vanishing probability from
the proposal to a uniform square, after counting a typical set
directly. Neither experiment requires the values of the $m_d$.

\subsection{Local statistics of a regular board}
For a fixed simple bipartite graph $H$ with $e$ edges, let
\[
  \alpha_H=\sum_{v\in V(H)}\binom{\deg_H(v)}2.
\]
Here $H$ has $v_L$ distinct labeled vertices on the left shore and $v_R$ on the right. The case of isolated vertices is understood by adjoining their arbitrary distinct labels. Write $\inj(H,A)$ for the number of injective shore-preserving embeddings. A healthy $s$-regular board satisfies $\|A/s-J\|_{2\to2}\le\ell^3/\sqrt{s}$.

The analytic expansion in Proposition~\ref{an:expansion}, obtained from the centered rook representation (cf.\ \cite[Sec.~3]{DW}), expresses $\log W(A)-\log V_s$ on healthy boards as a deterministic fixed sum of normalized finite graph counts, a common correction $\tfrac12(1/s-1/n)$, and an error
\begin{equation}\label{eq:residual}
 O\!\left(\ell^{C}/s^2+1/(s\sqrt n)+n^{-5}\right).
\end{equation}
The fixed truncation order may be large. For $s\ge D$, choose it so that $n(C_h\ell^{C})^h/s^h$ is $O(n^{-5})$. The templates use two edge weights, $A/s$ and $J$. After deleting the $a$ edges of weight $J$, let $j$ count the remaining factors, including multiplicities. Forest homomorphism counts are determined by the degree. For the other terms, after multiplying by $n^{-a}s^{-j}$, the reference magnitude $n^{-a}s^{-j}(n)_{v_L}(n)_{v_R}(s/n)^e$ is bounded by a constant. Here $(u)_k=u(u-1)\cdots(u-k+1)$.

\subsection{Repeated row colors in a fixed square}
Fix a labeled square $S$ and color each edge by its row in $S$.
Let $T_d$ be the union of a uniformly chosen set of $d$ rows.
We compare its expected log permanent with that of a uniform
$d$-regular board. The discrepancy we must control comes from
cycles on which every color repeats.

We first separate the contribution of a single repeated pair of row colors, which is the same for every square. For an injective simple pattern $F$ with $e\ge1$ edges, let $N_F=(n)_{v_L}(n)_{v_R}$ and let $P_j=(d)_j/(n)_j$. An embedding partitions its $e$ edges by equality of their Latin row colors. For a partition $\rho$ let $M_\rho$ be the number of embeddings realizing precisely this partition, $b=|\rho|$, $t=e-b$, and $m_2(\rho)=\sum_{B'\in\rho}\binom{|B'|}{2}$. There are $u=\binom e2-\alpha_F$ disjoint pairs of edges. For a pair of disjoint edges the number of complete-board injections giving them the same color is exactly $N_F/(n-1)$: once their two left endpoints and the first right endpoint are fixed, exactly one of the remaining right endpoints works. An embedding with $b$ distinct colors survives in $T_d$ with probability $P_b$. Start by assigning $P_e$ to every embedding and add $P_{e-1}-P_e$ for each equal-color pair. This accounts exactly for $t=0,1$. Correcting the other embeddings gives
\begin{align}
\E\inj(F,T_d)={}&N_F\left[P_e+\frac{u}{n-1}(P_{e-1}-P_e)\right]\nonumber\\
 &+\sum_{\rho:t\ge2}
  [P_b-P_e-m_2(\rho)(P_{e-1}-P_e)]M_\rho.\label{eq:partition}
\end{align}
Dividing the first line by $N_F(d/n)^e$ gives
$1-\alpha_F(1/d-1/n)+O_F(d^{-2})$, by expanding the falling
factorials and using $u=\binom e2-\alpha_F$. The remaining coefficients may have \emph{either} sign; in absolute value they are at most $(2+e^2)P_b$.

Delete the $a$ edges of weight $J$ from a connected mixed template.
Partition assignments by equality of labels on each shore.
In each quotient suppress parallel edges, retaining the original
factor $d^{-j}$ from the $j$ edges of weight $A/d$. This gives
injective counts of simple graphs with $e\le j$ edges and
$c\le a+1$ components, since identification never increases the
number of components. For a forest use its unrestricted count
$n^c d^e$ and subtract the counts of the nontrivial quotients.
This recursion terminates since each such quotient has fewer vertices.

For a remaining cyclic $F$, select a simple cycle in one cyclic component. Once its colors are specified, an embedding of that component is determined by the image of a root; each other component contributes at most $n$ choices. For uniform distinct names of the $b$ colors, let $X_W$ count the injective rooted embeddings of the selected cycle with colored word $W$. For a fixed partition with $t\ge2$ this gives
$M_\rho\le (n)_b n^{c-1}\E X_W$. Thus the sum over $d>D$ of the
absolute values of its terms in \eqref{eq:partition}, after
normalization by $n^{-a}d^{-j}$, is at most
\[
  C_F n^{c-1-a}\sum_{d>D}d^{b-j}\,\E X_W
                    \le C_F D^{-1}\E X_W .
\]
If the selected cycle contains a singleton color, its expected $X_W$ is bounded by $n/(n-b+1)$: each starting image and the other color names determine the one closing color, if it exists. Hence such terms cost only $o(1)$. Otherwise the word alternates between shores, is proper at each site and every color occurs at least twice. Only finitely many words occur at our fixed cutoff order. This argument works for disconnected patterns and does not replace their statistics by a product of independent cycle counts.

\input{calibration-v2}
\input{coverage-v2}
\input{lookahead-cubic}
\input{count}
\input{flattening-v2}
\input{complexity-v2}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For sufficiently large $n$, run the proposal of Sections~\ref{sec:coverage}--\ref{sec:lookahead-cubic} with the multiscale tests of Lemma~\ref{gate:multiscale-v2}, repeating independent trials until one returns a square. Proposition~\ref{prop:mean-cover}, Lemma~\ref{lem:midpoint} and Theorem~\ref{thm:count} give the mean inequality in \eqref{gate:hyp-v2} for the scale used in Proposition~\ref{prop:runtime}, with $H/|\cL_n|=O(\ell)$. The multiscale lemma gives a common strictly positive mass for each target in a trial, so repetition terminates almost surely and is exactly uniform. Proposition~\ref{prop:runtime} implements the tests and bounds the total work. For the finitely many smaller orders, independent uniform permutation rows conditioned on column distinctness give an exact sampler by rejection. The cyclic Latin square shows positive acceptance at every such order.
\end{proof}

\section*{AI acknowledgment}
Six instances of OpenAI's GPT-6.2 Astra developed the original construction and proof and wrote the first version. The human role was to specify the problem and guide the research.
OpenAI models in Codex developed the faster implementation and wrote
its proof. GPT-6.3 Astra contributed to the mathematics, reviewed
the arguments and revised the exposition.
\appendix
\input{analytic-appendix}
\input{incidence-v2}

\input{references}
\end{document}

%% file: calibration-v2.tex
\subsection{Comparing the high-degree means}
\begin{lemma}\label{lem:high-scalar}
For the fixed square $S$, there is a finite list $\mathcal W$ of
proper cyclic words, each using every one of its colors at least twice,
such that
\[
 \sum_{d>D}\left|\E\log W(T_d)-\E_{U_d}\log W\right|
 \le o(1)+\frac{C}{D}\sum_{w\in\mathcal W}\E X_w .
\]
The list and $C$ are independent of $n$ and $S$, and the error is
uniform in $S$. In particular, the same upper bound holds for
$\sum_{d>D}(\E\log W(T_d)-\log m_d)$ by Jensen's inequality.
\end{lemma}
\begin{proof}
Both laws give healthy boards with arbitrarily high polynomial
confidence. For $U_d$ use Tikhomirov--Youssef \cite[Theorem B]{TY}
up to $n/2$ and on the complement above $n/2$, using the deterministic
bound $n-d$ on the unnormalized centered norm if $n-d<n^{1/10}$.
For the lower end take a degree exponent smaller than $1/200$.
For the rows of a fixed target, first include each permutation
independently with probability $d/n$. Each centered summand has norm
at most one, and the two matrix variance sums are both $d(1-d/n)I$.
Rectangular matrix Bernstein \cite[Theorem~1.6]{Tropp} at threshold
$\ell^3\sqrt d$ gives failure probability at most $2n\exp(-\Omega(\ell^6))$. Conditioning on
exactly $d$ rows gives the uniform subset and costs a factor of at most
$n+1$, since $d$ is a mode of the binomial law. This still gives any
fixed polynomial failure exponent.

Thus exceptional events are negligible even after summation,
since $\log W$ and every fixed template are polynomially bounded.

Split at $R=\lceil\sqrt n\,\ell^{B_0}\rceil$ as in
Appendix~\ref{sec:incidence}. For $D<d<R$, the fixed pattern
estimate \eqref{eq:inc-pins} there gives
\[
 \Pr_{U_d}(F\subset A)=(d/n)^e
 \{1-\alpha_F/d+O_F(d^{-2}+1/n+(d/n)^3)\}.
\]
Its proof works down to $D$ since it needs only a fixed positive
lower degree exponent and $d\le R$. Compare this with the first
line of \eqref{eq:partition}. For each cyclic injection left in
(A1), its normalized leading magnitude is at most one, since
\[
 n^{-a}d^{-j}N_F(d/n)^e\le n^{v_L+v_R-e-a}\le n^{c-1-a}\le1 .
\]
The errors from the first line sum to
$O_F(1/D+R/n+R^4/n^3)=o(1)$.
The remainder in (A1) is summable with sum $o(1)$ for $m=5$.
Forest terms and the common correction in (A1) cancel.
The second line of \eqref{eq:partition} gives exactly the charges
bounded in the preceding subsection, with singleton colors costing
$o(1)$. This proves the estimate below $R$.

For $d\ge R$ it suffices to compare the quartic trace. Put
$B=A/d-J$, $\sigma=\|B\|_{2\to2}$, $U=n/d-1$, $g=1/d-1/n$ and
$\tau_4=\tr((B^{\mathsf T}B)^2)$. On a healthy board and the real
central Gamma window of (A2), with $z=1/x$, we claim that
\begin{align*}
 \log R_B(z)
 &=z^2 U/2+z^4\tau_4/4+\tfrac23 z^3(n/d^2-3/d+2/n)\\
 &\qquad-\tfrac32 z^4ng^2+O(n\ell^{C_0}/d^3+n^{-10}).
\end{align*}
Only $\tau_4$ depends on the board among the displayed terms.

The determinant in (A3) gives the first two terms with error
$O(U\sigma^4)$. In the connected expansion of Appendix~\ref{an:appendix},
the terms of total surplus at least three cost $O(n\ell^{C_0}/d^3+n^{-10})$
by rooted summation. At surplus two we have either one quartic site
or two cubic sites. The coefficients of $w^3,w^4$ in $f(w)=(1+w)e^{-w+w^2/2}$ are
$1/3,-1/4$. At the two cubic sites six pairings have three links
between the sites and nine have one link and a loop at each site.
Summing over ordered site pairs and dividing their contribution by two
gives, together with the quartic term,
\[
 -\tfrac34\sum_i\Gamma_{ii}^2
 +\tfrac13\sum_{i\ne j}\Gamma_{ij}^3
 +\tfrac12\sum_{i\ne j}\Gamma_{ii}\Gamma_{jj}\Gamma_{ij}.
\]
Here $\Omega$ is the symmetric dilation of $B$ with zero diagonal
blocks and $\Gamma=z\Omega(I+z\Omega)^{-1}$ as in (A3). The diagonal
of $\Omega^2$ is constant $g$, so $r_i=\Gamma_{ii}+z^2g=O(g\sigma^2)$
by the even powers in the diagonal blocks. Since $\Gamma\one=0$,
the last sum before its factor $1/2$ equals
\[
 r^{\mathsf T}\Gamma r-\sum_i\Gamma_{ii}^3
 =O(ng^2\sigma^5+ng^3).
\]
This cancellation saves a power of $d$ over absolute summation.

The same-shore blocks of $\Gamma$ start at power two of $\Omega$,
and the opposite-shore blocks of $\Gamma-z\Omega$ start at power three.
Since $\|\Omega^k\|_F\le \sigma^{k-1}\sqrt{2U}$, their Frobenius norms
are respectively $O(\sigma\sqrt{n/d})$ and $O(\sigma^2\sqrt{n/d})$.
Using the maximum entry bound $O(1/d)$ and Cauchy--Schwarz on the
difference of cubes therefore gives
\[
 \sum_{i\ne j}\Gamma_{ij}^3
 =2z^3\sum_{i,j}B_{ij}^3+O(n\sigma^2/d^2).
\]
Now $\sum_{i,j}B_{ij}^3=n/d^2-3/d+2/n$ and
$\sum_i\Gamma_{ii}^2=2nz^4g^2+O(ng^2\sigma^2)$.
This proves the claim since $\sigma^2\le\ell^6/d$.

Choose $B_0>C_0$ sufficiently large. The tails outside the Gamma window
are negligible. In the central integral with the displayed polynomial
in the exponent, vary $\tau_4$ from zero to its actual value. The
derivative of the log integral is $\frac14\E(x^{-4})$ under the
corresponding normalized weight. Uniformly along this interval the
mode is $1+O(1/d)$ and the log curvature lies between two negative
constant multiples of $n$, giving derivative $\frac14+O(1/d+1/\sqrt n)$.
The derivative error times the bound $\tau_4\le U\sigma^2=O(n\ell^6/d^2)$ is summable $o(1)$ after increasing $B_0$. Thus it is enough to compare $\E\tau_4$.

Only the normalized rooted four-cycle count in $\tau_4$ is not degree determined. For $T_d$ the first line of \eqref{eq:partition} gives
$(1-1/n)^2[1-4(1/d-1/n)]+O(d^{-2})$. The only proper four-cycle
word with two or more repetitions is $1212$ up to renaming.
Its coefficient $P_2-2P_3+P_4$ is the probability of including two
specified colors and excluding two others. It is at most $P_2$,
so the second line costs $O(R^{-1})\E X_{1212}$ in total. Under $U_d$ the row-pair resplitting calculation in the dense-strip proof of Appendix~\ref{sec:incidence} gives $n(d-2)(d-1)^2/[d^3(n-2)]$ with error $O(n/d^3+\sqrt n/d^2)$. The latter expression follows on replacing the centered squared codegree sum there by $w_*$ in $\sum_{i\ne j}c_{ij}(c_{ij}-1)/d^4$ and using $\sum_{i<j}c_{ij}=n\binom d2$. The two rational centers differ by $O(d^{-2}+1/(nd)+n^{-2})$. All remaining errors sum to $o(1)$, proving the comparison.
\end{proof}

\subsection{An explicit factorial scale}
\begin{lemma}\label{lem:midpoint}
The product of matching means satisfies
\[
 \prod_{d=1}^n m_d\sim \frac{e^{11/12}}{\sqrt{2\pi}}X_n .
\]
\end{lemma}
\begin{proof}
Deleting a marked matching gives $N_dm_d=N_{d-1}m_{n-d+1}$.
For $t=\lfloor n/2\rfloor$ and $k=n-t$, complementation gives
$N_t=N_k$, so telescoping yields
\[
 \prod_{d=1}^n m_d=
 \frac{\prod_{d=t+1}^n m_d\prod_{d=k+1}^n m_d}{N_t}.
\]
We therefore need only dense degrees, but terms of order $1/n$
in each logarithm affect the limiting constant.

\paragraph{Dense matching means.}
Uniformly for $n/2\le d\le n$, put $U=n/d-1$ and
$B=A/d-J$. We claim
\begin{equation}\label{eq:dense-mean-correction}
 \log(m_d/V_d)=\frac U2+\frac{U^2-U}{6n}+O(n^{-3/2}).
\end{equation}
The correction $(U^2-U)/6$ also appears in Mejia's enumeration
of Latin rectangles \cite[Theorem~1.1]{Mejia}. Here we average
over uniform regular boards.
First consider $\tau_4=\tr((B^{\mathsf T}B)^2)$.
Write $z=d(d-1)/(n-1)$ and $W_{\rm c}=\sum_{i<j}(c_{ij}-z)^2$
for the centered squared codegree sum in the dense strip of
Appendix~\ref{sec:incidence}. The diagonal of $BB^{\mathsf T}$
is $U/n$ and the off-diagonal entries average $-U/[n(n-1)]$.
The row-pair resplitting estimate there gives
\[
 \tau_4=\frac{U^2}{n-1}+\frac{2W_{\rm c}}{d^4},
 \qquad \E_{U_d}|W_{\rm c}-w_*|=O(nd+\sqrt n\,d^2).
\]
Since
\[
 \frac{2w_*}{d^4}
 =\frac{n(d-1)(n-d)(n-d-1)}{d^3(n-1)(n-2)}
 =\frac{U^2}{n}+O(n^{-2}),
\]
we have $\E_{U_d}\tau_4=2U^2/n+O(n^{-3/2})$.

Except with probability $O(n^{-A_0})$ for any prescribed $A_0$,
$\|B\|_{\rm op}=O(n^{-1/2})$ by \cite[Theorem~B]{TY} on the
complement when $n-d\ge n^{1/10}$ and by the deterministic bound
$(n-d)/d$ otherwise. On this event $\tau_4\le U\|B\|_{\rm op}^2=O(1/n)$.
The quartic expansion in the proof of Lemma~\ref{lem:high-scalar}
on the central Gamma window reads
\[
 \log R_B(1/x)=\frac{U}{2x^2}+C_A(x)+O(\ell^{C_0}/n^2),
 \qquad
 C_A(x)=\frac{\tau_4}{4x^4}
       +\frac{2(U^2-U)}{3nx^3}-\frac{3U^2}{2nx^4}.
\]
For $X\sim\operatorname{Gamma}(n+1,n)$ we have
$\E(X-1)=1/n$, $\E(X-1)^2=1/n+2/n^2$ and
$\E|X-1|^3=O(n^{-3/2})$ by the fourth moment.
On a fixed central window about one, $C_A$ and its derivative
are $O(1/n)$. Thus in (A2) we may replace $\exp C_A(X)$ by
$1+C_A(1)$ there with integrated error $O(n^{-3/2})$.
The signed exterior integral is exponentially small by the tensor
bound in Appendix~\ref{an:appendix}, as are the discarded tails
of the Taylor moments. Taylor expansion of $\exp(U/(2x^2))$ at one
therefore gives
\[
 \frac{\per A}{V_d}
 =e^{U/2}\left(1+C_A(1)+\frac{-U+(3U+U^2)/2}{n}
                   +O(n^{-3/2})\right).
\]
On the exceptional event $\per A/V_d\le n^{O(1)}$ by Br\'egman
and $\tau_4\le U^2$, so we may choose $A_0$ large enough to
average this formula with the same error. Substituting the mean of
$\tau_4$ gives $\E C_A(1)=-(U^2+2U)/(3n)+O(n^{-3/2})$.
Taking the logarithm proves \eqref{eq:dense-mean-correction}.

\paragraph{The midpoint and the constant.}
Write $\theta=t/n$, $v=\theta(1-\theta)$ and $H_j=\sum_{i=1}^j1/i$.
At this density Canfield and McKay \cite[Theorem~1(b), (1.1)]{CM}
give
\[
 N_t=\frac{\binom nt^{2n}}{\binom{n^2}{nt}}
     (1-1/n)^{n-1}\exp(1/2+o(1))
     =\frac{\binom nt^{2n}}{\binom{n^2}{nt}}\exp(-1/2+o(1)).
\]
The $1/n$ terms in \eqref{eq:dense-mean-correction} over the two
dense products sum by Riemann approximation to
\[
 \frac13\int_{1/2}^1(x^{-2}-3x^{-1}+2)\,dx+o(1)
 =\frac23-\log 2+o(1).
\]
Combining with the exact products of $V_d$ gives
\begin{align*}
 \log\prod_{d=1}^n m_d
 &=2n\log(n!)-n^2\log n
   +\log\binom{n^2}{nt}-n\log\binom nt\\
 &\quad+\frac n2(2H_n-H_t-H_k-1)
   +\frac12+\frac23-\log 2+o(1).
\end{align*}
Stirling's formula through the reciprocal term and the harmonic
number expansion yield
\begin{align*}
 \log\binom{n^2}{nt}-n\log\binom nt
 &=\frac n2\log(2\pi n v)-\frac12\log(2\pi n^2v)
   +\frac{v^{-1}-1}{12}+o(1),\\
 2H_n-H_t-H_k
 &=-\log v+\frac{1-1/(2v)}n+O(n^{-2}).
\end{align*}
The terms in $n\log v$ cancel exactly. Since $v=1/4+O(n^{-2})$
for both parities, the harmonic correction $-1/2$ cancels the
midpoint contribution $1/2$. Subtracting $\log X_n$ leaves
\[
 -\tfrac12\log(2\pi)+\log 2+\tfrac14+\tfrac23-\log 2+o(1)
 =\tfrac{11}{12}-\tfrac12\log(2\pi)+o(1),
\]
as claimed.
\end{proof}

%% file: coverage-v2.tex
\section{Proposing histories for a fixed square}\label{sec:coverage}
In this section $S$ is a \emph{fixed} labeled target. Each row is a color on the complete bipartite graph: edge $(i,j)$ has the unique color of the row placing symbol $j$ in column $i$. Write $T_b$ for the union of a uniform $b$-subset of its row colors. A proposal first draws a uniform order of the labeled rows. The reverse experiment on $S$ draws the same kind of order, independently, and then its specified auxiliary marks. Failed or conflicting trials are null outcomes; a step is not conditioned on passing its checks. This distinction determines the normalization.

\begin{lemma}[Marked polygon head]\label{lem:head}
There exists a polynomial expected-work prefix experiment, of bounded physical length independent of $n$, such that the generic proposal obtained by appending ordinary uniform-matching deletions satisfies on every fixed target
\begin{equation}\label{eq:generic}
 \E_{\rm rev}\log T_{\rm gen}
       \le \sum_{d>D}\log m_d+\sum_{b\le D}\E\log W(T_b)+O(1).
\end{equation}
Here $T_{\rm gen}$ is the ratio of the conditional reverse atom to its forward atom, including the marks. The experiment does not evaluate any of the target-dependent expectations in the display.
\end{lemma}
\begin{proof}
Independently of the row order, choose uniformly from the finite list
of required cyclic words (up to renaming colors), including $1212$
and the empty word. The empty word uses no rows and no marks,
with $Z_\varnothing=1$ and $\mathcal P_\varnothing=\varnothing$.
The word $1212$ represents a four-cycle whose two row colors alternate.
A nonempty word of length $2l$ using $b$ colors prescribes the first $b$ row slots, one per color. Write $e_j$ for its occurrences of color $j$. The marked objects consist of $m$ vertex-disjoint \emph{rooted, labeled} copies of this polygon together with raw permutations extending them. The total number is
\[
  Z_W=(n!)^b\sum_{m=0}^{\lfloor n/l\rfloor}
   \frac{(n)_{ml}^2}{m!\prod_{j=1}^b(n)_{m e_j}} .
\]
Choose $m$ by these exact rational weights. Assign distinct vertices to the ordered copies on each shore and finish each row by a uniform permutation on the unassigned vertices; forget the order of copies. Every decorated object before veto has mass $1/Z_W$. Properness gives $e_j\le l$, hence the vector $(ml,ml,0,\ldots)$ majorizes $(m e_j)_j$. Concavity of $k\mapsto\log(n)_k$ gives $Z_W\le e(n!)^b$. Reject conflicting rows. Within the assigned rows compute a deterministic maximal vertex-disjoint packing $\mathcal P_W$ of realized labeled copies; reject decorations not contained in that packing. There are at most $n$ prospective root images for the fixed oriented word. Each packed copy conflicts with at most $(2l)^2$ others, since prescribing the image at any position determines a walk. Thus $X_W\le[(2l)^2+1]|\mathcal P_W|$.

In reverse, mark each member of $\mathcal P_W$ independently with probability $1/2$. The word has the same prior in both directions, so the prefix ratio is $Z_W/2^{|\mathcal P_W|}$. Each packed copy therefore subtracts $\log 2$ from the log ratio. For all sufficiently large $n$, the fixed prior times its per-copy credit dominates the \emph{sum} of all $O_F(D^{-1})$ charges for that same word. Conditional on the word alone, the reverse marks sum to one, so each ordinary residual outside the prefix is the union of a uniform subset of target rows. We may restore the missing top $b$ degrees at bounded cost, since
\[
 b\log(n!)-\sum_{i=0}^{b-1}\E\log W(T_{n-i})
 \le -n\sum_{i=0}^{b-1}\log(1-i/n)=O(b^2)
\]
by the van der Waerden bound. Apply Lemma~\ref{lem:high-scalar}
to the full sum over $d>D$. Averaging over the word and including
the packing credits gives \eqref{eq:generic}.
\end{proof}

%% file: lookahead-cubic.tex
\section{A single proposal with bounded mean excess}
\label{sec:lookahead-cubic}

Write $W(G)=\per G$, $m_b=\mathbb E_{U_b}W$, where $U_b$ is the
uniform simple $b$-regular bipartite board, and put
$\beta_b=b(1-1/b)^{b-1}$ for $b\ge2$. For a fixed target square $S$, let
$T_b$ be the union of a uniform $b$-subset of its rows and
$\mu_b(S)=\mathbb E\log W(T_b)$. All logarithms are natural.
We use the cutoff $D=\lfloor n^{1/200}\rfloor$ from Section~2. It suffices to
describe large $n$; finitely many smaller orders may use exhaustive sampling.

Use one uniform hidden ordering of physical row labels. Begin with the
bounded polygon head, then a two-row block and a three-row block, both described below.
Next place exactly one marked block of each size $b=4,\ldots,D$, in increasing
order. The total number of previously placed rows is $q=O(D^2)$ throughout
this prefix. Continue with ordinary uniform matchings until just three rows
remain, and use the cubic sampler below. Collisions in a raw block or
infeasible masked choices are null outcomes, \emph{not} reasons to repeat the
block.

For a fixed target $S$, a history records the hidden row order, the
polygon word and marked subset of its packing, the three-row head's
auxiliary coloring, and one auxiliary matching per marked block of
size $b=4,\ldots,D$. These data and $S$ determine all physical rows
and mark owners. We sum out internal random bits and unsuccessful
draws within a sampling subroutine. In reverse, conditional on the word
and order, draw the marks independently according to the block laws
below and in Section~\ref{sec:coverage}. The sets of physical rows
in different blocks need not be independent. Write $T$ for the
reverse probability divided by the forward subprobability of the
same history and target.

\subsection{Lookahead in a marked block}

The auxiliary matching $M$ marks one edge in each column. Its edges may belong to different rows of the block. We call the row containing a marked edge its owner, and use the term physical color for a row that will appear in the square. Choose $M$ first. Partition its domain sites among
the $b$ distinct physical colors, with owner counts $(v_1,\ldots,v_b)$
distributed proportionally to $\prod_j(n-v_j)!/v_j!$ on $\sum v_j=n$;
conditional on counts use the uniform assignment. For a raw block, choose
$M$ uniformly from all permutations and fill each physical color's
complement uniformly. Every legal decorated block then has forward mass
$1/Z_b$, with the integer
\begin{equation}\label{eq:v2-Zb}
 Z_b=(n!)^2\sum_{\sum_j v_j=n}\prod_{j=1}^b\frac{(n-v_j)!}{v_j!}.
\end{equation}
Indeed the owner-assignment probability is $\prod_j v_j!/n!$, and the
uniform free fills have product probability $\prod_j 1/(n-v_j)!$.
A convolution over partial sums computes the normalizer and draws the
counts; integerizing the single-color coefficients by $n!$ suffices.
In reverse, draw $M$ uniformly from the perfect matchings of the
union of the $b$ physical rows. On a simple block, the owner of each
edge is unique.

For example, for sufficiently large even $n$, consider four rows of
the cyclic square given by shifts $0,n/2,1,n/2+1$ modulo $n$. On
each opposite pair of columns we may use either shift $0$ or shift
$n/2$ independently. The full matching count $w$ of this block is
therefore at least $2^{n/2}$. Given its slots and a compatible
prefix, each legal decorated raw block has forward mass $1/Z_4$,
and each reverse mark has mass $1/w$. The block contributes
$\log Z_4-\log w$ to $\log T$. An ordinary matching draw at degree
four contributes the positive log matching count of a board on the
last four rows. Averaging over all row orders, without fixing the
early rows in this example, gives the same marginal law for the two
boards. Their log matching counts therefore cancel in expectation.

Take $b_0>4$ a sufficiently large fixed integer. For $4\le b<b_0$ use raw
blocks with a conflict veto. All these slots, including their predecessors,
are bounded in number independently of $n$. At $b\ge b_0$ draw $M$
uniformly in the current host, hence avoiding the $q$ preceding physical
rows. At color $j$, its $v_j$ owned edges are fixed; write $X_j,Y_j$
for the free domain and range, $s_j=n-v_j$, and $R_j=X_j\times Y_j$.
In this box forbid preceding physical edges and the other reserved mark
edges. If $\min_j s_j<n/2$, take uniform matching fills in these masks.
Otherwise the block is \emph{balanced}. A cell used now becomes unavailable in every later free box containing it. To account for these lost choices, assign the rational weight
\[
 \phi_j(F)=\prod_{e\in F}\prod_{\substack{k>j\\ e\in R_k}}(1-1/s_k)
\]
to an allowed matching $F$ of the free box, and draw proportionally.
This is a forward choice depending only on information already drawn.
The reverse experiment is unchanged. Write $P_j$ for the total weight in
the $j$th mask. On a balanced supported history, the incremental log
reciprocal \emph{relative to using ordinary matching draws in these same
slots} is
\begin{equation}\label{eq:v2-inc}
 \log\frac{Z_b}{(n!)^b}-\log W(T_b)
 +\log\frac{W(B_q)}{n!}
 +\sum_{j=1}^b\left[
     \log\frac{P_j}{s_j!}-\log\phi_j(F_j)
                         -\log\frac{W(B_{q+j-1})}{n!}\right].
\end{equation}
Here $T_b$ denotes the realized early block, and $B_i$ is the host
after $i$ physical rows. The auxiliary matching does not consume a row. Formula \eqref{eq:v2-inc} follows by replacing
the raw proposal atom for the mark and each free fill by its actual
probability. A dense unweighted slot has inverse probability $W(B_i)$.

\begin{lemma}[Weighted dense first order]\label{lem:v2-weighted-dense}
For an $s$-by-$s$ matrix $0\le w_{ij}\le1$ whose deficit $1-w$ has
maximum row or column sum $K=o(s)$,
\[
 \log(\per(w)/s!)=-\frac1s\sum_{ij}(1-w_{ij})+O(K^2/s).
\]
\end{lemma}
\begin{proof}
Interpolate $W_t=1-t(1-w)$ for $0\le t<1$. In the matching measure of
any such positive board, an edge marginal is at most $1/(s-2K)$:
from a matching containing the edge, swap its column with every other
row. The sum of relative new weights is at least $s-1-2K$ by the
row and column deficit bounds, since the removed weights are at most
one. Every new matching has a unique predecessor. This also bounds
marginals in a one-row/column minor with $s$ replaced by $s-1$.
Let $Z_{iy}$ denote the minor removing row $i$ and column $y$.
Change a matching in that minor into one missing column $z$ by sending
the row presently owning $z$ to $y$. The expected relative weight is
at least $1-K/(s-1-2K)$ by the marginal bound. Interchange $y,z$ for
the converse. Row expansion gives
$Z_{iy}/\per(W_t)=(1+O(K/s))/s$. Integrating the logarithmic derivative
$-\sum(1-w_{iy})Z_{iy}/\per(W_t)$ and taking $t\uparrow1$ proves the
claim, since the total deficit is at most $sK$.
\end{proof}

In $R_j$ the hole set is the disjoint union of exterior rows $Q$, the
$s_j$ cells of $M$ in the box, and all earlier \emph{free} fill edges
$F_i$ inside $R_j$. Earlier \emph{owned} edges are already counted in
$M$. The row and column weight deficits are at most $q+3b+1$.
Expanding the product in $\phi_j$ and applying
Lemma~\ref{lem:v2-weighted-dense} gives
\begin{align*}
 -\log(P_j/s_j!)={}&
 \frac{e_Q(R_j)}{s_j}+1+
 \sum_{i<j}\frac{|F_i\cap R_j|}{s_j}+
 \sum_{k>j}\frac{|R_j\cap R_k|}{s_js_k}
 +O((q+b+1)^2/n).
\end{align*}
Indeed the first-order soft-weight deficit is at most $2b/n$ per cell;
extending its sum to hard holes costs $O(b(q+b+1)/n)$ after division
by $s_j$. The product's quadratic remainder costs $O(b^2/n)$.
Also $-\log\phi_i(F_i)=\sum_{j>i}|F_i\cap R_j|/s_j+O(b/n)$.
Thus \emph{all} the terms recording earlier free-fill edges cancel in
\eqref{eq:v2-inc}. The polygon word affects the number $q$ of preceding rows.
Conditional on $q$, the current target block, its internal order
and its mark, the $q$ exterior colors form a uniform subset of the
other $n-b$ colors.
Consequently
\[
 \mathbb E[e_Q(R_j)\mid q,T_b,M,\text{internal order}]
      =\frac{q}{n-b}\bigl(s_j^2-e_{T_b}(R_j)\bigr).
\]
Since $e_{T_b}(R_j)\le b s_j$ and $\sum s_j=(b-1)n$, summing after
division by $s_j$ gives $q(b-1)+O(qb^2/n)$. This calculation does
not condition on the identities or decorations of earlier blocks.
The regular terms $\log[W(B_i)/n!]$ equal $-i+O(i^2/n)$ by the lemma.
The $bq$ exterior charge cancels exactly to first order for each
$q$, so the same cancellation holds after averaging over the word.

For $x_i=v_i/n$ the remaining collision charge is
\[
 \Lambda=b+\sum_{i<j}\frac{|R_i\cap R_j|}{s_i s_j}
       = b+\sum_{i<j}\frac{(1-x_i-x_j)^2}{(1-x_i)(1-x_j)}.
\]
Here the owner sets partition each shore. Expanding the summand as
$1-x_i-x_j-x_ix_j+x_i^2x_j^2/[(1-x_i)(1-x_j)]$ proves
\begin{equation}\label{eq:v2-lambda}
 \Lambda\ge \binom b2+\tfrac12+\tfrac12\sum_i x_i^2
          \ge \binom b2+\tfrac12+\frac1{2b}.
\end{equation}
The charge in \eqref{eq:v2-inc}, apart from its first two terms, is
therefore at most $-1/2-1/(2b)+O(b(q+b+1)^2/n)$ in reverse mean. This
remains valid with a negligible additive error when including unbalanced
marks. Indeed, on \emph{any} $b$-regular block the probability of at
least $k=\lceil n/2\rceil$ owned edges of a specified color is at most
$\binom nk u_b^{n-k}/\beta_b^n$, where $u_b=(b!)^{1/b}$: prescribe
$k$ edges, use Br\'egman on the minor and Schrijver on the denominator.
As $u_b/\beta_b=\exp(O(\log(b)/b))$, $u_b\ge b/e$, this probability,
times $b$, is exponentially small uniformly for $b\ge b_0$. On a
reverse-supported unbalanced history every positive integer matching
count and every factorial has polynomial-size logarithm. One applies
the exceptional-event estimate only to the nonnormalizer terms, retaining
the exact $-\mu_b(S)$.

\subsection{One more term in the composition normalizer}

The correction $1/(2b)$ in \eqref{eq:v2-lambda} matters because the sum of $1/b$ grows with $D$. We therefore need the coefficient of $1/b$ in the log normalizer for growing $b$. For every
fixed $b\ge3$ one has $Z_b/(n!)^b=O_b(\sqrt n\,\beta_b^n)$.
Indeed with $p_j=v_j/n$ the exponential rate in \eqref{eq:v2-Zb}
is $\sum_j[(1-p_j)\log(1-p_j)-p_j\log p_j]$, uniquely maximized
at the uniform point. Pairwise smoothing is strict for unequal
coordinates whose sum is less than one; faces supported on at most two
coordinates have rate zero, less than $\log\beta_b$. The constrained
Hessian at the maximum is negative definite. Stirling gives the prefactor
$O_b(n^{(2-b)/2})$ there; Gaussian summation over $b-1$ coordinates gives
$O_b(n^{(b-1)/2})$. Elsewhere the polynomial prefactor is dominated by
exponential loss. This suffices for the finitely many raw blocks.

Uniformly for $b_0\le b\le D$ the sharper estimate is
\begin{equation}\label{eq:v2-sharp-Z}
 \log[Z_b/(n!)^b]= n\log\beta_b+\tfrac12\log(2\pi n)
 +O\left(b^{-3/2}+\frac{b\ell^2}{n}+
                 \frac{\ell^3}{\sqrt{bn}}\right).
\end{equation}
To see this, let $(N_j)$ be multinomial with $n$ draws and equal cell
probabilities $1/b$, $\mu=n/b$, $U=\sum(N_j-\mu)^2/n$ and
$\lambda=b/[2(b-1)]$. The exact identity is
\[
 Z_b/(n!)^b=n!(b/n)^n\,\mathbb E\prod_j n^{N_j}/(n)_{N_j},
\]
where $(n)_t=n!/(n-t)!$. On $\max|N_j-\mu|\le\sqrt\mu\,\ell$, expand
$F(x)=x+(1-x)\log(1-x)$ about $1/b$ in the Stirling formula for this
product. Its log equals
\[
 bnF(1/b)+(b/2)\log(1-1/b)+\lambda U
             +O\bigl(b\ell^2/n+\ell^3/\sqrt{bn}\bigr).
\]
Here both linear sums vanish, $F''(1/b)=b/(b-1)$, and $F'''$ is bounded
on $[0,1/2]$. To control the complement we need only
$\mathbb E e^{2U}=O(1)$, since $2\lambda\le2$.
Separate positive and negative deviations by Cauchy--Schwarz.
For either sign the resulting integrand is a product of nonnegative
functions of the individual counts, all increasing or all decreasing.
Its expectation is bounded by the product of the individual
expectations. Indeed, conditional on one count being $k$, the
remaining counts come from $n-k$ draws among the other cells.
Couple these draws by initial segments. The conditional mean of the
remaining product then varies oppositely to the first factor, so their
covariance is nonpositive. Iterate on the remaining marginal products,
keeping the unused cells in the sampling distribution.

For a binomial deviation $Z=N_j-\mu$, take $B>e^8$ and then
$b_0>8(2+B)$. On $0\le z\le B\mu$, integrate
$\Pr(|Z|\ge z)\le 2\exp[-z^2/((2+B)\mu)]$ against
$(8z/n)e^{4z^2/n}$ to obtain $O(1/b)$. Beyond $B\mu$ the negative
tail vanishes and the positive tail is at most $e^{-6z}$ by
Chernoff's bound. Since $z^2/n\le z$ for $z\le n$, the remaining
integral is exponentially small in $\mu$. Thus
$\mathbb E e^{4(Z_\pm)^2/n}\le1+O(1/b)$, giving the required
bound on the product over $b$ cells.

When all $N_j\le n/2$, the logarithm of the factorial product is at most
\[
 \sum_j nF(N_j/n)\le bnF(1/b)+U .
\]
Apply Cauchy--Schwarz and the central-band tail
$O(b e^{-c\ell^2})$. If any $N_j>n/2$, use $\sum F(N_j/n)\le1$
and probability at most $b(4/b)^{n/2}$. These bounds justify the same
expansion after averaging.

For completeness $\mathbb EU=1-1/b$ and
$\Var(U)=2(b-1)(1-1/n)/b^2$: write
\[
 U-\mathbb EU=\frac2n\sum_{i<j}(\mathbf1_{\{B_i=B_j\}}-1/b)
\]
with independent uniform letters $B_i$. Different pairs are uncorrelated.
The sixth centered moment is $O(b^{-3})$. In the six-edge expansion a
draw-vertex appearing just once kills the expectation. For $v\le6$
vertices and $c$ connected components, expansion of the remaining centered
indicators bounds the absolute expectation of each product by
$C b^{-(v-c)}$: the rank of selected equality constraints plus the number
of omitted edges is at least the full rank. Multiplication by
$O(n^{v-6})$, using $v-c\ge v/2$, gives the claim. With the exponential
moment bound, Cauchy--Schwarz bounds the third Taylor remainder. Thus
\[
 \log\mathbb E e^{\lambda U}
    =\tfrac12+\frac{1-1/n}{4(b-1)}+O(b^{-3/2}).
\]
The $1/b$ term cancels the one in
$(b/2)\log(1-1/b)=-1/2-1/(4b)+O(b^{-2})$. This proves
\eqref{eq:v2-sharp-Z}, including absence of an unspecified $O(1/b)$.

The one-planted-matching estimate in the sparse strip of
Appendix~\ref{sec:incidence} gives, uniformly in this range,
\[
 \log m_b=n\log\beta_b+\tfrac12\log(2\pi n)-\tfrac12
                 +\tfrac12\log(1-1/b)+O(b^3/n+1/n).
\]
Combining it with \eqref{eq:v2-lambda} and \eqref{eq:v2-sharp-Z}, the
increment at grade $b$ is at most $\log m_b-\mu_b(S)+e_b$, where
$\sum_{b=4}^D e_b=O(1)$: the terms $-1/(2b)-\tfrac12\log(1-1/b)$
are $O(b^{-2})$, $\sum O(b^{-3/2})=O(1)$, and the finite-size errors
sum to $O(D^6/n+D^4/n+D^2\ell^2/n+\ell^3\sqrt{D/n})=o(1)$
since $q=O(D^2)$. At the finitely many initial raw grades
their normalizer bound, constant $q$, and missing-slot comparison give
$e_b=O_{b_0}(1)$. No independence of a front block and a suffix residual
is used in cancelling the two occurrences of $\mu_b(S)$.

\subsection{The last three rows and a double cubic head}

On a cubic board $G$ the complement of a first matching $M$ consists of
$K(M)$ even cycles; it has $C(M)=2^{K(M)}$ ordered two-row completions.
Put $A=n$, $w(M)=\min(C(M),A)$ and $J(G)=\sum_M w(M)$. Select a
uniform matching and accept with probability $w(M)/A$, repeating
\emph{this matching draw} until accepted. Color the complementary cycles
by independent fair orientations. The probability of a specified ordered
factorization $z$ beginning with $M$ is exactly
\begin{equation}\label{eq:v2-cap-cubic}
 p_G(z)=\frac{1}{J(G)\max(1,C(M)/A)}.
\end{equation}
This describes the law for the final three rows. For efficiency
we implement the accepted draw as a single corrected sample in
Lemma~\ref{lem:probes}(iii), so the cost of preparing a matching
sampler is paid only once per trial of that correction.

Equation~\eqref{eq:v2-cap-cubic} separates two costs. The factor $J(G)$ depends on the entire three-row board. The excess factor $\max(1,C(M)/A)$ depends only on the last two rows. We handle the latter first.

For the additional \emph{pair head}, draw a first uniform permutation and
a relative derangement $\pi$ with weight
$\max(1,2^{\#\mathrm{cycles}(\pi)}/A)$. Its normalizer divided by
$(n!)^2$ is at most $1+(n+1)/A=O(1)$ since
$\sum_{\pi\in S_n}2^{\#\mathrm{cycles}(\pi)}=(n+1)!$.
The recurrence in Lemma~\ref{lem:aux} implements the draw
with integer weights. Veto all earlier conflicts. The positive overflow log in
\eqref{eq:v2-cap-cubic} for the actual last two rows cancels in reverse
mean with the negative overflow log from this head, since the two
ordered row pairs have the same marginal law.

The additional \emph{cubic head} draws two ordered 3-factorizations of
the same raw edge multiset. Each of the $n$ vertices on each shore has a
permutation $\sigma\in S_3$ identifying its three physical colors with
three auxiliary colors. Require identical left/right counts
$h_{ij}$ of occurrences of $\sigma(i)=j$. Match the two sets of
$h_{ij}$ vertices bijectively and independently for every $(i,j)$.
Veto multiple edges and collisions with previous rows. Every simple
legal pair has exactly one representation. On a nonsimple
multiset we keep the bijections identifying the physical and
auxiliary occurrences of each repeated edge. Thus even before the
veto we count representations, including their pairing data.
Let $a_\sigma,b_\sigma$ count the vertices of type $\sigma\in S_3$
on the two shores. Each cell of a permutation matrix lies in one
even and one odd permutation, and every such pair agrees in one
cell, since their relative permutation is a transposition.
Thus the nine entries of $h$ give all nine even--odd sums
$a_\sigma+a_\tau$, and likewise for $b$. Equal counts on the two
shores mean precisely
\[
 b_\sigma=a_\sigma+t\,\mathrm{sgn}(\sigma)
\]
for one integer $t$. Take as free coordinates five of the $a_\sigma$
and $t$, recovering the sixth count by subtraction from $n$. Retain
nonnegative counts on both shores. The number of raw representations is
\begin{equation}\label{eq:v2-cubic-Z}
 Z_3^\star=\sum_{a,t} W_{a,t},\qquad
 W_{a,t}=\frac{(n!)^2\prod_{i,j}h_{ij}!}
                  {\prod_{\sigma}a_\sigma!b_\sigma!}.
\end{equation}
Indeed the two multinomial coefficients assign the vertex types and
the nine factorials count the bijections. Given the counts, choose
each of these assignments and bijections uniformly. To generate a
uniform raw representation it remains to draw the counts with weights $W_{a,t}$.
On a given physical cubic block $G$, draw its reverse auxiliary
coloring by \eqref{eq:v2-cap-cubic}. If the auxiliary coloring starts with
$M$, the contribution of this head to $\log T$ is
\[
 \log Z_3^\star-\log J(G)-\log\max(1,C(M)/n).
\]
The last term is nonpositive. In expectation the middle term cancels
the cost $\log J$ of the terminal cubic board.

\begin{lemma}[The raw cubic count]\label{lem:v2-cubic-moment}
Put $C_n=(n!)^3n(4/3)^n$. Then $Z_3^\star=\Theta(C_n)$ and
$C_n/(n!)^3=O(m_1m_2m_3)$. For all sufficiently large $n$ a rejection test with known
rational envelope $\ell C_n$ has success probability
$p_*=Z_3^\star/(\ell C_n)$ and conditional output weights
proportional to $W_{a,t}$.
\end{lemma}

\begin{proof}
Write $x=a/n$, $y=b/n$, $p=h/n$, and let $u$ be the uniform
probability vector on $S_3$. With $H(x)=-\sum x_i\log x_i$
and $0\log0=0$, put
\[
 F=H(x)+H(y)+\sum_{ij}p_{ij}\log p_{ij},
 \qquad R^2=\|x-u\|^2+\|y-u\|^2 .
\]
We claim $F\le\log(4/3)-cR^2$ for an absolute $c>0$.

Indeed let $B=(\sqrt{p_{ij}})$. Jensen's inequality applied to
$\prod_i B_{i,\sigma(i)}/x_\sigma$ on the support of $x$ gives
$H(x)+\frac12\sum p_{ij}\log p_{ij}\le\log\per B$.
The same holds for $y$. The three rows of $B$ are nonnegative unit
vectors. For two of them $v,w$, put $z=v^{\mathsf T}w$.
Expanding along the third and using Cauchy--Schwarz gives
\[
 (\per B)^2\le\sum_{j<k}(v_jw_k+v_kw_j)^2
 =1+z^2-2\sum_j v_j^2w_j^2\le1+z^2/3\le4/3 .
\]
Equality forces $v=w$ with all entries equal, and likewise for
the third row. Equality in both entropy estimates then requires
$x=y=u$.

For the quadratic loss, let $A=x-u$, $B'=y-u$ and
$P=p-(1/3)_{ij}$. By the even--odd sums,
\[
 \|P\|_F^2=3\|A\|^2-2\Big(\sum_{\sigma\ \mathrm{even}} A_\sigma\Big)^2
 \le 3\|A\|^2
\]
and likewise for $B'$. Hence $\|P\|_F^2\le3R^2/2$.
Taylor expansion gives
$F=\log(4/3)-3R^2+\frac32\|P\|_F^2+O(R^3)$.
Compactness away from the unique maximum proves the claim.

Stirling's formula in a fixed neighborhood of the maximum gives
$W_{a,t}/(n!)^3=\Theta(n^{-2}e^{nF})$. Indeed the nine factorials
in the numerator after cancellation supply nine square-root
factors against thirteen in the denominator. Outside that
neighborhood Stirling's formula with zeros allowed loses at most
a polynomial factor, absorbed by decreasing $c$. Thus
\[
 W_{a,t}\le C C_n n^{-3}e^{-cnR^2}.
\]
The six free coordinates centered at $(n/6,\ldots,n/6,0)$ have
squared distance comparable to $n^2R^2$ by the linear formulas.
Summing six Gaussian bounds costs $O(n^3)$, and the
$\Theta(n^3)$ choices within $\sqrt n$ in each coordinate are
feasible for large $n$ and each contribute $\Omega(C_n n^{-3})$
by the Taylor expansion. This proves the count. The comparison
uses $m_1=1$, $m_2=\Theta(\sqrt n)$ and
$m_3=\Theta(\sqrt n(4/3)^n)$ from Appendix~\ref{sec:incidence}.

For the test choose six independent integer offsets from
$(\lfloor n/6\rfloor,\ldots,\lfloor n/6\rfloor,0)$.
Use a fair sign and a magnitude $k\ge0$ with mass
\[
             \frac{m}{(m+k)(m+k+1)},\qquad m=\lceil\sqrt n\rceil.
\]
The probability of magnitude at least $k$ is $m/(m+k)$.
For each coordinate reject the entire proposal with probability
$m/(m+n+1)$, the mass above $n$. Otherwise sample the magnitude
conditional on being at most $n$, by binary search using differences
of the tails. Reject infeasible counts. Use the unconditional
proposal mass $q(a,t)$, including both signs at zero. Each offset has magnitude at most
$O(1+nR)$, so for every feasible vector
\[
 q(a,t)\ge c' n^{-3}(1+\sqrt n R)^{-12}.
\]
The Gaussian bound therefore gives $W_{a,t}/q(a,t)=O(C_n)$.
For sufficiently large $n$ accept with probability
$W_{a,t}/(q(a,t)\ell C_n)$. Summation gives the stated law.
Repeat this test until acceptance to draw the counts. Apply the
multiple-edge and conflict vetoes only after completing the raw
representation, with no further retries.
\end{proof}

\subsection{Mean coverage, common scale and factor cost}

\begin{proposition}[Uniform mean coverage]\label{prop:mean-cover}
For the single decorated proposal just constructed, every fixed labeled
target has $\mathbb E_{\rm rev}\log T\le\sum_{d=1}^n\log m_d+O(1)$,
with an absolute additive constant (after fixing the degree exponent
and analytic truncation).
\end{proposition}
\begin{proof}
Every reverse history has positive forward probability. Its physical
rows pass the conflict tests, the polygon marks belong to the prescribed
packing, and the recorded matchings and colorings are feasible with
positive weights. Conversely, the packing veto and the full support of
the reverse draws put every successful forward history in reverse support.

By Lemma~\ref{lem:head}, the total high-degree contribution, including the marked polygon, is at most
 $\sum_{d>D}\log m_d+O(1)$, using the common
first-order saddle correction before summing the errors; an $O(1/d)$
unspecified remainder would not suffice. Compare the new first five
fixed head slots against missing ordinary dense slots at a cost $O(1)$:
each $W(B_i)\ge n!(1-i/n)^n$ with bounded $i$. For each $4\le b\le D$
the ordinary suffix has mean log contribution $\mu_b(S)$ and the new
head block's mean comparison to the same physical slots is at most
$\log m_b-\mu_b(S)+e_b$. Sum using the bound above. For $b=1,2,3$
use the paired cubic and overflow cancellations and
Lemma~\ref{lem:v2-cubic-moment}. These are sums of expectations under
a single normalized reverse law; no favorable intersection of events
is required.
\end{proof}

The mean bound finishes the comparison in \eqref{eq:countlb}. It does not give a uniform lower bound
on the acceptance probability of a particular history.

Finally, the weighted fill does not require a larger matching graph.
For each future $k$ let $l_k=\max(0,|X_j\cap X_k|+|Y_j\cap Y_k|-s_j)$.
If the chosen matching has $m_k'$ cells in $R_k$, then
$0\le m_k'-l_k\le v_k$. Thus
$\psi(F)=\phi_j(F)/\prod_{k>j}(1-1/s_k)^{l_k}$ lies between $e^{-4}$
and $1$ on balanced boxes: use $\sum v_k=n$ and $s_k\ge n/2$.
Rejecting a uniform matching with this acceptance rule gives the
weighted draw in constant expected attempts. Its normalizer is an
ordinary unweighted matching count times a known rational times the
mean of a $\psi$-coin of bias at least $e^{-4}$. There is one such
scalar per physical fill, $O(D^2)$ in total. For each of the two cubic
boards the only new scalar is the bias
$\theta=J(G)/(A\,W(G))=\mathbb E_M[w(M)/A]\ge1/n$.
Section~\ref{sec:bit-runtime} gives unbiased estimators for these
biases and their reciprocals. Neither the cubic normalizer nor a
weighted permanent needs to be known to flip the corresponding coin.

%% file: count.tex
\section{Counting by splitting a square in half}\label{sec:sharp}

Set $j=\lfloor n/2\rfloor$, $k=n-j$ and
$M_h=\prod_{d=n-h+1}^n m_d$. The midpoint identity in
Lemma~\ref{lem:midpoint} says that
$M_j M_k/N_j=\prod_{d=1}^n m_d$.
Every ordered square splits uniquely into two ordered rectangles
of heights $j,k$ with complementary unions of edges.
We will join two ordinary deletion paths by conditioning their
unions to be the two sides of a uniform split. We use the following convention throughout.
A sequence of laws is contiguous with respect to another if every
sequence of events having vanishing probability under the second
also has vanishing probability under the first.
The difficulty is that an exceptional union might support very
many rectangles on \emph{both} sides.

Write $G_h$ for the law of the ordered rectangle obtained by
$h$ ordinary uniform matching deletions from the complete board.
The union of its rows has degree $h$. We first compare this union
to the uniform board law $U_h$ for a short prefix. We then extend
the comparison to the midpoint. Finally we use the marked proposal
to control exceptional unions under the uniform \emph{square} law.

\subsection{A short prefix}
\input{relabel}

For the main argument take $q=10D^2$, which eventually covers all
special initial blocks, including the polygon. The short-prefix
estimates hold for any $q=O(D^2)$ tending to infinity. For $h\le 2q$
the probability under $G_h$ of every legal ordered rectangle is
\[
 (n!)^{-h}\exp\bigl(\tbinom h2+O(h^3/n)\bigr)
\]
by Lemma~\ref{lem:v2-weighted-dense}. Thus $G_h$ is pointwise
within a factor $1+o(1)$ of the uniform rectangle law. In particular
permuting its rows changes the probabilities by a uniform factor
$1+o(1)$.

\begin{lemma}\label{lem:short}
The law of the union under $G_q$ has total variation distance
$o(1)$ from $U_q$.
\end{lemma}
\begin{proof}
The same statement at a fixed small degree would be problematic.
We first change the measure on a fixed number of rows, and then
average the change over their possible locations.

Let $c\ge3$ be a large fixed integer. Write $F_c(A)$ for the
number of ordered factorizations of a $c$-board, and
$\mu_c=\E_{U_c} F_c$. The union law of a uniform $c$-row
rectangle has density $F_c/\mu_c$ relative to $U_c$.
These two laws are mutually contiguous by Greenhill, Kim and
Wormald \cite[proof of Corollary~1.1, equation~(1)]{GKW}.
This is their comparison with the graph-restricted sum of
independent one-factors on prescribed labeled shores.

Consequently the variable $Z(A)=\mu_c/F_c(A)$, of mean one
under the rectangle union law, is uniformly integrable there
as $n\to\infty$. Indeed the event $Z>L$ has probability at most
$1/L$ under that law, and the integral of $Z$ on the event
is its probability under $U_c$. If the tail integrals did not
vanish as $L\to\infty$ in upper limit over $n$, a subsequence
with growing thresholds would contradict contiguity.
The same conclusions, with mean $1+o(1)$, hold under $G_c$
by the uniform multiplicative comparison.

For each $c$-subset $I$ of the $q$ slots let $Z_I$ be $Z$ of
the union in these slots. Under $G_q$ we claim
\[
  \overline Z=\binom qc^{-1}\sum_{|I|=c} Z_I
       \longrightarrow 1\quad\text{in }L^1 .
\]
First truncate each variable at fixed $L$. For disjoint $I,I'$
the covariance of the truncated variables is $o(1)$ uniformly.
Indeed we may move them into the first two consecutive blocks at
cost $o(1)$ in expectations of bounded functions. Conditional on
the first block, Lemma~\ref{lem:relabel} applies to the second.
The statistic is unchanged by relabeling the two shores.
Two independent uniform $c$-subsets intersect with probability
at most $c^2/q=o(1)$, so the variance of the truncated average
tends to zero. Uniform integrability of each term, again by row
permutation, proves the claim on sending $L$ to infinity.

Now start with a uniform $c$-board, order a uniform factorization
of it and make ordinary deletions from its complement until $q$
rows have been chosen. Relative to $G_q$ this changes the density
to $(1+o(1))Z_{[c]}$ uniformly, since the conditional continuation
is identical. For any event depending only on the final union
we may replace $Z_{[c]}$ in its integral by $\overline Z$ at
cost $o(1)$. Indeed the event is invariant under all slot
permutations, the density ratios for these permutations are
$1+o(1)$ uniformly, and the terms have bounded means. Thus the
change of initial law alters the final union law by $o(1)$ in
total variation.

Let $t_d$ denote the total variation distance from $U_d$ to
the law with density $W/m_d$ relative to $U_d$. For the modified
process apply the incidence comparison of Appendix~\ref{sec:incidence} to the unused boards from degree
$n-c$ to $n-q$. The initial complement is uniform, so the total
variation distance to uniform at the end is at most
\[
 \sum_{i=c}^{q-1}(t_{n-i}+t_{i+1})\le C/c+o(1)
\]
by Proposition~\ref{prop:inc-sum}. Indeed the original terminal
law and the uniform law dominate the same surviving submeasure.
Complementation preserves uniformity.
Taking the upper limit in $n$ and then letting $c$ grow proves
the lemma.
\end{proof}

\subsection{Ordinary paths to the midpoint}

For $h\in\{j,k\}$ let $g_h(A)$ be the mass assigned by $G_h$
to union $A$, and $G_h(x)$ its probability of the ordered
rectangle $x$ itself. We claim that for $x\sim G_h$
\begin{equation}\label{eq:ordinary-mid}
 \|g_h-U_h\|_{\rm TV}=o(1),\qquad
 M_hG_h(x)\longrightarrow 1\quad\text{in probability}.
\end{equation}
At time $q$ retain the common part of the residual distribution
and $U_{n-q}$, losing $o(1)$ mass by Lemma~\ref{lem:short}.
That is, take the smaller mass at each board and preserve the
conditional distribution of its past. Continue thinning as in
Appendix~\ref{sec:incidence}. From degrees $n-q$ down to $n-h$
the loss is $o(1)$ by Proposition~\ref{prop:inc-sum}, since both
indices of the errors are at least $q$ and the fixed lower cutoff
in that proposition may be taken arbitrarily large. The surviving
law is dominated at every step by the corresponding uniform
board law. This proves the total variation claim.

For the probability claim write $A_d$ for the unused board of
degree $d$. The first $q$ factors $W(A_d)/m_d$ have product
$1+o(1)$ uniformly by the same dense estimate used above.
On the surviving submeasure the integral of
\[
        \sum_{n-h<d\le n-q}|W(A_d)/m_d-1|
\]
is at most $2\sum_{n-h<d\le n-q}t_d=o(1)$ by domination.
Thus with probability tending to one under the original process
the sum is $o(1)$, whence the product is $1+o(1)$.
Taking reciprocals gives \eqref{eq:ordinary-mid}.

\paragraph{Joining two paths.}
Choose $A\sim U_j$. Independently given $A$, draw a path from
$G_j$ conditional on union $A$ and a path from $G_k$ conditional on
union $A^c=K_{n,n}-A$. These laws exist since every regular board
has a factorization. Concatenate the paths. This is a counting
device, with no efficiency requirement. Denote its law by $R$.
For $S=(x,y)$ split into the two ordered halves, we have
\[
 R(S)=\frac{G_j(x)G_k(y)}{N_j g_j(A)g_k(A^c)} .
\]
By \eqref{eq:ordinary-mid} the two marginal path laws under $R$
have total variation distance $o(1)$ to $G_j,G_k$, respectively.
Indeed only the mixing law of the union has changed.

Choose $\epsilon_n\downarrow0$ slowly enough that the set
$\mathcal T_h$ of rectangles $x$ of union $B$ satisfying
\[
 |M_h G_h(x)-1|\le\epsilon_n,\qquad
 |N_j g_h(B)-1|\le\epsilon_n
\]
has $G_h$-mass $1-o(1)$ for each height. This follows from
\eqref{eq:ordinary-mid} since $N_j=N_h$ and
$\E_{U_h}|N_j g_h-1|=2\|g_h-U_h\|_{\rm TV}$.
The set $\mathcal T$ of squares with both halves in the
corresponding sets has $R$-mass $1-o(1)$. Uniformly on $\mathcal T$,
$R(S)=(1+o(1))N_j/(M_jM_k)$. Hence
\begin{equation}\label{eq:good-halves}
 |\mathcal T|=(1+o(1))\frac{M_jM_k}{N_j}
            =(1+o(1))\prod_{d=1}^n m_d .
\end{equation}
In particular this proves the lower bound without using the
marked proposal.

\subsection{Why exceptional halves contribute negligibly}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Let $P$ be the uniform law on labeled squares. Add a reverse
history at the chosen square, giving the joint law $P_{\rm rev}(S,w)=P(S)R_S(w)$.
Extend the forward subprobability $Q$ by a failure state.
By Proposition~\ref{prop:mean-cover} and \eqref{eq:good-halves},
\[
 \KL(P_{\rm rev}\,\|\, Q)
 =\E_{P_{\rm rev}}\log T-\log |\cL_n|=O(1).
\]
In particular $P_{\rm rev}$ is contiguous with respect to $Q$. Indeed,
if $p$ and $v$ are the two probabilities of any event, grouping
the relative entropy into the event and its complement gives
$p\log(1/v)\le\KL(P_{\rm rev}\,\|\, Q)+\log 2$.
This remains true if we apply the same independent random
relabeling to both experiments.

Read rows in generation order, forgetting their labels. Under
$P_{\rm rev}$ this is still a uniform square, since the reverse order
is uniform and the remaining decorations sum to one.
We show that the first $h$ rows under this law are contiguous
with respect to $G_h$ for $h=j,k$. First consider just $q$ rows.
By exchangeability their law equals that at positions
$q+1,\ldots,2q$, also after independent uniform permutations
of columns and symbols. In the forward proposal all special
initial blocks have finished by time $q$. Given any prefix
reaching that point, the next $q$ draws are ordinary deletions.
Subsequent failures can only reduce the forward mass of an
event on this block. Thus after relabeling, by
Lemma~\ref{lem:relabel}, this mass is at most $1+o(1)$ times
the $G_q$ probability. Contiguity gives the assertion for the
first $q$ rows. This use of a later block avoids assuming any
symmetry of the rule for packing polygons.

Now suppose $G_h(E_n)\to0$. For each $q$-row prefix let $v$
be the probability of $E_n$ on completing to height $h$ by
ordinary matching draws. Choose $\eta_n\downarrow0$ slowly
enough that $G_q(v>\eta_n)\to0$, using $\E_{G_q}v=G_h(E_n)$.
The same exceptional set of prefixes has vanishing probability
under $P_{\rm rev}$ by the first step. On all other prefixes the forward
mass of $E_n$ in total is at most $\eta_n$, since the continuation
to the midpoint is ordinary. Applying contiguity to the event
$E_n\cap\{v\le\eta_n\}$ proves the assertion.

Consequently the first $j$ rows lie in $\mathcal T_j$ with
probability $1-o(1)$ under the uniform square law. By row
exchangeability the last $k$ rows likewise lie in $\mathcal T_k$.
Thus \eqref{eq:good-halves} counts a fraction $1-o(1)$ of all
squares. Lemma~\ref{lem:midpoint} gives the stated equivalent.
\end{proof}

\begin{corollary}\label{cor:half}
If $n-h\to\infty$, the first $h$ rows of a uniform square have
total variation distance $o(1)$ from $G_h$.
For every fixed $0<\delta<1$ and $h\le (1-\delta)n$, their law
is also within $o(1)$ in
total variation of the uniform law on $h$-row Latin rectangles.
\end{corollary}
\begin{proof}
We can now move the cut. Put $j=\min(n-h,D)$ and $k=n-j$.
Use Lemma~\ref{lem:short} with $q=j$. For $G_j$ the product
estimate is uniform by the short-prefix calculation. For $G_k$
the proof of \eqref{eq:ordinary-mid} still applies since every
index in the sums of errors is at least $j\to\infty$.
Thus the same two conclusions hold for this $j,k$.
The identity $M_jM_k/N_j=\prod_d m_d$ holds at every cut by
telescoping. Construct $R$ and $\mathcal T$ as before.
By \eqref{eq:good-halves} at this cut and Theorem~\ref{thm:count},
both $P$ and $R$ give mass $1-o(1)$ to $\mathcal T$ and on
this set their point probabilities have ratio $1+o(1)$ uniformly.
Thus their total variation distance is $o(1)$. Take the last
$k$ rows, use the marginal estimate for $R$ and project to the first $h$
of those $k$ rows, using exchangeability under $P$.

For the rectangle comparison put $Y=1/(M_h G_h(x))$ for $x\sim G_h$.
Then $Y\to1$ in probability by the path estimate above, stopping
at $h$ (for $h\le j$ use the uniform short-prefix bound).
The density of the uniform rectangle law is $Y/\E Y$.
It remains to prove uniform integrability. We give the details
so this comparison does not require an enumeration theorem for
rectangles.

Let $A$ be the used board after $1\le i\le h$ steps.
Each particular $i$-regular board has probability at most
\[
 \frac{\prod_{b=1}^i(b!)^{n/b}}{\prod_{d=n-i+1}^n V_d}
 =\exp\{-n\log\tbinom ni+O(n\log^2 n)\}
\]
by Br\'egman on its ordered factorizations, van der Waerden on
each path and Stirling's formula. This is at most
$\exp(O(n\log^2 n))$ times the probability of the same matrix
under independent Bernoulli entries of mean $i/n$.

Under this independent law let $s_r$ be the $r$th largest singular
value of $A-iJ$, with $J$ the all-$1/n$ matrix. Except on a set of
probability at most $\exp(-K n\log^2 n)$, for any fixed $K$,
\[
             s_r^2\le C_K n(1+\log^2 n/r)\qquad(1\le r\le n).
\]
Indeed let $L$ be the supremum of
$|\tr(P^{\mathsf T}(A-iJ)Q)|$ over $n\times r$ contractions $P,Q$
in operator norm. Taking singular vectors gives $L\ge r s_r$.
A $1/4$-net of that unit ball has size at most $9^{nr}$ by volume
comparison. Approximating each factor in turn leaves a net pair
attaining at least $L/2$. For a fixed pair the coefficient matrix
$PQ^{\mathsf T}$ has squared Frobenius norm at most $r$, so
Hoeffding's inequality bounds the probability of exceeding $t$
in absolute value by $2\exp(-2t^2/r)$. Union bounds over pairs
and ranks give the display.

Choose $K$ large enough to transfer this estimate to every prefix
under $G_h$ with total failure probability at most $\exp(-n\log^2 n)$.
For the remaining board of degree $d=n-i\ge\delta n$ its centered
normalization is $-(A-iJ)/d$, of norm $O_\delta(\log n/\sqrt n)$
and quartic trace $\sum_r s_r^4/d^4=O_\delta(1/n)$.
Hence $\log(W/m_d)=O_\delta(1/n)$ by the quartic and Gamma
expansions in Lemmas~\ref{lem:high-scalar} and~\ref{lem:midpoint}.
Indeed the expansion for an individual board needs only the stated
norm and trace bounds, and \eqref{eq:dense-mean-correction}
extends to $d\ge\delta n$ by using \cite[Theorem B]{TY} on
the board itself for $d<n/2$. Thus $Y=\prod_{d>n-h}W(A_d)/m_d$
is bounded by a constant on this event, whereas everywhere it is
at most $\exp(O_\delta(n\log n))$ by Br\'egman and van der Waerden.
This proves $L^1$ convergence and the second assertion.
\end{proof}

%% file: relabel.tex
\begin{lemma}[Relabeling a short block]\label{lem:relabel}
Let $B$ be any simple $b$-regular board, with $b,q=O(D^2)$.
From $K_{n,n}-B$ delete $q$ successive uniform perfect matchings.
Apply independent uniform permutations of the columns and of the
symbols to the whole ordered tuple. At each ordered tuple of $q$
pairwise disjoint perfect matchings the resulting probability is
$1+o(1)$ times the probability for ordinary uniform deletions
from $K_{n,n}$, uniformly in $B$ and the tuple.
\end{lemma}

\begin{proof}
Fix the tuple, with union $C$. Average over its inverse relabelings.
The reference law is invariant. For each relabeling avoiding $B$,
the log ratio of its deletion probability to the reference probability
is
\[
 \sum_{i=0}^{q-1}\bigl((b+i)-i+O((b+q)^2/n)\bigr)=bq+o(1)
\]
by Lemma~\ref{lem:v2-weighted-dense} on the two residual boards.
Conflicting relabelings have probability zero under the depleted law.

Put $m=bq$. Given the inverse column permutation $\pi$, the forbidden
images of symbol $s$ under the inverse symbol permutation are
\[
 F_s=\bigcup_{i\in N_C(s)}N_B(\pi(i)).
\]
The forbidden board has maximum degree at most $m$ on both sides,
by also tracing these two steps backwards. Write
$\Delta=\sum_s(m-|F_s|)$. Lemma~\ref{lem:v2-weighted-dense}
on the allowed board gives conditional avoidance probability
$\exp(-m+\Delta/n+O(m^2/n))$.

Each union deficit is at most the sum of pairwise intersection sizes.
Two distinct random columns of $B$ have expected intersection
$b(b-1)/(n-1)$, so $\E\Delta\le n\binom q2 b(b-1)/(n-1)=O(m^2)$.
Swapping two images of $\pi$ changes at most $2q$ unions, each
in size by at most $b$. Expose the images in order. Conditional on
the past, completions for any two choices of the next image are
paired by transposing these images. Thus each increment of the
martingale of conditional expectations of $\Delta$ has conditional
range of length at most $2m$. Applying Hoeffding's lemma at $1/n$
at each step gives
\[
 0\le\log\E e^{\Delta/n}\le \E\Delta/n+m^2/(2n)=o(1).
\]
The avoidance probability is therefore $\exp(-bq+o(1))$,
canceling the deletion ratio.
\end{proof}

%% file: flattening-v2.tex
\section{Exact flattening at several scales}\label{gate:multi-v2}

We work first on an arbitrary finite set of $N$ targets. A trial proposes a
target $s$ and decoration $w$, or returns null. Let $Q(s,w)$ be its
forward atom, and $R_s(w)$ the atom in a normalized reverse experiment
at $s$. Both include exactly the stated random labels, marks, and
sampling choices of the construction; internal runtimes are not part
of the decoration. We discard forward atoms outside reverse support
and require $R_s(w)>0\Rightarrow Q(s,w)>0$. Write
\[
 T(s,w)=\frac{R_s(w)}{Q(s,w)},\qquad z(s,w)=\frac{H}{T(s,w)} .
\]
The deterministic positive rational $H$ is common to all targets.
For Latin squares the previous estimates allow a rational $H=\Theta(X_n)$ satisfying
\begin{equation}\label{gate:hyp-v2}
 \mathbb E_{R_s}\log z\ge0\quad(\text{every }s),\qquad H/N=O(1).
\end{equation}
The mean bound will guarantee a final correction of bounded size. The ratio $H/N$ controls the expected number of restarts. The procedure needs neither the mean nor $N$ as input, and it also works with a larger $H/N$. Fix a known integer $M\ge2$
with $\log z\le M$ on every reverse history; no corresponding
pointwise lower bound on $\log z$ is needed. For our proposal a
polynomial $M$ suffices. For example, conditional on the public word
and order (whose probabilities cancel), the reverse experiment takes
$O(n)$ matching or coloring marks, each with atom at least
$1/[(n!)^{O(1)} 2^{O(n)}]$, and $O(n)$ independent binary packing
choices. A capped cubic coloring atom satisfies this same crude
bound. Eligible forward probabilities are at most one, and
$\log H=O(n^2\log n)$. We can use $M=n^4$ for all sufficiently large
$n$, with no unknown coefficient needed in this choice.

\begin{lemma}[Multiscale exact flattening]\label{gate:multiscale-v2}
Suppose a forward trial followed by its soft coin of bias $T/(T+a)$,
and a fresh reverse trial at a prescribed $s$ followed by its soft
coin of bias $a/(a+T)$, each cost at most $W$ in expectation,
uniformly for $a=H/2^j$, $0\le j\le\lceil\log_2M\rceil$.
Assume the mean-log inequality in \eqref{gate:hyp-v2}. There is an
exactly uniform sampler of expected total cost
\[
 O\!\left((W+\log^2(2M))(1+H/N)\log^2(2M)\right)
\]
apart from preparing the common inputs. In particular a polynomial
bound on $M$ does not cost a power of $n$.
\end{lemma}

\begin{proof}
Put $J=\lceil\log_2M\rceil$, $m_j=2^j$, $m=m_J$, $u=1/64$, and
\[
 f_j(s)=\mathbb E_{R_s}\frac{z}{1+z/m_j},\qquad
 g_j(s)=f_j(s)/m_j,\qquad r_j(s)=\frac{u}{u+f_j(s)} .
\]
On scale $H/m_j$ the soft forward proposal gives exactly $f_j(s)/H$
mass at $s$; this is the atom identity
$Q T/(T+a)=R_s/(T+a)$. One fresh soft reverse experiment is a
$g_j(s)$-coin. Define $q_s=\mathbb E_{R_s}(1/T)$ only for the proof.
Then $\sum_s q_s\le1$, $\mathbb E_{R_s}z=Hq_s$, and
$0<f_j(s)\le\min(m_j,Hq_s)$. Jensen also gives $Hq_s\ge1$.

The first test alone leaves a bias, since $f_j(s)$ can depend on $s$.
We will use the $r_i$ tests to make the mass at each level a difference
of successive products. The last level must supply the remaining product,
so we first show that $f_J(s)$ is bounded away from zero.

For $v\ge2$ and $t\le v$ we have
\[
 \frac{e^t}{1+e^t/v}\ge \frac{1+t}{3}.
\]
When $t\le\log v$ use $e^t/2$ and $e^t\ge1+t$ (a negative right
side is automatic); otherwise use $v/2\ge(1+t)/3$. Thus
$f_J(s)\ge1/3$ for every $s$.

Choose $j$ uniformly in $\{0,\ldots,J\}$ and run its soft forward
proposal. Upon receiving an $s$, require fresh independent $r_i(s)$
tests to pass for $i=0,\ldots,j-1$, stopping at the first failure.
For $j<J$ require one more $r_j$ test. For $j=J$ instead require a
test of bias $u/f_J(s)$. Output $s$ iff all required tests passed.

To implement each $r_i$, repeatedly pick a fair side, try its
$u/m_i$ or $g_i$ coin, and pass exactly when the $u/m_i$ side wins first. This
costs $O(m_i)$ coin calls uniformly. The last test requires the
odds $u/f_J$ of this same race at level $J$. We implement it by
a nearest-neighbor walk, using the multiplier change of Huber
\cite[Section~2, Lemma~2, kernel $K_{2,\alpha}$]{Huber}.

Write $r=u/f_J\le3/64$. Start at height $i=1$ with multiplier
$C=1$ in stage $d=0$. Put $b_d=32\cdot 2^d$ and $a_d=1+2^{-d-2}$.
Below $b_d$, race the coins $Cu/m$ and $g_J$ as above. Move down
one on a win by the first and up one otherwise. At zero return
success. At $b_d$ continue with probability $a_d^{-b_d}$ and
otherwise return failure. On continuation keep the height,
multiply $C$ by $a_d$ and advance one stage.

Throughout, $C\le\exp(\sum_{d\ge0}2^{-d-2})<2$.
The probability of moving down is $Cr/(1+Cr)$, so
$(Cr)^i$ is a martingale during the walk. Its expectation is
preserved also at the barrier, taking value zero on failure.
Each stage has uniformly positive upward drift and takes $O(b_d)$
steps in expectation, by stopping first at a bounded time and
using the height bound $b_d$. The continuation probability is at
most $e^{-6}$. Thus termination is almost sure, and bounded
convergence gives success probability $r$.

The parameters have $O((d+1)^2)$ bits. Implement continuation by
at most $b_d$ independent $1/a_d$-coins. Each step costs $O(m)$
race attempts in expectation. Summing against the probability
$e^{-6d}$ bounding entry to stage $d$ absorbs both $b_d$ and any
fixed polynomial in $d+1$. Including rational arithmetic on the
scale and multiplier, the expected cost of the final test when
invoked is $O(m(W+\log^2(2M)))$.

Conditional on choosing level $j<J$, the output mass at $s$ is
\[
 (f_j/H)\prod_{i\le j}r_i
     =(u/H)(1-r_j)\prod_{i<j}r_i.
\]
At level $J$ it is $(u/H)\prod_{i<J}r_i$. Summing telescopes:
each target receives $u/[H(J+1)]$, exactly.

It remains to charge expensive tests, not simply multiply by their
worst-case cost. Let $B=\{s:Hq_s>m^4\}$, a proof-only set of at most
$H/m^4$ targets. At any level the first-gate mass of $B$ is at most
$(m/H)|B|\le m^{-3}$. Even running every test thereafter costs
$O(m(W+\log^2(2M)))$ on these targets. On all other $s$ put
$K=\log(8m^4)$. Since $(t-K)_+\le e^{t-K}$,
\[
 \mathbb E_{R_s}\min(\log z,K)\ge -e^{-K}Hq_s\ge-1/8 .
\]
Monotonicity and the scalar inequality applied at
$\min(\log z,K)$ give $f_i(s)\ge7/24>1/4$ when $m_i\ge\max(2,K)$.
Then $r_i\le1/17$. Up to the first such $i_0$ the sum of the
worst-case test costs is $O((W+\log^2(2M))\log(2m))$.
Thereafter reaching $i$ costs a probability factor at most
$17^{-(i-i_0)}$; its conditional work grows only as $2^i$.
This bound includes the final inversion. If there is no $i_0$ then
$m<K$ and the same cost bound holds. The first-gate masses form a
subprobability, so these conditional estimates prove the same bound
per complete trial. Independent restarts have a.s. finite stopping
time; the mean number is $H(J+1)/(uN)$. Renewal gives the stated
total expectation even when cost correlates with the success of an
individual trial.
\end{proof}

%% file: complexity-v2.tex
\input{flow}
\input{visits}
\input{fast}
\input{tapes}
\input{engine}
\input{correction}
\input{probes}
\input{ratios}
\input{scaffold}
\input{lifted}
\input{sptapes}
\input{bootstrapping}
\input{batching}
\input{typical}
\input{conclusion}

%% file: flow.tex
\section{Transport between matching classes}\label{sec:matching-flow}

We need estimates of the relative frequencies of many rare events in a
single run of a matching chain. A spectral gap bound alone can lose a
factor comparable to the reciprocal of the event probability. We will
instead control the mean square of a centered function even after
conditioning on any one of the events.

Give the edges of $K_{s,s}$ positive activities $\lambda_{ab}$, with
$s\ge2$. Write $\lambda(M)$ for the product on a matching $M$.
Our states are the perfect matchings, forming a class $\mathcal P$,
and the near-perfect matchings, grouped into classes $\mathcal N_{ab}$
by their two unmatched vertices, or \emph{holes}, $a$ on the left
and $b$ on the right. Put
\[
 Z_A=\sum_{M\in A}\lambda(M),\qquad
 P=Z_{\mathcal P},\qquad N_{ab}=Z_{\mathcal N_{ab}}.
\]
For hole weights $w_{ab}>0$, give a perfect state mass $s^2\lambda(M)$
and a state in $\mathcal N_{ab}$ mass $w_{ab}\lambda(M)$.
Normalize to get $\pi$, and write $\pi_A$ for its conditional law on
$A$. Thus $\pi_A(M)=\lambda(M)/Z_A$ there. We call the weights good if
\begin{equation}\label{eq:good-holes}
 \frac{P}{2N_{ab}}\le w_{ab}\le\frac{2P}{N_{ab}}
 \qquad\text{for all }a,b .
\end{equation}
With good weights the total mass lies between $3s^2P/2$ and $3s^2P$.
The multiplier $s^2$ therefore gives $\pi(\mathcal P)\ge1/3$ while
every class still has probability at least $1/(6s^2)$.

Use the lazy proposals of Jerrum, Sinclair and Vigoda
\cite[pp.~678--679]{JSV} with the perfect-state multiplier of
Chen et al.\ \cite[Section~3.1]{CGVY}. We allow either endpoint
to propose an addition or deletion, doubling its proposal rate
relative to their convention.
Hold with probability $1/2$. Otherwise select a uniform vertex.
In a perfect matching propose deleting its edge. In a near-perfect
matching, if the selected vertex is a hole, propose joining the holes.
Otherwise propose replacing its matched edge by the edge joining the
selected vertex to the hole on the opposite shore. Call this a slide.
Accept a proposal $M'$ from $M$ with probability
$\min(1,\pi(M')/\pi(M))$. The proposals are symmetric.
For the resulting reversible kernel $K$, each directed move
$t=(M,M')$ between distinct neighbors has flow
\[
 Q_t=\pi(M)K(M,M')\ge\frac{\min(\pi(M),\pi(M'))}{4s}.
\]
Indeed, a slide has one proposing vertex and a deletion or addition
has two. Put $\pi f=\E_\pi f$ and
\[
 \mathcal E(f)=\langle f,(1-K)f\rangle_\pi
 =\tfrac12\sum_{t=(M,M')}Q_t(f(M)-f(M'))^2 .
\]

\begin{lemma}\label{lem:transport}
With good weights, for every class $A$ and every real function $f$,
\[
 \E_{\pi_A}(f-\pi f)^2\le B_s\mathcal E(f),\qquad
 B_s=5000s^3(1+\lceil\log_2(s+2)\rceil).
\]
In particular the inverse spectral gap is at most $B_s$.
\end{lemma}
\begin{proof}
We give the comparison in detail because we will need the load at
individual moves, including on sparse supports. The path coupling
is that of Chen, Vigoda and Yang \cite[Lemma~13]{CVY}.
We use the routing energy and two-ended path of Chen et al.\
\cite[Sections~5--6, especially Lemmas~6, 26, 30 and~33]{CGVY}
and a recoloring related to \cite[Lemma~6.2]{BSVV}.
For perfect pairs, conditioning on the union lets us bound variance
by flipping one cycle at a time.

\paragraph{The comparisons.}
Draw $I\sim\pi_A$ and independently $F\sim\nu=\pi_{\mathcal P}$.
Keep both copies of every common edge in the multiset $D=I\uplus F$.
If $A$ is a near-perfect class, $D$ has a unique path between the
original holes. Its edges alternate, with both end edges in $F$.
Flip this path in $I$ to obtain a perfect matching $J$, leaving all
other components unchanged. Then $J\sim\nu$. Indeed, exchanging the
path edges between the two matchings and placing the near-perfect one
first again is an involution preserving the product of activities.
We will bound $\E(f(I)-f(J))^2$.

For $A=\mathcal P$, condition on $D$. On every cycle of length at least
four there are two choices for the alternating assignment of its edges
to $I,F$. The choices are independent fair bits since all assignments
have the same product of activities. Doubled edges give no choice.
Write $I^C$ for $I$ flipped on one such cycle $C$. Centering at the
common conditional mean gives
\[
 \E[(f(I)-f(F))^2\mid D]\le4\Var(f(I)\mid D)
 \le\sum_C\E[(f(I)-f(I^C))^2\mid D].
\]
The second inequality is variance tensorization on independent bits.
Equivalently, in the orthonormal parity expansion each nonconstant
coefficient contributes four times its square on the right for each
bit on which its parity depends. The leftmost term averages to
$2\Var_\nu f$.

\paragraph{Moving along one component.}
Order the path from its left hole to its right hole. On a path of
$2k+1$ edges slide from either end, adding the desired
end edge and removing its neighboring edge. After $k$ slides join
the holes. For a cycle first delete a deterministically chosen edge
of $I$ on it, then apply the same procedure to the remaining odd path.
The current holes delimit the part still to be filled.

After $j$ slides distribute the unit flow uniformly over the $j+1$
possible counts of slides from the left. This holds initially. At
count $i$ with $j<k$ send the fraction $(i+1)/(j+2)$ to a left slide and the
rest to a right slide. The incoming mass at each count at the next
layer is then $1/(j+2)$. At $j=k$ send all mass to the closing move.
A given pair of counts determines the same matching in every order
of slides. Conversely, the positions of the holes on the ordered path
identify both counts. Thus each directed move occurs in at most one
place in this flow. The sum of squared flow amounts in layer $j$ is
at most $1/(j+1)$. Including a possible opening deletion, the sum
over the whole flow is at most $1+\sum_{j=0}^k 1/(j+1)\le2+\log s$.
Telescoping the differences of $f$ against these flow amounts and
applying Cauchy--Schwarz bounds the squared difference between the
endpoints by
\[
 (2+\log s)\sum_{t=(M,M')\ \mathrm{used}}(f(M)-f(M'))^2 .
\]
Each move in the support is counted once, regardless of the number
of ways of reaching it.

\paragraph{How much weight can use one move?}
Fix the original class $A$ and a directed move $t$. Sum
$\lambda(I)\lambda(F)/(Z_A P)$ over pairs and chosen components
using $t$. For either endpoint $M$ of this move, of class $B$, we
claim that this sum is at most $4\lambda(M)/Z_B$.

Given $D$ and $t$, a changed edge identifies the component. Off that
component $I$ agrees with $M$. The path coloring is forced by its
ends and a cycle has at most two colorings. Thus there are at most
two inputs for each recovered $D$. For an addition or deletion,
subtracting the perfect endpoint from $D$ leaves a matching in $A$.
The sum is at most twice the conditional mass of the perfect endpoint.
This also bounds it by twice the conditional mass of the near-perfect
endpoint since $\lambda_{ab}N_{ab}\le P$ by inserting the joining edge.

For a slide, interchange shores if necessary so the left hole moves. At the chosen endpoint
$M$ let the holes be $a,c$, and let $ab$ be the edge present at the
other endpoint in place of $a'b$. Here $b$ is the selected vertex.
Subtract $M$ and one copy of $ab$ from $D$. If $c$ was an original
hole we are left with a matching $L$. Otherwise $c$ still has degree
two. Remove one more edge $xc$ there, choosing deterministically
with $x\ne a$. This is possible since $c$ is on the active simple
path or cycle. Again the remainder is a matching $L$.

More explicitly, for $A=\mathcal P$ the holes of $L$ are $x,b$.
For $A=\mathcal N_{yz}$ they are $y,b$ if $c=z$, and $y,x,b,z$
otherwise. Indeed $b$ has both its edges removed and could not
have been an original hole. An original left hole $y\ne a$ has
no remaining edge after subtracting $M$, so any removed edge $xc$ has
$x\ne y$. These degree
counts also apply when $y=a$.

For fixed $M,t,A$, the removed edges and $L$ recover $D$. We claim
that the sum over distinct records $(x,L)$ satisfies
\[
 N_{ac}\sum_{x,L}\lambda_{ab}\lambda_{xc}\lambda(L)
 \le 2P Z_A ,
\]
omitting $x$ and its edge factor when $c$ was an original hole.
Superpose $L$, a matching missing $a,c$, and the removed edge or
edges. Every vertex has degree two except the original holes of $A$,
which have degree one. Recolor the resulting path, if present, and
each cycle touched by a removed edge, alternating deterministically
to obtain an ordered pair consisting of a perfect matching and a
matching in $A$. Keep the original
colors on untouched cycles. The product of activities is unchanged.
In the output $ab$ is known and there are at most two choices for
$xc$. After deleting the specified edges the original colors on each
remaining path segment are forced by the prescribed holes at its
ends. Doubled edges introduce no ambiguity. Thus the construction
has at most two preimages, proving the inequality. Multiplying by
$\lambda(M)$, dividing by $P Z_A$ and allowing the two possible
inputs for $D$ proves the claim at this endpoint. The argument
applies separately at the other endpoint.

\paragraph{Conclusion.}
Since $\pi(B)\ge1/(6s^2)$, the weight using $t$ is at most
$24s^2\min(\pi(M),\pi(M'))\le96s^3Q_t$. Summing the squared
differences gives, with $D_s=192s^3(2+\log s)$,
\[
 \E(f(I)-f(J))^2\le D_s\mathcal E(f)
 \quad(A\ne\mathcal P),\qquad
 2\Var_\nu f\le D_s\mathcal E(f).
\]
Centering first at $\nu f$ gives
$\E_{\pi_A}(f-\nu f)^2\le3D_s\mathcal E(f)$ for every $A$.
Averaging over the classes also bounds $(\pi f-\nu f)^2$ by
$3D_s\mathcal E(f)$. Centering instead at $\pi f$ now costs at
most $12D_s\mathcal E(f)\le B_s\mathcal E(f)$.
Averaging once more gives the spectral gap assertion.
\end{proof}

%% file: visits.tex
\subsection{Counting visits to individual classes}

A hole class can have mass of order $s^{-2}$. Using only the gap to
estimate its relative frequency would cost a factor of order $s^2$.
The conditional bound in Lemma~\ref{lem:transport} avoids this loss.
For the matching algorithms below put $u=n\ell^3$ and $\delta=2^{-u}$.

\begin{lemma}\label{lem:visits}
Under the hypotheses of Lemma~\ref{lem:transport}, let $N_A$ count
visits to a class $A$ in $T$ consecutive states of the chain started
at $x_0$. With $p=\pi(A)$ and $0<\epsilon\le1/2$, we have
\[
 \Pr(|N_A-pT|\ge\epsilon pT)
 \le 2\pi(x_0)^{-1/2}\exp(2-c\epsilon^2 T/B_s)
\]
for an absolute $c>0$. For a stationary start omit $\pi(x_0)^{-1/2}$.
For an arbitrary subset of mass $p>0$ the same bounds hold with
$B_s/p$ in place of $B_s$.
In particular, if $s\le n$ and $\pi(x_0)\ge\exp(-O(n\log n))$, then
$T=n^4\ell^5$ suffices to estimate all class probabilities to relative
error $1/200$ except with probability at most $\delta^{20}$, for all
sufficiently large $n$.
\end{lemma}

\begin{proof}
Write $B=B_s$ for a class and $B=B_s/p$ for a general subset.
In either case $pB\ge1$ and $\E_{\pi_A}(f-\pi f)^2\le B\mathcal E(f)$,
using the gap bound for a general subset. Expanding about $\pi f$ and
using $\Var_\pi f\le B\mathcal E(f)$ gives, for $0<\eta<1$,
\[
 \left|\E_{\pi_A} f^2-\|f\|_{2,\pi}^2\right|
 \le \eta\|f\|_{2,\pi}^2+(2B/\eta)\mathcal E(f).
\]
Take $\eta=\epsilon/8$, $\theta=\pm\eta/(16pB)$ and let $D$ multiply
by $\exp(\theta\one_A/2)$. For $f=Dh$,
\[
 \langle h,DKDh\rangle_\pi
 =\|h\|_{2,\pi}^2+(1-e^{-\theta})p\,\E_{\pi_A} f^2-\mathcal E(f).
\]
Since $2Bp|1-e^{-\theta}|/\eta\le1$, the energy absorbs the error.
For $\theta>0$ use $\|f\|_{2,\pi}^2\le e^\theta\|h\|_{2,\pi}^2$,
and for $\theta<0$ reverse that inequality. Laziness makes $DKD$
positive semidefinite, so its operator norm on $L^2(\pi)$ satisfies
\[
 \log\|DKD\|\le p(e^\theta-1)(1+\eta\,\mathrm{sgn}(\theta))
 \le p\theta+2\eta p|\theta|.
\]
If $g$ is the initial density relative to $\pi$, then
$\E e^{\theta N_A}=\langle g,D(DKD)^{T-1}D\one\rangle_\pi$.
Cauchy--Schwarz and the exponential Markov inequality with the two
signs give the asserted tails since $\|g\|_{2,\pi}$ is
$\pi(x_0)^{-1/2}$ or one, respectively. Finally
$T/B_s=\Omega(n\ell^4)$ for $s\le n$, enough for a union bound over
the $1+s^2$ classes.
\end{proof}

%% file: fast.tex
\subsection{Faster mixing from permanent minors}

For the boards below, a single common hole weight is accurate
throughout an interpolation from the complete board. The same
estimates on minors reduce the weight carried by each move in
Lemma~\ref{lem:transport}. Both savings matter when many different
boards occur in one history.

\begin{lemma}\label{lem:fast-minors}
Let $\Lambda=(\lambda_{ab})$ be an $s$-by-$s$ activity matrix,
$2\le s\le n$, and $P=\per\Lambda$. Consider either of the following
cases.
\begin{enumerate}[label=(\roman*)]
\item Let $A$ be a zero-one $d$-regular board with $d\ge\ell^3$ and
$\|A/d-J_s\|_{\rm op}\le1/2$, where $J_s$ has all entries $1/s$.
Give its edges activity one and its other cells a common activity
$t\in[0,1]$. Put $r=d+(s-d)t$.
\item Suppose $0\le\lambda_{ab}\le1$ and all row and column sums
of the deficits $1-\lambda_{ab}$ are at most $q\le s/100$.
Put $r=s$. In particular this covers the same interpolation for
a board missing at most $s/100$ cells in each row and column.
\end{enumerate}
Let $N_{ab}$ denote the permanent after deleting row $a$ and column
$b$, and $N_{ax;bz}$ the permanent after deleting distinct rows
$a,x$ and distinct columns $b,z$. Uniformly for sufficiently large $n$,
\[
 \frac{3P}{4r}\le N_{ab}\le \frac{4P}{3r},\qquad
 0<N_{ax;bz}\le\frac{4P}{r^2}.
\]
More precisely, $rN_{ab}/P$ equals $1+O(\ell^2/d)$ in (i) and
$1+O(q/s)$ in (ii). Thus for ordinary uniform deletion in (i) at
$t=0$, each allowed edge has probability
$d^{-1}(1+O(\ell^2/d))$.
\end{lemma}

\begin{proof}
In both cases $P>0$ by Hall's theorem. For (i) we use an alternating
cycle switch, allowing the distinguished
cells to have zero activity. For a set $E$ of at most two disjoint
cells, let $H_E$ be the permanent after deleting their endpoints.
Equivalently, sum over permutations $M$ containing $E$, giving each
the weight $w_E(M)$ obtained by omitting the factors in $E$.
We compare $H_E$ and $H_{E\cup\{ab\}}$ for $|E|\le1$ and $ab$
disjoint from $E$.

For every permutation $M$, on the row indices put
\[
 U_{xy}=\lambda_{x,M(y)}/r .
\]
This matrix is doubly stochastic and
$\|U-J_s\|_{\rm op}\le(1-t)d/(2r)\le1/2$, since permuting the
columns preserves the norm. Every positive power has maximum
entry at most $1/r$. Powers of order at least $m=4\ell$ have
all entries $1/s+O(2^{-m})$. These estimates apply even if
some cells of $M$ have activity zero.

Put $h=2m+2$. Between fixed distinct endpoints the total $U$-weight
of simple paths of length $h-1$ avoiding the row of $E$, if present,
is $(1+O(\ell^2/r))/s$ when neither endpoint is that row.
The same holds for simple cycles of length $h$ rooted at a given
row outside $E$. To see this, for a walk of length $l$ from $u$ to
$v$, the weight with a specified repetition at gap $i$ is at most
\[
 \max_x (U^i)_{xx}\,(U^{l-i})_{uv}.
\]
Exclude the prescribed coincidence at the ends of a cycle.
Both exponents are now positive and one is at least $m$, so the
bound is $O(1/(sr))$. A specified internal visit to the excluded
row has the same bound by splitting the walk there. Sum over
$O(h^2)$ choices.

For $M$ containing $E$ but avoiding $ab$, take such a path
$v_0=M^{-1}(b),\ldots,v_{h-1}=a$.
Set $M'(v_i)=M(v_{i+1})$ with indices taken modulo $h$, leaving
all other assignments unchanged. Then $M'$ contains $E$ and $ab$.
The reverse switch follows the rooted cycle
$a,v_{h-2},\ldots,v_0,a$ for $M'$. This bijection pairs the
following weights exactly.
\[
 w_E(M)\prod_{i=0}^{h-2}\lambda_{v_i,M(v_{i+1})}
 =
 w_{E\cup\{ab\}}(M')\prod_{i=0}^{h-1}\lambda_{v_i,M(v_i)} .
\]
Neither side uses the distinguished factor $\lambda_{ab}$.
Summing and restoring the path and cycle factors $r^{h-1}$ and
$r^h$ gives, with $H'=H_{E\cup\{ab\}}$,
\[
 H_E-\lambda_{ab}H'=rH'(1+O(\ell^2/r)).
\]
In particular $H_E>0$ implies $H'>0$ and
$H'/H_E=(1+O(\ell^2/r))/r$. Apply this once and then twice.

For (ii) use the minor comparison from the proof of
Lemma~\ref{lem:v2-weighted-dense}. We give the constants because
the deficit here can be a fixed fraction of the side. In the
original matrix or after deleting one row and column, let $a$ be
the current side and $Z$ the permanent. For $a\ge2$, the minors
$Z_{ij}$ with fixed deleted row satisfy
\[
 Z_{ij}\ge c Z_{ik},\qquad c=1-\frac{q}{a-1-2q}.
\]
Indeed, redirect the row using column $j$ to the missing column
$k$ in a matching counted by $Z_{ik}$. The expected fractional
loss is at most $q/(a-1-2q)$ by the edge marginal bound in that
proof. One can first replace zero entries by positive entries
and then take a limit. Row expansion gives
\[
 \frac{c}{a}\le\frac{Z_{ij}}Z\le \frac{1}{c(a-q)} .
\]
Here $c\ge 29/30$ since $a\ge2$ and $s\le a+1$.
For $a=s$ this gives the stated first-order estimate and bounds.
For $a=s-1$ the upper bound is at most $3/s$, also valid if
$a=1$ by direct calculation. Applying the two comparisons in
succession proves the remaining claim.
\end{proof}

\begin{lemma}\label{lem:fast-gap}
Under the hypotheses of Lemma~\ref{lem:fast-minors}, a common
hole weight $r$ is good, as is $r$ rounded down to the nearest
power of $65/64$. For any good weights, the class bound of
Lemma~\ref{lem:transport} and the inverse gap bound both hold with
\[
 B'_{s,r}=20000s^3(2+\log s)/r
\]
in place of $B_s$. When some activities vanish, restrict the
chain to positive-weight states and reject proposals of zero weight.
\end{lemma}

\begin{proof}
The weight assertion follows from the one-pair bounds. The paths
used in Lemma~\ref{lem:transport} still connect the positive states,
since they only use edges of the two input matchings.
We refine the estimate of the total weight of comparisons using
a fixed directed move. As in that proof, fix the initial class $A$,
sum $\lambda(I)\lambda(F)/(Z_A P)$ over inputs and selected
components using the move, and denote the sum by $S$.

For an addition or deletion, with perfect endpoint $M_+$ and
near-perfect endpoint $M_-$, the preceding encoding gives
$S\le2\lambda(M_+)/P$. This is at most $6\pi(M_+)$.
It is also at most $2\lambda(M_-)/P$ since the added activity
is at most one.

For a slide take either endpoint $M$, with holes $a,c$, and use
the notation of Lemma~\ref{lem:transport}. After interchanging
shores if necessary the move uses $ab$ at the other endpoint.
The removed edges and the remaining matching recover the union
multiset, and each record has at most two inputs. The three possible
sets of remaining holes therefore give
\[
 S\le \frac{2\lambda(M)\lambda_{ab}}{P Z_A}
 \begin{cases}
 \sum_x\lambda_{xc}N_{xb},& A=\mathcal P,\\
 N_{yb},& A=\mathcal N_{yz},\ c=z,\\
 \sum_{x\ne y}\lambda_{xc}N_{yx;bz},&
                A=\mathcal N_{yz},\ c\ne z .
 \end{cases}
\]
In the last case $b\ne z$ because the vertex selected for a slide
has lost both incident edges in the encoding. The column sum
is at most $r$. Thus the three entries are at most $2P$, $2P/r$
and $4P/r$ respectively. Since $Z_A=P$ in the first case and
$Z_A\ge P/(2r)$ in the others, $S\le16\lambda(M)/P$.

At any near-perfect endpoint this last bound is at most
$32\lambda(M)/(rN_{ac})\le192s^2\pi(M)/r$. The bound for the
perfect endpoint also fits this estimate in terms of $\pi(M)$.
Consequently $S\le768s^3 Q_t/r$ for the directed move $t$.
The squared-flow sum and centering in Lemma~\ref{lem:transport}
now give the class bound with constant
$12\cdot2\cdot768s^3(2+\log s)/r\le B'_{s,r}$.
Average over classes for the gap.
\end{proof}

%% file: tapes.tex
\subsection{Simulating the matching chain on sequential tapes}

\begin{lemma}\label{lem:tapes}
Fix one phase on a board of side $2\le s\le n$. Suppose the positive
edge activities take a constant number of rational values of
$\widetilde O(n)$ bits. Let the perfect multiplier be $s^2$ and the
hole multipliers be $\gamma^{e_{ij}}$ for a positive rational $\gamma$
of polylogarithmic bit length and integers $\max_{ij}|e_{ij}|=\widetilde O(n)$.
For $b=64u$ there is a chain using $2b$ independent fair bits per
transition whose one-step law from every state differs from the
lazy Metropolis law by $O(s2^{-b})$ in total variation.
On a fixed number of sequential tapes, setup takes $\widetilde O(n^3)$
bit operations and $T$ transitions take $\widetilde O(nT)$ additional
expected bit operations for any polynomial horizon $T$.
The simulation can report the hole class, counts of edges of each
type, and the matching at each time within this bound.
\end{lemma}

\begin{proof}
Given a uniform $b$-bit integer $U$, set $q=\lfloor 4sU/2^b\rfloor$.
Hold for $q\ge2s$. Otherwise $q$ names one of the $2s$ vertices.
In a perfect state propose removing its incident edge.
In a near-perfect state propose joining the holes if the vertex is
a hole, and otherwise swapping its mate for the opposite hole.
For a uniform token on $\{0,\ldots,4s-1\}$ these are exactly the lazy
proposals, since each matched edge in a perfect state and the pair
of holes in a near-perfect state can each be selected in two ways.
For a proposed move of Metropolis acceptance probability $p$, accept
if a fresh uniform $b$-bit integer is below $\lfloor 2^b p\rfloor$.
The token bins differ from their ideal probabilities by at most
$2^{-b}$ each and the acceptance error is at most $2^{-b}$.

The ratio of the proposed mass to the old mass has the form
\[
 s^{2a}\gamma^h\,\lambda_{\rm in}/\lambda_{\rm out},
 \qquad a\in\{-1,0,1\},\quad |h|\le2\max_{ij}|e_{ij}|,
\]
with activity one for an absent edge. Thus there are only
$\widetilde O(n)$ keys. For each, compute the ratio by repeated
squaring and form the acceptance threshold by integer division,
using $\widetilde O(n^2)$ bit operations on $\widetilde O(n)$-bit
integers. Store a short table of the leading
$\min(b,\lceil 4\log_2(2n)\rceil)$ threshold bits, with a flag for
certain acceptance. A sequential scan costs $\widetilde O(n)$.
On equality of these prefixes, recompute the full threshold and
compare all $b$ bits. For $b$ longer than the prefix this extra
work is needed with probability at most $(2n)^{-4}$ conditional on
the proposed move. If the prefix is already complete, equality
means rejection. Hence this procedure implements the specified
dyadic coin in $\widetilde O(n)$ expected work.

In particular, for exact probability calculations the rounded kernel
itself can be tabulated from these integer thresholds and bin sizes.
Each one-step probability has denominator dividing $2^{2b}$.

The vertex named by the token is known before simulating the chain.
Its mate and the holes are unknown. To obtain all the data for a move
from one predetermined read, give each vertex its row or column of
edge types and hole exponents, called its profile. Store at each
vertex its identity and profile and, when matched, its mate's identity
and profile. Keep the two holes with their profiles, the perfect-state
flag and the edge counts separately. Each record takes
$\widetilde O(n)$ bits. Reading the token vertex supplies both ends
of its edge. Together with the holes this suffices to find every
activity and exponent needed, by scanning a constant number of profiles.
All profiles to be written are also present, even when the old mate
becomes a hole. On an accepted move rewrite the affected vertex
records and update the separate data. On a hold use a fixed dummy
read. This takes $\widetilde O(n)$ expected local work per step.

To deliver these reads on sequential tapes, generate the tokens in
advance. For each time store the queried address and its record
\emph{at the start of the current time interval}. Initialize these
records by sorting the queries by address, merging with the initial
matching records and restoring time order. The initial profiles and
mate records themselves can be assembled by sorting and merging
the board entries and matching edges by endpoint.

Process an interval recursively, carrying the separate data in time
order. A singleton executes the move and emits its writes with their
time and address. Otherwise solve the first half. Sort its writes by
address and time, and merge the last write at each address into
\emph{every} query for that address in the second half, leaving
unwritten records unchanged. This gives exactly the records at the
start of the second half. Restore time order, solve that half, and
return both lists of writes. Induction shows that each singleton
receives the record immediately before its move.

An interval of length $m$ uses $\widetilde O(nm)$ work outside its
recursive calls. Sequential merge sort needs only a fixed number
of work tapes. In depth-first order one stack tape holds pending
second halves and completed first-half write lists in delimited
blocks, pushing and popping each block by linear scans. Only the
top frame's data need to move to the work tapes. Thus the bound
survives summation over the logarithmically many levels.
The class and edge counts are available at every singleton. To
recover all matchings, retain just the vertex and mate labels in
a copy of the write list, include the initial labels at time zero,
and merge by address and time with the $sT$ queries for the mates
of the left vertices after each step. Restore time order once more.
These final sorts also fit the stated bound.
\end{proof}

%% file: engine.tex
\section{From approximate chains to exact samples}\label{sec:clock}

Consider a feasible zero-one board of side $s\le n$. Its allowed
entries are called real and the others forbidden. A legal perfect
matching uses only real edges. Fix such a matching $x_0$.
For $s\le1$ all matching decisions are deterministic, so take $s\ge2$.
The accuracy parameters always use the ambient Latin order $n$.

Our procedure has two versions. On the boards of
Lemma~\ref{lem:fast-minors} we know good hole weights without estimating
any probabilities. On a general board we learn a sequence of weights
and check it with fresh chains. The purpose of this check is subtle.
Even if the weights are wrong, a trial that passes the check might
output a matching. To correct the law exactly we need an effective
way to sample the check itself conditional on a rare event.

\subsection{Two schedules of activities}

Put $\rho=1-1/(4n)$ and take $L$ least with $\rho^L\le n^{-10}$,
so $L=O(n\log n)$. In both versions the principal sequence has
levels $0,\ldots,L$. The speed parameter $g$ specifies the available
bound on the relaxation time.

\begin{itemize}[label=$\bullet$]
\item In the fast version take $g=d$ in case (i) of
Lemma~\ref{lem:fast-minors}, or $g=s$ in case (ii).
At level $j$ give all real edges activity one and forbidden edges
activity $\rho^j$. Use the common hole weight of
Lemma~\ref{lem:fast-gap}, rounded down to a power of $\gamma=65/64$.
All schedules here are deterministic and good. Training simply
returns this schedule and validation always passes.
\item In the general version take $g=1$. Give the edges of $x_0$
activity one, the other real edges activity $\rho^j$, and the
forbidden edges activity $\lambda_*=(n!)^{-20}$. Precede these
levels by cooling the forbidden edges from one to $\lambda_*$
while all real edges have activity one. This lets us begin with
known hole weights. We describe the cooling and subsequent checks
below.
\end{itemize}
In particular the letter $g$ bounds the speed guaranteed for the
entire schedule, even if some individual levels admit faster estimates.
At good weights the bounds of Lemmas~\ref{lem:transport}
and~\ref{lem:visits} hold throughout with a common parameter
$B=O(n^3\ell/g)$ by their proofs. We can take
$B=10^5 n^3\ell/g$. The starting probability of $x_0$ is at
least $1/(3s!)$. Thus
\begin{equation}\label{eq:long-run}
 T=\lceil n^4\ell^5/g\rceil
\end{equation}
steps suffice both for mixing to total variation error $\delta^{20}$
and for the fixed-accuracy conclusions of Lemma~\ref{lem:visits},
for all sufficiently large $n$. Polynomially many rounded steps
of Lemma~\ref{lem:tapes} cost an additional $o(\delta^{30})$ in
total variation by successive coupling.

\paragraph{Cooling all forbidden edges together.}
The decreasing number of effective changes at low temperatures
is the principle behind the accelerated schedules of \cite[Section~4]{BSVV}.
Here a simple dyadic subdivision suffices. Let
$h=\lceil\log_2(1/\lambda_*)\rceil$.
At the band $[2^{-i-1},2^{-i}]$, $0\le i<h$, take
$k=s$ for $i=0$ and
$k=\min(s,\lceil(h+10)/i\rceil)$ otherwise.
Multiply the current common forbidden activity $t$ by $1-1/(8k)$
at each step, clipping at the band endpoint or $\lambda_*$,
whichever is reached first. Each band takes $O(k)$ steps, hence
there are $O(n\ell^2)$ steps in all. Resetting at the dyadic
endpoints keeps every numerator and denominator within
$\widetilde O(n)$ bits.

Every class has partition sum at least $t$. Indeed, for any two
holes delete their incident edges from $x_0$ and, if two edges
were deleted, join the other endpoints. This uses at most one
forbidden edge. For $k<s$ the contribution of matchings with
more than $k$ forbidden edges is at most
$s!t^{k+1}\le 2^{-10}t$.
All other matchings retain at least $1-k/(8k)=7/8$ of their
weight at a step. Thus every class sum retains at least $3/4$
and never increases. The same conclusion holds at a principal
step since $\rho^s\ge3/4$. In particular the ideal ratio
$P/N_{ab}$ changes by at most a factor $4/3$ in either direction.

\subsection{Training and validating a general schedule}

A schedule $w$ specifies all hole weights at all levels, including
the preliminary cooling. Its first vector consists of $s$ rounded
down to the grid $\{\gamma^e:e\in\mathbb Z\}$. Round every later
estimate down to this grid as well. Abort training if any exponent
exceeds $10^5 n\ell$ in absolute value. This range contains the
ideal ratios with a factor of four to spare. In fact $1\le P\le s!$
and $\lambda_*\le N_{ab}\le(s-1)!$, by the same repair of $x_0$,
since even the smallest real activity exceeds $\lambda_*$. We call
the schedule good when \eqref{eq:good-holes} holds everywhere.

At each level except the last, run a new rounded chain from $x_0$
for $T$ steps with the current vector, counting the states after steps $1,\ldots,T$. Write $C_0$ for the perfect
count and $C_{ab}$ for the count of the corresponding hole class.
Abort training if any count vanishes. The estimate for the
\emph{current} ideal ratio is
\[
                 E_{ab}=\frac{w_{ab}C_0}{s^2 C_{ab}}.
\]
Indeed at stationarity $\pi(\mathcal P)/\pi(\mathcal N_{ab})
=s^2P/(w_{ab}N_{ab})$. Use the rounded estimate as the weight
at the \emph{next} level. Call the schedule strong if every
successor weight is within a factor $1.04$ of the preceding ideal
ratio. A strong schedule is good since $1.04\cdot4/3<2$.
On relative frequency errors at most $1/200$, each estimate
is within $201/199$ of its target, and $(201/199)\gamma<1.04$.
Induction from the first vector, Lemma~\ref{lem:visits}, and a
union bound show that a strong schedule is produced with probability
at least $1-\delta^{12}$.

For validation repeat the runs independently using the supplied
vectors, without updating them. For every transition of levels
and every pair $a,b$, test whether both relevant counts are
positive and the supplied successor weight is within a factor $6/5$
of the fresh $E_{ab}$. All tests must pass. A strong schedule passes
with probability at least $1-\delta^{12}$. If a vector is bad, take
the first such vector and any offending pair. Its predecessor is good.
Passing even this one test at the stated accuracy would put the
successor within $(6/5)(201/199)(4/3)<2$ of its own ideal.
Thus this particular test passes with probability at most $\delta^{12}$.
Crucially, we can identify the test if we can enumerate matchings,
and it uses only two counters from one run.

The number of levels is $\widetilde O(n)$. The counts can be
accumulated by sorting the list of classes from a trajectory.
The grid update only compares a ratio of polynomially bounded
counts, including the factor $s^2$, with powers of $\gamma$.
Thus the exponent increment takes polylogarithmic work.
The grid initialization and the deterministic fast weights can
also be computed by exact comparisons with grid powers, by binary
search on the stated exponent interval. By Lemma~\ref{lem:tapes}
training and validation each cost $\widetilde O(n^6/g)$ expected
bit operations, including the construction of the schedules.

%% file: correction.tex
\subsection{Exact correction at a fixed schedule}

The rare correction of \cite[Sec.~6]{GLMP} uses the law of an
approximate sampler. Here the number of possible weight schedules
would make a direct tabulation too costly. We fix the schedule produced
by training and correct the output \emph{before} averaging over
schedules. Even at a fixed schedule, a direct recursion for the probability
that all tests pass would track many counts. We will
only compute the probability of a single test.

\begin{lemma}[Correction after validation]\label{lem:correct}
For each trained schedule $w$, let $D_w$ be a target probability
law on a finite alphabet, with $D_w(x)\ge\delta^2$ at every letter $x$.
Let $Q_w$ be a fast output law on the same alphabet, using randomness
independent of validation given $w$. Suppose
\[
 \|Q_w-D_w\|_{\rm TV}\le\delta^6
 \qquad\text{whenever $w$ is good}.
\]
Assume the two tables of rational probabilities can be computed in
$\exp(O(n\ell^c))$ bit operations for some fixed $c<3$.
Suppose the fast draw takes $\widetilde O(n^6/g)$ expected bit work
on good schedules and at most polynomial expected work on all schedules.

There is a procedure using $\widetilde O(n^6/g)$ expected bit work
which returns a draw from $D_w$ conditional on the schedule of the
successful trial. The distribution of that schedule depends only
on training and validation, independently of which pair of laws
$D_w,Q_w$ is used. In particular the procedure gives the exact target
law when $D_w$ is independent of $w$.
\end{lemma}

\begin{proof}
Train afresh in each trial, restarting if training aborts. Fix a
resulting schedule $w$ and write $\alpha$ for its validation pass
probability. With probability $1-\delta$ validate and, on success,
draw from $Q_w$. On failure restart. The contribution to the output
law of this trial, given $w$, is $(1-\delta)\alpha Q_w$.

With the remaining probability $\delta$, determine whether $w$ is
good by enumerating the perfect and near-perfect matchings at each
phase and comparing the exact ideal weights with the supplied ones.
The activity and grid parameters are rational with polynomial bit
length. Clearing by a common product of edge denominators gives
polynomial bit length also for the partition sums. Each phase has
at most $(1+s^2)s!$ matching states.

If $w$ is good, run validation. On failure draw from $D_w$.
On success draw from
\[
 \frac{D_w-(1-\delta)Q_w}{\delta}.
\]
The numerator has total mass $\delta$ and each entry is at least
$\delta^3-\delta^6$. Adding both branches gives the output mass
$[\delta+(1-\delta)\alpha]D_w$.

If $w$ is bad, take the first bad vector and one of its offending
hole pairs in a fixed order. Let $E$ be the event that the
corresponding test at the preceding good vector passes. Full validation
implies $E$, and the validation estimate gives
$\alpha\le\beta:=\Pr(E\mid w)\le\delta^{12}$.
Compute $\beta$ exactly. Draw $x$ from $D_w$. If $\beta=0$, return
$x$. Otherwise simulate validation conditional on $E$. If that
validation passes, discard $x$ and restart with probability
\[
 \frac{(1-\delta)\beta Q_w(x)}{\delta D_w(x)}
 \le \delta^9 .
\]
Return $x$ in all other cases. Since the simulated validation passes
with probability $\alpha/\beta$, the discarded mass at $x$, including
the probability of the rare branch, is precisely
$(1-\delta)\alpha Q_w(x)$. The combined output mass is now $\delta D_w$.

To implement the conditional simulation, use the actual rounded
validator, including its $b=64u$ precision. In the witness phase keep
the matching, time and just two counters, for perfect states and
the selected near-perfect class. Mark the terminal states satisfying
the test. From each augmented state compute the probability of reaching
a marked terminal state by backward recursion. The initial value is
$\beta$. To sample the path given $E$, weight each possible next step
by its transition probability times the continuation value and
normalize. Positive continuation values suffice along the sampled path.
The full trajectory recovers all the other class counts in this phase.
Simulate the remaining phases independently with their supplied
weights, and apply the complete validation rule. For this argument
all phases may be generated even if an earlier test fails.

The two counters have polynomial range. Padding each step to its
fixed bit budget gives a common dyadic denominator of polynomial
bit length at each time. Thus the recursion and path generation take
$\exp(O(n\ell))$ expected bit work even with sequential table scans.
For rational probabilities use common denominators and draw a uniform
integer by rejection of excess bit strings, in fewer than two attempts
on average. Even multiplying all denominators of the two output tables
and using schoolbook arithmetic costs at most a fixed power of their
total bit length. The rare branch therefore contributes $o(1)$
expected work per trial since $u=n\ell^3$.

In either case the success probability given $w$ is independent of
the two output laws. A strong schedule is produced with probability
at least $1-\delta^{12}$ and passes with probability at least
$1-\delta^{12}$. Thus the trial succeeds with probability bounded
below by a positive constant, and the polynomial cost on bad schedules
is negligible. Independent restarts give almost sure termination
and the claimed expected work.
\end{proof}

In particular, suppose a positive statistic of the output has the
same mean for every schedule, including bad ones. If the procedure
is also applied with targets tilted by that statistic divided by its
mean, the resulting mixture is exactly the size bias of the original
mixture. Both calls use the same distribution of successful schedules.

%% file: probes.tex
\subsection{Matching draws and independent scalar coins}

\begin{lemma}\label{lem:probes}
Let a feasible board of side $s\le n$ and a legal perfect matching
$x_0$ be given. With $g$ as in the chosen schedule, each of the
following tasks takes $\widetilde O(n^6/g)$ expected bit work.
\begin{enumerate}[label=(\roman*)]
\item Draw a uniform legal perfect matching, or a perfect matching
at the final level $L$ with probability proportional to the product
of its edge activities. For this latter draw restrict to legal
matchings in the general version, and allow all perfect matchings
in the fast version.
\item For a uniform legal perfect matching $M$, let
$p=\E h(M)\ge1/n$, where $h(M)\in[0,1]$ is rational with numerator
and denominator of $\widetilde O(n^2)$ bits, computable in
$\widetilde O(n^4)$ bit work. Draw $K=O(n)$ independent
Bernoulli variables of parameter $p/2$.
\item On a cubic board of side $n$ use the general version to draw
a legal perfect matching $M$ with probability proportional to
$\min(1,2^{K(M)}/n)$, where $K(M)$ counts cycles of its complement
in the board.
\end{enumerate}
In the final draw of (i), the probability of $x_0$ in the general
version is $1-O(n^{-9})$ and the probability of legality in the
fast version is $1-O(n^{-8})$.
\end{lemma}

\begin{proof}
For the general version there are at most $\binom{s}{j}j!\le n^j$
matchings differing from $x_0$ in $j$ edges. Their total weight at
level $L$ for $j\ge1$ is at most
$\sum_{j\ge1}(n\rho^L)^j=O(n^{-9})$, while $x_0$ has weight one.
For the fast version, by Lemma~\ref{lem:fast-minors} each forbidden
cell $ab$ occurs in the final perfect draw with probability
$\rho^L N_{ab}/P\le 4n^{-10}/(3g)$. Sum over at most $n^2$ cells.
Conditional on legality this draw is uniform. Either final event
can be tested directly, even if its probability is one.
For $s\le1$ the matching is unique and the scalar coins can be drawn
directly. Assume $s\ge2$.

Apply Lemma~\ref{lem:correct} once to the whole requested output.
For the fast version training and validation are trivial.
For uniform legal matchings, including those needed in (ii) and
(iii), use principal level zero in the general version and level
$L$ in the fast version. In either schedule a good vector gives
stationary probability at least $1/3$ to perfect states. In the
general version at every principal level the legal perfect weight
before the class multiplier is at least one, and the total forbidden
contribution to the perfect sum is at most $s!\lambda_*\le1$.
Thus at the chosen levels a stationary state is a legal perfect
matching with probability at least $1/6$.

For the approximate sampler fix the schedule and run independent
attempts, each starting at $x_0$ and taking $T$ steps as in
\eqref{eq:long-run}. Retain a legal perfect endpoint, admitting
also forbidden edges for the final draw in the fast version.
In (iii) additionally require acceptance with probability
$\min(1,2^{K(M)}/n)$. Take the first $K$ retained endpoints in order,
with $K=1$ in (i) and (iii). In (ii) flip an independent coin of
bias $h(M)/2$ at each retained endpoint. Cap the number of attempts at
\[
 R=\begin{cases}
 \lceil 10000(u+K)\rceil &\text{in (i) and (ii)},\\
 \lceil 10000nu\rceil &\text{in (iii)}.
 \end{cases}
\]
On exhaustion return $x_0$ or, in (ii), the all-zero word.

For independent stationary draws on a good schedule, retention
has probability at least $1/6$ in (i) and (ii), and at least
$1/(6n)$ in (iii). The binomial lower tail gives exhaustion
probability at most $\delta^{20}$. Conditional on the retention
indicators the retained matchings are independent with the desired
law. Now each unrounded endpoint is within $\delta^{20}$ of
stationarity by \eqref{eq:long-run}. Round transitions as in
Lemma~\ref{lem:tapes} and auxiliary coins down to multiples of
$2^{-b}$ with $b=64u$. Coupling over at most $R$ attempts bounds
the total error by $(R+1)\delta^{20}$ plus a polynomial times
$2^{-b}$, hence by $\delta^6$. In (iii) the actual retention
probability on a good schedule is still at least $1/(7n)$, so
only $O(n)$ attempts are needed in expectation. Each attempt takes
$\widetilde O(n^5/g)$ expected bit work by Lemma~\ref{lem:tapes},
including any cycle count, scalar evaluation and integer division
to round its bias. The cap ensures polynomial expected work even
on a bad schedule.

The schedule does not affect the target. In (i) the least atom is at
least $(\rho^L)^s/s!$. This is $\exp(-O(n\log n))$ since $\rho^L$ is within
a constant factor of $n^{-10}$. In (ii) each word has probability
at least $(2n)^{-K}$. Halving the bias ensures this even for $p=1$.
In (iii) each legal matching has probability at least $1/(n\,n!)$.
All three bounds exceed $\delta^2$ for large $n$.

To tabulate the target enumerate the relevant perfect matchings
and sum their weights or the exact rational values of $h$. Even a
product of all individual denominators has $\exp(O(n\ell))$ bits.
For the approximate law propagate the rounded chain for $T$ steps
on at most $(1+s^2)s!$ states to obtain one endpoint law. Compute
its retention probability, including the rounded acceptance in
(iii), and the binomial probability of fewer than $K$ retentions.
On the complementary event use the conditional retained law in
(i) and (iii), or the product of $K$ Bernoulli laws with the
conditional mean of the rounded bias in (ii). If retention has
probability zero, use only the fallback. These tables take
$\exp(O(n\ell))$ bit work, since transition probabilities have
common dyadic denominators of polynomial bit length and there are
only $2^K$ words in (ii). This verifies the remaining hypotheses
of Lemma~\ref{lem:correct}.
\end{proof}

In (iii) independently orienting each complementary cycle with a
fair bit now gives exactly \eqref{eq:v2-cap-cubic}. The repeated
matching attempts share one training step and one correction.

%% file: ratios.tex
\subsection{A product of temperature ratios}

Chen et al.\ \cite[Section~3.3]{CGVY} average products of
estimates across temperatures. We multiply averages, one per
temperature. This order lets us bias each average separately.
We need a random estimate of each permanent in the history and a way
to draw its size-biased version. For a nonnegative random variable $Y$
of finite positive mean, size bias multiplies its law by $Y/\E Y$.
For a product of independent nonnegative factors it suffices to bias
each factor independently.

\begin{lemma}\label{lem:product}
Let $W$ count the perfect matchings of a feasible board of side
$s\le n$, with one legal matching $x_0$ given. For either $z=W$ or
$z=1/W$ we can draw a nonnegative $Y$ with
\[
 \E Y=z,\qquad \E Y^2/z^2\le 1+O(1/n),
\]
and we can also draw its size-biased version. Each draw costs
$\widetilde O(n^6/g)$ expected bit operations.
\end{lemma}

\begin{proof}
We may assume $s\ge2$. Use $\rho=1-1/(4n)$ and let $L$ be the
first index with $\rho^L\le n^{-10}$. We compare two ends of the
cooling schedule by following the statistic $k$ on a set
$\mathcal R$ of perfect matchings.
\begin{itemize}[label=$\bullet$]
\item For the general version ($g=1$), use the second part of
cooling. Take $\mathcal R$ to be the legal perfect matchings, and
$k(M)=|M\setminus x_0|$. At the start the weight sum is $W$.
At the end the matching $x_0$ dominates.
\item In the fast version ($g=d$ or $g=s$ as in
Lemma~\ref{lem:fast-minors}), cool only the forbidden edges. Take $\mathcal R$
to be \emph{all} perfect matchings of the complete board, and $k(M)$
the number of forbidden edges in $M$. The starting weight sum is
$s!$. At the end the legal matchings dominate.
\end{itemize}
In both cases put
\[
 Z_j=\sum_{M\in\mathcal R} \rho^{jk(M)},\qquad
 \nu_j(M)=\rho^{jk(M)}/Z_j,\qquad \mu_j=\E_{\nu_j} k
\]
for $0\le j\le L$. Write $p=\Pr_{\nu_L}(k=0)$, so that
$pZ_L$ is one in the general version and $W$ in the other.
For $0\le j<L$ we have
\[
 r_j=Z_{j+1}/Z_j=\E_{\nu_j}\rho^k,\qquad
 r_j^{-1}=\E_{\nu_{j+1}}\rho^{-k}.
\]
Thus
\[
 p\prod_{j<L}r_j=\frac{pZ_L}{Z_0}
 =\begin{cases}
 1/W &\text{for the general version},\\
 W/s! &\text{when cooling only forbidden edges}.
 \end{cases}
\]
We handle the known factorial and the terminal $p$ separately.
To estimate the product of the $r_j$ use the score $F_j=\rho^k$
under $\nu_j$. For the reciprocal product use $F_j=\rho^{-k}$
under $\nu_{j+1}$, sampling at the next temperature.
Both scores lie in $[3/4,4/3]$ since $\rho^s\ge3/4$.

\paragraph{The variance sum.}
We need a relative variance of order $1/n$ for the product. Averaging
$n$ observations per level will suffice, even though there are
$O(n\log n)$ levels, because
\[
 \sum_{j<L}\frac{\Var F_j}{(\E F_j)^2}\le\frac13 .
\]
For a monotone function $f$ on the integers with adjacent differences
of magnitude at most $a$, one has
$\Var f(X)\le a|\operatorname{Cov}(X,f(X))|$.
Indeed subtract an independent copy $X'$ and bound the squared
difference of the function values by
$a|(X-X')(f(X)-f(X'))|$. The product inside the absolute value has
constant sign. Now
\[
\begin{split}
 -\operatorname{Cov}_{\nu_j}(k,\rho^k)&=r_j(\mu_j-\mu_{j+1}),\\
 \operatorname{Cov}_{\nu_{j+1}}(k,\rho^{-k})&=r_j^{-1}(\mu_j-\mu_{j+1}).
\end{split}
\]
The first identity gives $\mu_j\ge\mu_{j+1}$. The two difference
bounds are $1/(4n)$ and $(1-\rho)\rho^{-s}\le1/(3n)$, respectively.
In either direction the relative variance is therefore at most
$(\mu_j-\mu_{j+1})/(3n)$. Summing gives the claim since
$\mu_0-\mu_L\le s\le n$.

\paragraph{A stationary average at one temperature.}
Fix a good schedule of hole weights. At the temperature required for
$F_j$, the stationary conditional law on $\mathcal R$ is the desired
$\nu_j$ or $\nu_{j+1}$. As in Lemma~\ref{lem:probes},
$\pi(\mathcal R)\ge1/6$ in either version. We use the common
inverse gap bound $B=O(n^3\ell/g)$ from
Lemmas~\ref{lem:transport} and~\ref{lem:fast-gap}.

Start at stationarity and observe $n$ states spaced by
$G=\lceil n^3\ell^2/g\rceil$ transitions, starting at time zero.
Let $C$ count the observations in $\mathcal R$, with
$p_0=\pi(\mathcal R)\ge1/6$. Accept the path with probability
$C/n$. On acceptance use the average $A$ of the $C$ observed scores
in $\mathcal R$. This weighting cancels the random denominator.
Indeed, writing $a=\E F_j$ under the required temperature law,
\[
 \Pr(\text{accept})=p_0,\qquad
 \E[A\mid\text{accept}]
 =\frac{1}{np_0}\E\sum_{i=1}^n\one_{\mathcal R}(X_i)F_j(X_i)=a,
\]
where $X_i$ are the observed states and the score is set to zero
outside $\mathcal R$.

Put $S=\sum_i\one_{\mathcal R}(X_i)(F_j(X_i)-a)$.
Each summand has mean zero and variance $p_0\Var F_j$.
The observed chain has transition matrix $K^G$ with nonconstant
eigenvalues in $[0,1/2]$ for large $n$, since $\exp(-G/B)\le1/2$.
Thus lag-$h$ covariances are at most $2^{-h}p_0\Var F_j$ in
absolute value, giving $\E S^2\le3np_0\Var F_j$.
Also $\Pr(C<np_0/2)\le\exp(-\Omega(n))$ by the proof of
Lemma~\ref{lem:visits} for an arbitrary subset. It uses only
reversibility, positive semidefiniteness and the gap bound, so
applies to $K^G$ with inverse gap at most two. Since scores are bounded,
\[
 \Var(A\mid\text{accept})
 \le\frac{2\E S^2}{(np_0)^2}+\exp(-\Omega(n))
 \le 36\Var F_j/n+\exp(-\Omega(n)).
\]

\paragraph{A finite target law.}
The average $A$ on an accepted stationary path has
the right mean, but some of its values may have very small probability.
To give every output the probability floor needed by
Lemma~\ref{lem:correct}, we round the average and occasionally
replace it by a uniform grid point. We undo the change in mean
by an affine transformation.

Round $A$ randomly to its two neighboring points of the grid
$1/2+i/n^2$, $0\le i\le n^2$, preserving its conditional mean.
With probability $\eta=n^{-4}$ replace the rounded value by an
independent uniform grid point. If the resulting value is $V$, report
\[
 Y_j=(V-\eta)/(1-\eta).
\]
Then $\E(Y_j\mid A)=A$ since the grid has mean one. Its conditional
variance is $O(n^{-4})$ by the mesh and replacement probability.
Denote the resulting law by $D_j$. Its outputs lie in $[1/3,2]$,
each with probability at least $\eta/(n^2+1)$, and
\[
 \E_{D_j} Y_j=\E F_j,\qquad
 \Var_{D_j} Y_j\le 36\Var F_j/n+O(n^{-4}).
\]
For a bad schedule define $D_j$ by applying exactly the same reporting
rule to the constant $\E F_j$ instead of the path average. Both
moment bounds and the atom bound still hold. Only the rare branch
needs to identify bad schedules or evaluate $\E F_j$.

\paragraph{Drawing the vector.}
Use the product of the $D_j$ as the target in Lemma~\ref{lem:correct}.
In the fast version the schedule is deterministic and validation
always passes, so correction requires only the two output laws.
For a size-biased draw use the product of their size biases.
Each tilt multiplies the atom probabilities by $Y_j/\E F_j\ge1/4$.
Thus in either version the least atom is at least
$\exp(-O(n\ell^2))\ge\delta$ for large $n$, since $L=O(n\log n)$.

The approximate sampler proceeds one level at a time. Each attempt
starts afresh at $x_0$, runs for $T$ steps as in
\eqref{eq:long-run} and takes the endpoint as the first observation.
Make the remaining $n-1$ observations at spacing $G$, using at
most $T$ further steps. Retry unless the $C/n$ test passes.
Apply the reporting rule and keep $Y_j$. For the tilted version
keep it only with probability $Y_j/2$, retrying on rejection.
After $u\ell$ total attempts across all levels, return a fixed
vector in the output alphabet if any level is incomplete.

To analyze a good schedule, first use exact transition probabilities.
As in Lemma~\ref{lem:probes}, the first endpoint is within $\delta^{20}$
in total variation of stationarity. The same bound holds for
the entire subsequent path by the Markov property.
Conditioning on acceptance changes the error by at most a constant
factor since the stationary acceptance probability is at least
$1/6$ without the tilt and $1/36$ with it. Under a stationary start
the extra test weights the reported law exactly in proportion to
$Y_j$. Every attempt completes its level with probability
bounded below by a positive constant, so binomial domination gives
exhaustion probability at most $\delta^{20}$. Without the global
attempt cap the level draws are independent by fresh restarts.
Coupling to that process and summing the per-level errors gives
error at most $\delta^{10}$.
Use Lemma~\ref{lem:tapes} for the transitions and round auxiliary
coin probabilities down to multiples of $2^{-b}$ with $b=64u$.
For the uniform grid replacement use $\lfloor(n^2+1)U/2^b\rfloor$
with a uniform $b$-bit integer $U$. The additional error is at most
a polynomial times $2^{-b}$, leaving total error at most $\delta^6$.

\paragraph{Computing the exact tables.}
On a good schedule enumerate the states and compute the exact
stationary probabilities from their weights. Starting with this
law, propagate mass for $(n-1)G$ transitions, tracking the state,
the count $C$ and the sum of observed scores in $\mathcal R$.
The scores have common denominator $(4n)^s$ in one direction
and $(4n-1)^s$ in the other, so the sum numerator has $O(n\ell)$
bits. Weight the final entries by $C/n$, apply the reporting rule
when $C>0$, then normalize, including the tilt if required.
The proposal masses and acceptance probabilities have polynomial
bit length and only polynomially many distinct values by the
activity and exponent ranges. The product of their common
denominators clears every kernel entry, including the holding
probability obtained by subtraction from one. A polynomial power
of this denominator still has polynomial bit length. The initial weights
also have a common denominator of polynomial bit length.
Even allowing a product of denominators over all terminal entries
for the reporting rule, these tables take $\exp(O(n\ell))$
bit operations, since the state and counter ranges have that size.
The approximate law uses rounded transitions with counters for
visits and attempts and a record of the outputs already obtained.
There are $\exp(O(n\ell^2))$ possible output prefixes. Padding the
bounded approximate computation gives common dyadic denominators of
polynomial bit length. Thus both tables in Lemma~\ref{lem:correct}
take $\exp(O(n\ell^2))$ bit work even with sequential scans.

For the approximate law the global attempt cap costs
$\widetilde O(n^5/g)$ transitions. Update the forbidden edge count
and $k$ from the changed edges. At most $n$ scores per attempt
need to be accumulated, at $\widetilde O(n^2)$ schoolbook bit cost
per score. With Lemma~\ref{lem:tapes} this fits $\widetilde O(n^6/g)$.
The general version pays for training with $g=1$. In the fast version
training and validation are unnecessary, and the probability $\delta$
of exact tabulation makes its expected cost negligible in either case.

Each reported value has $O(\log n)$ bits. The product thus has
$O(n\ell^2)$ bits even without reduction. On every schedule this
product has mean $\prod_j\E F_j$ and relative second moment at most
$\exp(12/n+O(L/n^4))$ by the variance sum. Since the mean is
schedule-independent and Lemma~\ref{lem:correct} uses the same
schedule law on success in both versions, the tilted draw is the
size bias also after averaging over schedules.

\paragraph{The last factor.}
By Lemma~\ref{lem:probes} we can test $k=0$ on an independent
exact draw from $\nu_L$ to obtain a $p$-coin, with $1-p=O(n^{-8})$.
To estimate $p\prod_j r_j$ multiply the reported product by this
coin, whose size bias is identically one. To estimate its reciprocal
multiply the product of reciprocal estimates by the independent
waiting time for one success in fresh $p$-coins. Its size bias is
the waiting time for two successes minus one, by the negative-binomial
mass formula. The terminal factors have relative second moments
$1/p$ and $2-p$ respectively. Both are $1+O(n^{-8})$, and both
versions need only a constant expected number of matching draws.
Finally apply the deterministic factor $s!$ or $1/s!$ when needed.
This proves the lemma.
\end{proof}

%% file: scaffold.tex
\section{A sparse support for the general schedule}\label{sec:scaffold}

Throughout this section take $n$ sufficiently large. Suppose the real board $A$ has side $n$ and degree
$d\le\ell^3$. Relabel the columns so that $x_0$ is the identity.
We can first enlarge the support to a regular expander of
polylogarithmic degree, allowing a multiplicity two on the overlaps.
This step avoids having to propose slides to arbitrary vertices.

Take $k=8\ell^3$ independent uniform cyclic shifts of the $n$
labels. Reject and repeat if any offsets coincide, or if their sum
$H$ as permutation matrices fails
\[
 \tr\bigl((B^{\mathsf T}B)^\ell\bigr)\le 16^{-\ell},
 \qquad B=H/k-J .
\]
The chance of a coincidence is at most $k^2/(2n)$. Each summand
after subtracting $J$ has mean zero, norm at most one and both
variance matrices bounded by the identity. Thus rectangular matrix
Bernstein \cite[Theorem~1.6]{Tropp} gives
$\Pr(\|B\|_{\rm op}>1/8)\le 2n\exp(-\Omega(k))$.
Norm at most $1/8$ suffices to pass, and passing implies norm at
most $1/4$. Exact matrix products by sorting and summing terms
with common output indices take $\widetilde O(n^3)$ bit work,
since common denominators keep the entries within $O(\ell\log n)$
bits. The expected cost of constructing $H$ is therefore
$\widetilde O(n^3)$. Fix this auxiliary board for the whole call.

Use initial activity matrix $A+H$ with row and column sums $r=d+k$.
Its normalization differs from $J$ in norm by at most
$(d+k/4)/r\le1/2$. The first case of Lemma~\ref{lem:fast-minors}
applies with the same asymptotic estimates. Indeed the proof there
only changes in replacing $1/r$ by $2/r$ in the maximum entry
bound on positive powers, and allowing the distinguished activity
to be at most two. Hence we start with good common weight $r$
rounded down to the grid. At all levels restrict the states to
matchings supported on $A+H$.

First reduce all double activities from two to one in steps of
factor $\rho$, clipping at one. This takes $O(n)$ levels, and each
class retains at least $\rho^n\ge3/4$ of its weight at a step.
Then cool the edges of $H$ outside $A$ from one to $\lambda_*$
as before. To check the band lengths for this cooling, note that
$(H/k)^m$ has strictly positive entries for $m=2\ell$, since
its difference from $J$ in norm is at most $4^{-m}$. Thus in the
directed graph of $H$ there is a simple path of length at most
$m$ from $b$ to $a$ for every pair $a,b$. Use the edges of this
path together with the identity off its vertices to leave holes
$a,b$, taking the trivial path for $a=b$. Every class sum is at
least $t^m$ at forbidden activity $t$, including during the principal
schedule with $t=\lambda_*$.

In band $i>0$ use
\[
 k_i=\min\bigl(n,m+\lceil(h+10)/i\rceil\bigr),\qquad k_0=n,
\]
where $h=\lceil\log_2(1/\lambda_*)\rceil$. If $k_i<n$ the total
weight of matchings with more than $k_i$ forbidden edges in a
class is at most $n!t^{k_i+1}\le2^{-10}t^m$. Hence the same step
factor $1-1/(8k_i)$ works. There are still
$O(mh+h\log(h+1)+n)=\widetilde O(n)$ levels. At every level each
class sum lies between $\lambda_*^m$ and $2^n n!$, so allowing grid
exponents of absolute value up to $10^5 n\ell^2$ suffices.
The principal schedule and its targets are unchanged, since all
real edges remain available and the perfect contribution of matchings
containing a forbidden edge is still at most $n!\lambda_*$.

\paragraph{Proposals on the sparse support.}
From a perfect state propose each single deletion with probability
$1/(2n)$. From a near-perfect state propose joining the holes with
probability $1/4$ if supported, and propose each supported slide with
probability $1/(8r)$. Unused probability gives a hold. There are at
most $2r$ slides, so the kernel is lazy. Use Metropolis--Hastings
acceptance, with each directed flow equal to the minimum of the
two pre-acceptance flows. In particular the proposals of a joining
move and its reverse need not be equal.

The class bound of Lemma~\ref{lem:transport} now holds with
\[
 B_{\rm sp}=5000n^2r(2+\log n).
\]
The same paths are supported, since they only use edges of the
inputs. For a slide the total weight of comparisons using it is
at most $24n^2$ times the smaller stationary mass of its endpoints,
hence at most $192n^2r$ times its directed flow. For a joining
move or deletion the bounds before the final comparison with
stationary mass in Lemma~\ref{lem:transport} give at most
$6\pi(M_+)$ and $12n^2\pi(M_-)$, with $M_+$ the perfect and $M_-$
the near-perfect endpoint. Both imply the required bound after
taking the minimum of the two pre-acceptance flows. The same
squared-flow and centering calculations now give the displayed
constant. Thus $T=\lceil n^3r\ell^5\rceil$ and
$G=\lceil n^2r\ell^2\rceil$ suffice in place of the previous clocks.

%% file: lifted.tex
\subsection{Keeping one hole fixed}\label{sec:lifted}

For a second chain on the sparse support, give each matching a tag
$t$ specifying a moving shore and a vertex on the opposite shore.
On a near-perfect matching that vertex must be the hole on its
shore. Let $\widehat\pi$ have marginal $\pi$ and conditionally
uniform tag, with two choices on a near-perfect matching and $2n$
on a perfect one. Write $\widehat\nu$ for its conditional law on
perfect matchings.

With probability $1/(8n)$ refresh, flipping the moving shore and
updating the fixed vertex accordingly on a near-perfect matching,
or drawing an independent uniform tag on a perfect matching.
All remaining proposals preserve the tag. On a near-perfect matching
propose each supported slide of the moving hole with probability
$1/(8r)$, and joining the holes if supported with probability $1/8$.
On a perfect matching propose deleting the edge at the fixed vertex
with probability $1/8$. These are unconditional probabilities.
Use the remaining probability to hold. The proposals are symmetric,
so Metropolis acceptance for $\widehat\pi$ gives a lazy reversible
kernel $\widehat K$. With good weights every tagged copy of
$x_0$ has mass at least $1/(6n\,2^n n!)$, since the anchor
activities are at least one and all activities are at most two.
Initialize at $x_0$ with the left shore moving and the first right
vertex fixed. Lemma~\ref{lem:sptapes} treats the simulation.

\begin{lemma}\label{lem:lifted}
With good weights, $\widehat K$ has inverse spectral gap $O(n^2r)$.
\end{lemma}
\begin{proof}
Write $\widehat{\mathcal E}$ for its Dirichlet form. For perfect
$M$ put $g(M)=\E_t f(M,t)$ with uniform tag, and
$V=\E_{\nu}\Var_t f(M,t)$, where $\nu=\pi_{\mathcal P}$.
The perfect refresh contribution is
$\pi(\mathcal P)V/(8n)$, so $V\le24n\widehat{\mathcal E}(f)$.

Use the comparisons of Lemma~\ref{lem:transport}, always opening
a cycle at the edge of $I$ incident to the fixed vertex and
sliding only from the moving end until the closing move.
For a given tag only cycles containing its fixed vertex are eligible.
For a specified tag and original class $A$, the weight of comparisons
using any one directed matching move under
$\pi_A\otimes\nu$, summed over the active components, is at most
$4\lambda(M)/Z_B$ at either endpoint $M\in B$. Indeed the same
reconstruction and recoloring apply on the support, and on a cycle
the tag determines the opening edge given the two inputs. Each
move occurs at most once per comparison. This bound is
$O(n^2)$ times the directed lifted flow for joining or deleting,
and $O(n^2r)$ times that flow for a slide. To see this, the lifted
endpoint mass is at least $\lambda(M)/(12n^2 Z_B)$ for either
kind of endpoint, and the flow is the smaller lifted mass times
the proposal probability.

For perfect $I,F$ drawn independently from $\nu$, tensorization
as in Lemma~\ref{lem:transport} gives
\[
 2\Var_\nu g\le \E\sum_C (g(I)-g(I^C))^2.
\]
On each cycle of length $2q$ choose the left shore to move and
a uniform one of its $q$ right vertices to fix. Insert
$f(I,t),f(I^C,t)$ between the two values of $g$, bounding the
square by three times the sum of the three squares. The expected
sum of the first squares is at most $2nV$, since the cycles are
disjoint and each tag has weight at most one. The same bound
holds for the last squares by flipping $C$ in both inputs.
For the middle squares use Cauchy--Schwarz along the $q+1$
matching moves, including deletion and joining. For a specified
tag the choice probability $1/q$ cancels this length up to a
factor two. Thus the directed flow bound above gives
$\Var_\nu g=O(n^2r)\widehat{\mathcal E}(f)$, also bounding
$\Var_{\widehat\nu}f=\Var_\nu g+V$ at this order.

Finally start with a tagged near-perfect matching drawn with its
unconditional mass in $\widehat\pi$, and draw $F$ independently
from $\nu$. Flip the open path to reach $J$, keeping the tag.
For a given tag at most $n$ original classes are possible, each
with tagged mass $\pi(A)/2=O(n^{-2})$. Hence the path length
at most $n$ in Cauchy--Schwarz again costs only a constant after
summing the directed flow bound over possible starts. The integral
of $(f(I,t)-f(J,t))^2$ is therefore
$O(n^2r)\widehat{\mathcal E}(f)$. For each original class and
tag, $J$ has law $\nu$ by the path exchange involution. Each tag
receives mass $O(1/n)$, so the arrival measure is bounded by a
constant times $\widehat\nu$. Centering at $\widehat\nu f$ and
using the perfect variance estimate proves the claim.
\end{proof}

%% file: sptapes.tex
\subsection{Simulating the two sparse chains}

The support has only $\widetilde O(n)$ cells, but there are still
$n^2$ hole weights. For the lifted chain we keep the list for the
frozen label until the next refresh. For the original sparse chain
we share one scan of all the weights across many trajectories.

\begin{lemma}\label{lem:sptapes}
At any fixed sparse phase, both kernels admit rounded versions using
$2b$ fair bits per step, $b=64u$, with one-step total variation error
$O(n^2r2^{-b})$ uniformly over the states and supplied weights.
On a fixed number of sequential tapes the following bounds hold.
\begin{enumerate}[label=(\roman*)]
\item A run of the lifted kernel $\widehat K$ for $t$ steps costs
$\widetilde O(n^3+nt)$ expected bit operations. We can report the
matching, class and edge-type counts at every step within this bound.
\item Given $64u+1$ starting matchings, independent runs from
these states of the original sparse chain for $G$ steps each cost
$\widetilde O(n^4)$ expected bit operations in total, including
reporting all class labels. Independence here is conditional on
the starting states.
\end{enumerate}
In particular, a lifted run with burn-in $T$ and $64u+1$
subsequent intervals of length $G$ costs $\widetilde O(n^4)$.
\end{lemma}
\begin{proof}
Use a token space of size $m=16n^2r$. The proposal probabilities
are integer multiples of $1/m$, including the probability of a
specified new perfect tag on a refresh. List supported neighbors in
label order, padding to $r$ with null entries. Each distinct eligible
slide gets one interval of probability $1/(8r)$. Unused slots,
including a pivot at a hole, give holds. For a uniform $b$-bit
integer $U$ use the token $\lfloor mU/2^b\rfloor$. This takes
$\widetilde O(n)$ bit work since $m$ has logarithmic bit length.
Round each acceptance probability down to a multiple of $2^{-b}$
and use a fresh $b$-bit integer. The acceptance ratio uses the
\emph{unrounded} proposals. The token error is at most $m2^{-b}$
and the acceptance error at most $2^{-b}$.

The acceptance table of Lemma~\ref{lem:tapes} needs only a change of
keys. Slides use the ratio of the inserted and removed activities
times a power of $\gamma$ indexed by the change in hole exponent.
For a join with activity $\lambda$ and current exponent $e$, the
ratio before truncation at one is
\[
  2n\lambda\gamma^{-e}\quad\text{in the original sparse chain},
  \qquad n\lambda\gamma^{-e}\quad\text{in the lift}.
\]
Indeed the original reverse proposal has probability $1/(2n)$
against $1/4$ for the join. In the lift both proposals have
probability $1/8$, but the perfect mass is divided among $2n$
tags and the near-perfect mass between two orientations.
Deletions use the reciprocal and refreshes are always accepted.
Thus there are $\widetilde O(n)$ keys even with the enlarged
exponent range. Precomputing short threshold prefixes and using
the full calculation on ties as in Lemma~\ref{lem:tapes} costs
$\widetilde O(n^3)$ for setup and $\widetilde O(n)$ in expectation
per decision. The fresh acceptance bits are independent of the key.

In the lift store the entire matching, the sparse support with edge
types, the current tag and the row or column of exponents indexed
by the frozen label. All these data fit in $\widetilde O(n)$ bits.
A slide changes only the opposite hole. Joining the holes and
deleting the tagged edge both preserve the tag. Thus a constant
number of scans of these data suffices between refreshes.
On a refresh, determine the new frozen label and scan the full
exponent table to load its list, at cost $\widetilde O(n^2)$.
Do this also at initialization. The refresh probability at each
step is at most $1/(8n)+m2^{-b}$, so the expected additional cost
per step is $\widetilde O(n)$.

For the original sparse chain, advance the $64u+1$ trajectories
one step at a time in parallel on the tapes. Scan each matching
with the sparse support to determine its proposal. Record the
current and proposed pairs of holes when present. Sort these
requests by pair, merge with the full exponent table, then sort
the answers back into trajectory order. Scan the matchings again
to perform the acceptance tests and updates. Use independent
random bits for every trajectory and step. The shared table scan,
sorts and all local work together cost $\widetilde O(n^2)$ in
expectation per simultaneous step. Since $G=\widetilde O(n^2)$
this proves (ii). Both implementations have explicit transition
probabilities with denominator dividing $2^{2b}$, so the rare
correction can use their exact rounded laws.
\end{proof}

%% file: bootstrapping.tex
\subsection{Estimating all hole weights on sparse boards}

The lifted chain mixes quickly, but we have only proved its gap
bound. The class bound holds for the chain which can slide from
either end, whose hole weights are more expensive to access.
We combine the two estimates by running many short trajectories
of the latter chain from states sampled along one long trajectory
of the former.

\begin{lemma}\label{lem:sparse}
On regular boards of side $n$ and degree $d\le\ell^3$ with a
legal perfect matching given, all the tasks of
Lemmas~\ref{lem:probes} and~\ref{lem:product} for the general
schedule take $\widetilde O(n^5)$ expected bit work.
\end{lemma}

\begin{proof}
Fix the auxiliary support of Section~\ref{sec:scaffold}. Use the
clocks $T=\lceil n^3r\ell^5\rceil$ and
$G=\lceil n^2r\ell^2\rceil$ given there.

\paragraph{Training and validation.}
At a given level with prescribed weights start the lifted chain
at $x_0$ and run it for $T$ steps, then record
$M=64u+1$ states at spacings of $G$ further steps.
From the matching in each recorded state start a fresh two-sided
chain of Section~\ref{sec:scaffold} for $G$ steps. Run these
short trajectories independently given the recorded states.
Compute the estimate $E_{ab}$ of the general schedule separately on
each short trajectory, taking it to be zero if either relevant count
vanishes. Use the median of the $M$ estimates for each pair, with
a zero median causing an abort or failed test. All other updates and checks
are unchanged. Sorting by hole pair and ratio suffices to take all
medians. For a given pair the multiplier $w_{ab}/n^2$ is common, so
only ratios of polynomially bounded counts need to be compared.

Fix good weights and a pair $a,b$. For an unrounded short trajectory
started at stationarity the probability of relative error greater
than $1/200$ in either relevant frequency is at most
$\epsilon_n=\exp(-\Omega(\ell))$ by Lemma~\ref{lem:visits}
with $B_{\rm sp}$. Call this event a failure.
Let $q(z)$ be its probability conditional on starting at the
projection of lifted state $z$. Write $\widehat\pi$ for the lifted
stationary law and $\widehat K$ for its unrounded kernel.
Since the projection has law $\pi$, we have
$\widehat\pi q\le\epsilon_n$.

Suppose first that the long trajectory starts at stationarity.
In $L^2(\widehat\pi)$ let $\Pi$ project onto constants and let $D$
multiply by $\sqrt q$. For $h\ge G$, Lemma~\ref{lem:lifted} and
laziness give
\[
 \|D\widehat K^hD\|
 \le \|D\Pi D\|+\|\widehat K^h-\Pi\|
 \le \epsilon_n+\exp(-\Omega(\ell)).
\]
Indeed the first norm on the right is $\widehat\pi q$.
For any $j$ specified short trajectories the probability that all
fail equals the expected product of the $j$ values of $q$ at their
starting states. By the Markov property this is the inner product
of $D\one$ with the result of applying $j-1$ such operators to
$D\one$, using the successive time differences. Each norm is at
most $1/16$ for large $n$. A union bound over choices of a majority
therefore bounds the probability of a bad median by
\[
 2^M(1/16)^{(M-1)/2}\le\delta^{30}.
\]
When a majority have both frequencies accurate, the median is
indeed within a factor $201/199$ of the ideal ratio.

The burn from $x_0$ costs at most $\delta^{20}$ in total variation
by the lifted gap estimate, since the initial state has probability
at least $\exp(-O(n\ell))$. Rounding all transitions adds only
$o(\delta^{30})$ by Lemma~\ref{lem:sptapes}. Hence the same induction
and union bounds as for the general schedule give probability at
least $1-\delta^{12}$ of training a strong schedule and likewise
of validating any strong schedule. The witness test for the first
bad vector still passes with probability at most $\delta^{12}$.
By Lemma~\ref{lem:sptapes} the work per level is
$\widetilde O(n^4)$, including the sorts. There are
$\widetilde O(n)$ levels.

\paragraph{Conditioning on a witness.}
The correction needs an exact computation for one test on the
rounded runs. For the witness pair classify each short trajectory's
estimate as below, inside or above the closed acceptance interval
for the supplied successor weight. A zero estimate is below it.
The median passes exactly when the counts below and above are both
at most $(M-1)/2$. For every possible recorded state tabulate the
three probabilities by recursion on the short trajectory, tracking
its matching, time and the two class counts. Then propagate the
long trajectory, tracking its lifted state, time and the two counts
below and above. At each recording time use the three tabulated
probabilities for the next count update. This gives the witness
probability exactly. Backward continuation probabilities as in
Lemma~\ref{lem:correct} allow sampling first the long trajectory
and classifications conditional on passing, then the short
trajectories independently conditional on their starts and
classifications. This recovers the data for every other test.
All clocks and counters have polynomial range, the state spaces
have size $\exp(O(n\ell))$, and padding all transitions gives
dyadic probabilities with polynomial bit length. The expected
cost of this calculation is $\exp(O(n\ell))$ even with sequential
scans. Thus the rare branch remains negligible.

\paragraph{Output draws.}
For Lemmas~\ref{lem:probes} and~\ref{lem:product} use just the lifted
chain on this support for the output trajectories. Project the
matching when testing an event or evaluating a score. For the stationary path
average take the entire inverse image of $\mathcal R$, keeping
the lifted state between observations. Its stationary law
projects to the required matching law. The lifted gap gives
the same mixing, covariance and arbitrary-subset bounds with the
new clocks. For the exact table propagate the lifted kernel,
using the same common denominator argument for its polynomially
many types of proposals and acceptance tests.
On bad schedules one uses the same prescribed targets as before.
The exact tables still fit the rare branch bounds.

Each attempt now costs $\widetilde O(n^4)$ expected bit work by
Lemma~\ref{lem:sptapes}, including scalar evaluations in
Lemma~\ref{lem:probes}. Each call on good schedules uses
$\widetilde O(n)$ attempts in expectation, with a polynomial cap
on every schedule. This and the training and validation bounds
give $\widetilde O(n^5)$ expected bit work by the proof of
Lemma~\ref{lem:correct}. Finally the laws in Lemma~\ref{lem:probes}
are independent of the auxiliary support, as are the means in
Lemma~\ref{lem:product}. Drawing the support by the same rule
before either version of a product draw therefore preserves the
moment and size-bias assertions after averaging.
\end{proof}

%% file: batching.tex
\section{Sharing work across boards and temperatures}\label{sec:batches}

\subsection{Running many temperatures together}

For a fixed history we know all the boards before estimating their
permanents. We can arrange to read their edge sets just once per
simultaneous step of many independent trajectories.

\begin{lemma}\label{lem:batching}
Take $m=O(n)$ boards with legal starting matchings, each using the
fast schedule with $g\ge h\ge1$. Suppose their real or forbidden
cells are listed in $e$ records. For nested real edge sets one
record per distinct edge suffices, giving its first index in
increasing order of inclusion. Separate lists may use separate
board identifiers. Independent draws of Lemma~\ref{lem:product},
one per board in either direction and with or without size bias,
take expected bit work
\[
              \widetilde O\bigl((nm+e)n^4/h\bigr).
\]
The same bound applies to one group of coins per board in
Lemma~\ref{lem:probes}(ii), plus the work of evaluating and rounding
the scalar biases on $\widetilde O(n)$ matchings per board.
\end{lemma}

\begin{proof}
All schedules are deterministic and good. Make the correction
decisions independently as before. The rare tables still contribute
negligible expected work. We describe the usual branch, preserving
the very same rounded laws used to compute those tables.

Assign one trajectory to each board and ratio level. In one round
run a fresh attempt at every unfinished level, padding to a common
horizon $H=2\lceil n^4\ell^5/h\rceil$. Each trajectory uses its own $T$ and $G$ and makes no further moves
once its own attempt ends. Keep the first success
at each level and its attempt number. Apply the cap $u\ell$ of
Lemma~\ref{lem:product} to the sum of these numbers on each board,
using the prescribed fallback if the sum exceeds the cap. One
may also stop a board if any level has failed $u\ell$ times.
Indeed, with independent sequences of attempts for the levels,
this gives exactly the result of processing them in order.
The success probabilities including the rounded tilt, when used,
are bounded below by an absolute constant. A union bound on
geometric tails over the levels and boards gives $O(\log n)$
expected rounds. For the scalar coins, use one round with a
trajectory for every attempt up to the cap $R$ in
Lemma~\ref{lem:probes}(ii), retaining endpoints in the original
order. Either way there are $\widetilde O(nm)$ trajectories.

\paragraph{Short records.}
In each trajectory there are only constantly many acceptance
thresholds. The common hole weight makes the move type and the
types of the deleted and inserted edges sufficient to determine
the threshold. Compute these as in Lemma~\ref{lem:tapes} in
$\widetilde O(n^2)$ work per trajectory. Store just the certainty
flags and the first $a=\min(b,\lceil 12\log_2(2n)\rceil)$ bits
for the frequent comparisons. Likewise generate only $a$ leading
bits of each token integer $U$ unless they leave
$\lfloor4sU/2^b\rfloor$ undetermined. At most $4s$ prefix intervals
contain a bin boundary in their interior. Thus when $a<b$ the
probability of needing the remaining bits is at most $4s2^{-a}$
for a token and $2^{-a}$ for an acceptance test conditional on
the proposal. In either case finish the draw exactly if needed.
Even a scan of all full thresholds, of total length
$\widetilde O(n^2m)$, has negligible expected cost per test.
No further rounding occurs.

\paragraph{Reading mates and edge types.}
Use the interval recursion of Lemma~\ref{lem:tapes} on the common
time axis, now with addresses consisting of a trajectory and a
vertex. The token queries are still known in advance. A vertex
record need only give the mate or indicate a hole. Carry the
holes, edge counts, observation counters and flags of all trajectories
forward in time. At a singleton the mate replies and these data
specify every proposed edge change. Sort the requests for the
types of both old and new edges by list identifier and cell, merge
with the static lists and restore trajectory order. For a nested
list compare the stored first index with the requesting board
index. Missing cells always have the complementary type. This
resolves even requests depending on the current holes. Execute
the transitions and return the time-stamped mate writes to the
recursion. The lists can be rewound for each singleton.

All these records have polylogarithmic length. Thus the singleton
scans and sorts cost $\widetilde O(nm+e)$ per time, and processing
the writes and queries across each depth of the recursion costs
$\widetilde O(nmH)$ in total. Initialization copies at most $n$
mate pairs per trajectory. For the scalar coins recover the
endpoints by merging the final writes with the initial records.
For the ratios record membership in $\mathcal R$ and the count
$k$ at each observation.
As in Lemma~\ref{lem:product}, computing the scores and reporting
the average costs $\widetilde O(n^3)$ per trajectory, within the
budget since $h\le n$. This proves the round bound on a fixed
number of tapes.

Finally a single terminal draw in Lemma~\ref{lem:probes}(i) costs
only $\widetilde O(n^5/g)$ in expectation in the fast version.
Stop at the first retained endpoint, respecting the cap. The
retention probability is bounded below by a constant and there
is no training or validation cost. The terminal factors of
Lemma~\ref{lem:product} need only a constant expected number of
such draws per board, also under size bias. This fits the stated
bound.
\end{proof}

In particular, for nested certified regular residuals of degrees
$h\le d<2h$, with bounded multiplicity per degree, $m=O(h)$ and
$e\le 2nh$. The lists can be formed by sorting the edges by cell
and keeping the first occurrence in increasing degree. Summing
over dyadic $h$ costs $\widetilde O(n^5)$.

\begin{lemma}\label{lem:sparse-batching}
On one regular board of side $n$ satisfying
Lemma~\ref{lem:fast-minors}(i) with $d\le D$, either draw of
Lemma~\ref{lem:product}, in either direction, takes
$\widetilde O(n^5/d)$ expected bit work.
\end{lemma}

\begin{proof}
Run the ratio levels together as above. We can afford to scan
the $nd$ real edges once per $d$ transitions. Divide the common
time axis into intervals of length $d$, padding the last one.
Before simulation fix the token and the outcomes of \emph{all}
possible acceptance tests for each trajectory and time, using
the same independent uniform integer for all thresholds of one
transition. The short prefix argument still applies by a union
bound over constantly many thresholds. These outcomes allow
replaying a transition even if the proposed move changes.

Use the mate recursion with the edge type stored at both ends
of every matched pair. At the start of an interval we therefore
have the current mate and type for every token query in it.
Temporarily run the recursion inside the interval assuming every
edge proposed for insertion is forbidden. Read the type of each
removed edge from its mate record and maintain these records
with the assumed types. Save every proposed insertion, even
on rejection. Check all saved proposals together by sorting
and merging with the real edge list. If a trajectory has no
incorrect assumption, keep its writes, observations and final
counters and holes. Induction on time gives exactly the intended
moves up to the first incorrect assumption.

For a fixed trajectory, given the true past before a transition,
at most $2d$ matched vertex tokens can propose a real insertion
by a slide, since each hole has only $d$ neighbors. The two
hole tokens may propose joining the holes. Perfect states only
propose deletions. Thus the probability of a real insertion
proposal is at most $(2d+2)(1/(4n)+2^{-b})$. This conditions
only on preceding steps, leaving the token at this time fresh.
The probability of needing a replay in an interval is therefore
$O(d^2/n)$, uniformly in its initial state.

For a replay collect the at most $2d+2$ vertices comprising the
queried vertices, their mates at the start of the interval and
the initial holes. This set contains both ends of every initial
pair that it meets. Every move within the interval uses only
these vertices, by induction, so the initial replies and holes
give the entire relevant state. Request all pairs across the
two shores of each such set, merging the requests for all replays
with the real edge list in one further scan. Run each affected
trajectory again from the saved initial state using the original
tokens and acceptance outcomes. Even scanning its whole table
at each step costs only $\widetilde O(d^3)$ per replay. Replace
all provisional results for these trajectories before returning
any writes to the outer recursion.

The provisional runs, list scans and sorting of the ordinary
requests cost $\widetilde O(nd)$ per interval. There are
$\widetilde O(n)$ trajectories, so the extra expected cost of
the replays including their requests is $\widetilde O(d^5)$,
within this bound since $d\le D\le n^{1/200}$. The outer
recursion still handles only $\widetilde O(n)$ records per
time at each depth. Thus $H=\widetilde O(n^4/d)$ steps per
trajectory cost $\widetilde O(n^5/d)$ in expectation per round.
The other costs are as in Lemma~\ref{lem:batching}.
\end{proof}

%% file: typical.tex
\subsection{Which boards occur in a history?}

The fast estimates need only apply on average over a forward trial
and, separately, over a fresh reverse experiment at each prescribed
square. We give an exact test for deciding when to use them. Put
$d_0=\ell^3$. For a regular board $A$ of side $n$ and degree
$d\ge d_0$, form $B=A/d-J$ and test
\begin{equation}\label{eq:regular-test}
 \tr\bigl((B^{\mathsf T}B)^\ell\bigr)\le 4^{-\ell}.
\end{equation}
Passing implies $\|B\|_{\rm op}\le1/2$, and $\|B\|_{\rm op}\le1/4$
suffices to pass since $n\,16^{-\ell}\le4^{-\ell}$.
With common denominators the entries throughout these products have
$O(\ell\log n)$ bits. Ordinary matrix multiplication by sorting
products by their output indices and summing takes
$\widetilde O(n^3)$ bit work per test on sequential tapes.

\begin{lemma}\label{lem:typical}
Consider a single forward trial, counting only boards reached before
any veto, or a reverse history at any fixed square. Include the boards
used in its probability ratio when the history is complete. Except
with probability $O(n^{-10})$, both of the following hold.
\begin{enumerate}[label=(\roman*)]
\item The ordinary residual boards, the hosts of the marks, and the
unions of the physical rows of the marked blocks pass
\eqref{eq:regular-test} whenever their degree is at least $d_0$.
\item Every free fill in a masked block has side $s\ge n^{1/10}$
and at most $s/100$ forbidden cells in each row and column.
\end{enumerate}
These estimates are uniform in the reverse target. The forward
probability bound is unconditional, including trials that later fail.
\end{lemma}

\begin{proof}
The whole prefix before ordinary deletions has $O(D^2)$ rows.
Consequently every regular host in the prefix and the first ordinary
residual have degree $n-q$ with $q=O(D^2)$. Their centered norm
is at most $q/(n-q)$ by taking the complement.

\paragraph{Ordinary forward deletions.}
Start at any such residual, and stop if the centered norm first
exceeds $1/4$ down to degree $d_0$. At a step from degree $d$ to
$d-1$, write $M_d$ for the uniform matching removed. The conditional
drift of the normalized matrix is
\[
 \frac{A_d/d-\E[M_d\mid A_d]}{d-1}.
\]
Before stopping, Lemma~\ref{lem:fast-minors} bounds each allowed
entry of the numerator by $O(\ell^2/d^2)$ in absolute value.
Hence both absolute row and column sums of the drift, and thus its
operator norm, are $O(\ell^2/d^2)$. The martingale difference has
norm at most $2/(d-1)$ and vanishes after stopping. The total drift
down to degree $h\ge d_0$ is $O(\ell^2/h)$ and the sum of squared
difference bounds is $O(1/h)$. Matrix Azuma on the self-adjoint
dilation \cite[Theorem~7.1 and Remark~7.3]{Tropp} gives probability
at most $2n\exp(-\Omega(h))$ of norm at least $1/8$
for the stopped martingale sum. The initial norm and total drift together
are less than $1/8$ for large $n$. A union bound over $h$ controls
the probability of ever stopping.

\paragraph{Free box sizes.}
In a forward block of size $b\ge b_0$, the weight of a composition
$(v_1,\ldots,v_b)$ is proportional to $\prod_j(n-v_j)!/v_j!$.
If $v_j=n-t$ with $t<n^{1/10}$, this product is at most
\[
 (n!)^{b-1}\frac{t!}{(n-t)!}
 \le (n!)^{b-2}\exp(O(n^{1/10}\log n)).
\]
There are at most $(n+1)^b=\exp(o(n))$ compositions. In contrast,
the composition splitting $n$ as evenly as possible among the first
four colors, with all others zero, has weight
\[
 (n!)^{b-2}\exp\bigl(n\log(27/16)+O(\log n)\bigr)
\]
by Stirling's formula. Thus the probability of any such small free
box is exponentially small, before any subsequent veto.

In reverse, conditional on the physical rows in the block, the mark
is uniform among at least $n!(b/n)^n\ge(b/e)^n$ matchings. A mark
agreeing with some one of the $b$ rows except at fewer than $n^{1/10}$
positions has at most $b\sum_{t<n^{1/10}}\binom nt t!=\exp(o(n))$
possibilities, giving the same conclusion. In either direction the
previous rows and reserved mark forbid only $O(D^2)$ cells per row
or column, which is at most $s/100$ on the stated range.

\paragraph{The union of a forward marked block.}
Take $b\ge d_0$, so the block is masked for sufficiently large $n$.
Condition on the preceding history, the mark $M$ and its owner sets
with the stated free box sizes. Then all successive masks are
feasible, since minimum degree at least half the side suffices for
a balanced bipartite graph to have a perfect matching. Write $F_j$
for the free matching in slot $j$, extended by zeros to the full
board, and put
\[
 U_j=\one_{X_j}\one_{Y_j}^{\mathsf T}/s_j,\qquad
 H_j=\E[F_j\mid F_1,\ldots,F_{j-1}].
\]
The block union is $M+\sum_j F_j$. The owner sets are disjoint on
each shore, so $\|\sum_j(U_j-J)\|_{\rm op}\le3$. Indeed at each
row exactly one summand has absolute row sum one from the missing
row. Each other summand has absolute row sum $2v_j/n$, and
$\sum_jv_j=n$. The column argument is identical.

At most one $s_j$ is below $n/2$. For this summand use
$\|H_j-U_j\|_{\rm op}\le2$. For all others the entry weights in
the free box have row and column deficits $O(D^2)$, including
forbidden cells. In the balanced case each allowed entry loses at
most $\sum_{k>j}1/s_k\le2b/n$ from its weight one. The unbalanced
case uses unit weights on allowed cells. By the minor estimate
in Lemma~\ref{lem:fast-minors}(ii), each entry of $H_j$ in the
free box is at most $(1+O(D^2/n))/s_j$. Since the row and column
sums there are one, the absolute row and column sums of $H_j-U_j$
are $O(D^2/n)$ by summing the positive parts and doubling.
Consequently
\[
 \left\|M+\sum_j H_j-bJ\right\|_{\rm op}
 \le 1+3+2+O(bD^2/n)=O(1).
\]
The differences $F_j-H_j$ have norm at most two. Matrix Azuma gives
probability at most $2n\exp(-\Omega(b))$ that the norm of their sum
exceeds $b/8$. Thus the centered norm after division by $b$ is at most
$1/4$ outside this event. We have used the conditional law of each
fill, without conditioning on the later rows of the square.

\paragraph{Regular boards in reverse.}
Conditional on the polygon word, each ordinary residual and each
physical block union of degree $d$ is the union of a uniform
$d$-subset of rows of the fixed square. The reverse marks sum out
to one. Include rows independently at rate $d/n$ before conditioning
on the size. Each centered permutation summand has norm at most one
and both variance sums equal $d(1-d/n)I$. Rectangular matrix Bernstein
\cite[Theorem~1.6]{Tropp} at threshold $d/4$ bounds the failure
probability by $2n\exp(-\Omega(d))$. Conditioning costs a factor of
at most $n+1$ since $d$ is a binomial mode. Union bounds over the
$O(n)$ boards in either direction prove the lemma.
\end{proof}

%% file: conclusion.tex
\section{The cost of a complete trial}\label{sec:bit-runtime}

\subsection{From products to soft coins}

Fix a supported history. Its ratio $T$ is a known positive rational
times a product of permanent factors, scalar biases and their
reciprocals. Here and below each occurrence gets new random bits.
For a balanced fill, the scalar is $p=\E\psi(F)$ under the uniform
law on the mask, with $e^{-4}\le p\le1$. For a capped cubic it is
$p=\theta\ge 1/n$. The raw cubic normalizer contributes
$Z_3^\star=\ell C_n p_*$, with $p_*\ge 1/n$ for large $n$
by Lemma~\ref{lem:v2-cubic-moment}. All other factors in the probabilities of marks
and physical rows are given explicitly in
Sections~\ref{sec:coverage} and~\ref{sec:lookahead-cubic}.
There are $O(n)$ ordinary permanent factors, $O(D^2)$ fill biases
and at most three cubic biases. For each permanent or its reciprocal
use Lemma~\ref{lem:product}.

For the scalar factors obtain flips of bias $q=p/2$ from
Lemma~\ref{lem:probes}(ii), except for $p_*$, for which we use
a single raw count test and a fair bit. Absorb the powers of two into the known
multiplier. Write $T'_j$ for the number of flips up to and including
the $j$th success. Take $k=n+2$ for a fill and $k=3$ for a cubic.
The estimators and their size biases are
\[
\begin{array}{c|cc}
 &\text{estimator}&\text{size-biased estimator}\\\hline
 1/q&T'_k/k&(T'_{k+1}-1)/k\\
 q&(k-1)/(T'_k-1)&(k-1)/T'_{k-1}.
\end{array}
\]
These identities follow by multiplying
$\Pr(T'_j=t)=\binom{t-1}{j-1}q^j(1-q)^{t-j}$ by the corresponding
estimator and normalizing. The relative second moments before size
bias are at most $1+1/k$ and $(k-1)/(k-2)$ respectively. For the
second bound replace $(T'_k-1)^{-2}$ by
$1/[(T'_k-1)(T'_k-2)]$ and sum the mass formula.
In either application the expected number of flips is $O(n)$.
Draw independent groups of $n$ flips, discarding unused flips at
the end. The expected number of groups is at most one plus the
expected number of flips divided by $n$. Each group is requested
before its own randomness is used, so its unconditional expected
cost suffices.

Multiplying the independent estimates and the known factor gives a
nonnegative $Y$ with
\[
 \E Y=T,\qquad \E Y^2\le C T^2
\]
for an absolute constant $C$. Indeed all but a bounded number of
relative second moments are $1+O(1/n)$ and the others are bounded.
Multiplying independent size-biased versions gives $Y^*$, the size
bias of $Y$, which is positive almost surely.

For a given scale $a$, choose either side with equal probability,
then try the corresponding coin with success probability
$\min(1,Y/a)$ or $\min(1,a/Y^*)$. Redraw independently until
success and return the successful side. Write $l,h$ for the mean
success probabilities on the respective sides. Size bias gives
\[
 Th=\E\min(Y,a)=al,
\]
including any mass of $Y$ at zero. By Paley--Zygmund,
$\Pr(Y\ge T/2)\ge1/(4C)$. Hence
$l\ge\min(1,T/a)/(8C)$ and $l+h\ge1/(8C)$.
The number of rounds has bounded expectation uniformly in the history
and scale, and the two output probabilities are $T/(T+a)$ and $a/(T+a)$.

\subsection{Arithmetic and preparation}
\input{aux}

\begin{proposition}\label{prop:runtime}
Including the preparation of the common inputs, the total expected
bit cost of exact generation is $\widetilde O(n^5)$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:probes}(i) for uniform matchings and (iii)
for the capped cubic draw, followed by uniform coloring of the
complementary cycles. For a balanced fill accept a uniform draw
with probability $\psi$, repeating independently until success.
This takes at most $e^4$ attempts in expectation. For each board
use the following rules, including for estimates on a fixed
history.

\begin{enumerate}[label=(\roman*)]
\item At regular degrees below $d_0$ use Lemma~\ref{lem:sparse}.
All calls, including the cubic draws and the groups of scalar
coins, take $\widetilde O(n^5)$ in expectation per call. The
ordinary suffix and the marked blocks each have at most one board
of each such degree, apart from bounded multiplicities at degree
three. Thus even the sum fits this bound.
\item On certified regular boards of degree $d\ge d_0$, a single
uniform draw costs $\widetilde O(n^5/d)$ by the final paragraph
of the proof of Lemma~\ref{lem:batching}. For a round of the race,
batch the permanent estimates on the nested ordinary residuals by
dyadic degree, as in that lemma. This costs $\widetilde O(n^5)$
in all. For the $O(D)$ hosts of degree $n-O(D^2)$, list the
$O(nD^2)$ missing cells per board and apply the same lemma
individually. This costs $\widetilde O(n^4D^3)$ in total.
For the marked unions of degrees $d_0\le d\le D$ use
Lemma~\ref{lem:sparse-batching}, at total cost
$\widetilde O(n^5)$ by the harmonic sum over degrees.
\item For a free mask of side $s\ge n^{1/10}$ with at most
$s/100$ forbidden cells in each row and column, use the fast
version with $g=s$. It has $O(sD^2)$ forbidden cells.
A draw, permanent estimate or group of scalar coins therefore costs
\[
 \widetilde O\bigl(n^5/s+n^4D^2+n^4\bigr)
\]
by Lemma~\ref{lem:batching} with $m=1$. Here we have included
$\widetilde O(n)$ evaluations of the fill coin. For each,
forming the rational takes $\widetilde O(n^3)$ work as above, and
$b$ binary long-division steps on $\widetilde O(n^2)$-bit
integers give the threshold in $\widetilde O(n^3)$ work.
There are $O(D^2)$ masks, so the sum fits $\widetilde O(n^5)$.
\item In all remaining cases use the general algorithm at
$\widetilde O(n^6)$ per call. Even charging $O(n)$ such boards
on the exceptional event in Lemma~\ref{lem:typical} adds only
$o(1)$ to the expected work.
\end{enumerate}

The raw count test used to estimate $p_*$ also fits, since
$O(n)$ flips in expectation at $\widetilde O(n^3)$ work each
suffice per round.

These bounds apply in a forward trial up to a veto and in a fresh
reverse history at any prescribed square. For the cost of each
draw condition on the past just before its board is used.
For a race condition first on the complete history. Each round
uses fresh randomness. The expected numbers of rounds and of
groups per scalar are bounded uniformly, so renewal gives the
same bounds even when costs and successes are correlated. We
can then average over histories using Lemma~\ref{lem:typical}.
This order matters since the bound on exceptional boards is
probabilistic. Testing the boards and finding initial matchings
are covered even if a trial fails.

For clarity, the products themselves fit this budget. There are
$O(n)$ estimates of $O(n\ell^2)$ bits each apart from waiting times
and deterministic factors. Each waiting time $V$ used above or in
Lemma~\ref{lem:product} has polynomial mean uniformly in the board,
including in the size-biased constructions. Thus
$\E\log^2(1+V)=O(\ell^2)$ by Markov's inequality at successive
powers of two above its mean. Counter updates are also affordable,
since for a waiting time for $j$ successes of bias $q$,
$\E[V\log(1+V)]\le(j/q)\log(1+(j+1)/q)$ by size bias and
Jensen's inequality. With the known factors the unreduced product
has expected squared bit length $\widetilde O(n^4)$ by
Cauchy--Schwarz. Ordinary multiplication, comparisons and rational
coin flips therefore fit the bound. To sample below a positive
integer denominator use the minimum sufficient number of fair bits,
repeating on overflow, in fewer than two attempts on average.

Take $H=\ell\widehat X_n$.
For sufficiently large $n$ this dominates the fixed multiple needed
for the mean inequality, while $H/|\cL_n|=O(\ell)$.
Lemma~\ref{gate:multiscale-v2} with $M=n^4$ now adds only logarithmic
factors. A fixed finite initial range of orders can be handled by
rejection of independent permutation rows. We obtain no numerical
cutoff from the asymptotic estimates.
\end{proof}

%% file: aux.tex
\begin{lemma}\label{lem:aux}
The polygon, pair, cubic and composition calculations, including the
sampling of their raw decorations, take $\widetilde O(n^5)$ expected
bit work in total. This excludes calls to the matching sampler.
\end{lemma}
\begin{proof}
For integer weights draw a uniform integer below their sum by
rejection of excess binary strings and locate it by cumulative sums.
The mean number of attempts is below two. We always use fresh bits.

\paragraph{The cubic head.}
In Lemma~\ref{lem:v2-cubic-moment} each attempt computes a fixed
number of factorials, their products and one rational acceptance
probability on $O(n\log n)$-bit integers. Even ordinary arithmetic
takes $\widetilde O(n^3)$ bit operations. The expected number of
attempts is $O(\ell)$. Uniform multiset assignments and bijections
take $\widetilde O(n^2)$ time by successive draws without replacement,
including the scans to locate the selected labels.

\paragraph{The other decorations.}
For \eqref{eq:v2-Zb} convolve the coefficients $n!(n-v)!/v!$
through $b$ layers, retaining sums through $n$ and undoing the
known scaling at the end. Each layer uses $O(n^2)$ products and
additions on $O(bn\log n)$-bit integers. For each output index
one can scan two lists in opposite orders, using the same tables
to sample the summands backwards. Schoolbook arithmetic costs
$\widetilde O(n^4\sum_{b\le D}b^3)=O(n^5)$ since $D\le n^{1/200}$.
For the pair head let $c_{a,j}$ count derangements of $a$ points
with $j$ cycles. From $c_{0,0}=1$ and zero elsewhere for $a=0,1$,
use
\[
 c_{a,j}=(a-1)(c_{a-1,j}+c_{a-2,j-1})\qquad(a\ge2)
\]
with absent indices zero. The last point is inserted after a chosen
point of a longer cycle or forms a two-cycle with a chosen partner.
Weight the final counts by $\max(n,2^j)$ and sample backwards by
these same choices. For a fixed polygon word there are $O(n)$
possible mark counts. Their terms in $Z_W$ are integers, as is
also clear by counting the unordered decorations. They use only
a bounded number of factorials per term. Testing the $n$ possible
roots by following the word and packing greedily costs at most
$\widetilde O(n^3)$, even with full board scans. These smaller
tables, random permutations and collision tests fit the bound.
\end{proof}

For completeness, masks and initial legal matchings for $O(n)$
boards can also be prepared in $\widetilde O(n^5)$ work. On each
board use at most $n$ augmentations, finding each alternating path
by at most $2n$ breadth-first rounds. Sort edge records by endpoint
and merge with vertex labels to propagate reachability and store
predecessors. Even rescanning for each step of path recovery costs
$\widetilde O(n^3)$ per augmentation. An unsuccessful search certifies
infeasibility by the alternating path decomposition. Reuse the
witness for repeated calls on the same board.

The explicit rational factors of a history have total numerator and
denominator length $\widetilde O(n^2)$ before multiplication.
Indeed there are $O(n)$ factorials and permutation factors, the
composition tables contribute $O(n\log n\sum_{b\le D} b)$ bits,
and the lookahead powers contribute
$O(n\log n\sum_{b\le D} b^2)$ bits. The powers of two from cycle
counts and marks also fit this bound. A balanced fill coin at block
size $b$ requires at most $b$ powers with exponents at most $n$.
By merging the matching in each shore order with sorted free sets
for each future box, then using repeated
squaring with schoolbook products on $O(bn\log n)$ bits, its bias
can be formed in $\widetilde O(b^3 n^2)$ work from the stored free sets.

Finally, compute a dyadic upper approximation to $X_n$ in
\eqref{eq:scale}. Replace $\pi$ in that formula by the upper
partial sum of $4\sum_{j\ge0}(-1)^j/(2j+1)$ ending at $j=2n$,
and $e$ by $(1+1/n)^n$. Both relative errors are $O(1/n)$,
so the result lies between $X_n$ and an absolute multiple of $X_n$.
Compute its square as a rational by binary powering, and round its
positive square root up to a power of two by comparing numerator and
shifted denominator. All intermediate integers have
$\widetilde O(n^2)$ bits, using a product of odd denominators for
the partial sum. Even schoolbook arithmetic takes
$\widetilde O(n^4)$ work. Denote the resulting upper approximation by
$\widehat X_n$.

%% file: analytic-appendix.tex
\section{A finite expansion for a regular permanent}
\label{an:appendix}
Throughout we fix a \emph{positive} degree exponent. Constants in this section can depend on that exponent and on a fixed Taylor order, but not on the board. For $d\ge D=\lfloor n^{1/200}\rfloor$ we may take the exponent $a=1/201$ for all sufficiently large $n$. Write $F=A/d$, $J=\mathbf 1\mathbf 1^{\mathsf T}/n$, $B=F-J$, $V_d=n!(d/n)^n$, $\ell=2+\lceil\log_2(2n)\rceil$, $\sigma=\|B\|_{\rm op}$ and $U=\|B\|_F^2=n/d-1$. All transposes in formal identities are transposes, not conjugate transposes. A mixed template is a finite connected bipartite multigraph, with each edge carrying kernel $F$ or $J$. Its value is the product of its kernels summed over every vertex label on its prescribed shore, without any inequalities on labels. Labels at different vertices are free even if their vertices belong to the same shore.

\begin{proposition}\label{an:expansion}
Fix $a>0$ and $m>0$. Let $n$ be sufficiently large in terms of $a,m$,
and let $A$ be a simple $d$-regular board on two shores of size $n$.
If $d\ge n^a$ and $\sigma\le\ell^3/\sqrt d$, there is an explicitly generated fixed rational combination $P_A(z)$ of connected mixed templates times monomials in $z$, approximating the centered log rook polynomial as in (A5). There is another fixed combination $\Psi_A$ of the same kind (without $z$) for which
\[
 \log(\operatorname{per} A/V_d)
 =\Psi_A+\frac{U}{2n}
 +O_{a,m}\left(n^{-m}+\frac{\ell^{C_{a,m}}}{d^2}
                           +\frac{1}{d\sqrt n}\right).
 \tag{A1}
\]
In particular the last error is summable $o(1)$ over $d\ge n^a$ if $m>2$. The template lists, coefficients, and exponents depend only on $a,m$.
\end{proposition}

\paragraph{Rooks, a centered covariance and an absolutely convergent gas.}
Let $r_j(B)$ be the sum of the permanents of $j$-by-$j$ submatrices, and $R_B(z)=\sum_j r_j(B)z^j$. Classical rook expansion around $J$ gives
\[
 \operatorname{per}(F)/\operatorname{per}J
  =\sum_j\frac{n^j}{(n)_j}r_j(B)=\mathbb E R_B(1/X),
 \qquad X\sim\operatorname{Gamma}(n+1,\text{rate }n).
 \tag{A2}
\]
Indeed one chooses the rows and columns on which $B$ is used and the other entries all equal $1/n$; the negative moment of $X$ is $n^j/(n)_j$. Put
\[
 \Omega=\begin{pmatrix}0&B\\ B^{\mathsf T}&0\end{pmatrix},
 \qquad \Gamma=z\Omega(I+z\Omega)^{-1},\quad
 f(w)=(1+w)e^{-w+w^2/2},\quad g(w)=f(w)-1.
\]
We use the Gaussian identity in Divoux--Wang
\cite[Lemma~3.5 and proof of Proposition~3.8, pp.~15--16]{DW}.
It requires $\|z\Omega\|_{\rm op}<1$, which holds on $|z|\le3/2$
for sufficiently large $n$. We need only the identity, since their
permanent asymptotic assumes an entry bound of order $1/n$.
In our notation the identity reads
\[
 R_B(z)=\det(I-z^2B^{\mathsf T}B)^{-1/2}\,
               Z,\qquad Z=\mathbb E\prod_{i=1}^{2n}f(\xi_i),
 \quad \mathbb E\xi_i\xi_j=\Gamma_{ij}.                    \tag{A3}
\]
The branch at zero is used. For completeness the formal covariance $z\Omega$ in $\mathbb E\prod(1+y_i)$ pairs a subset of lefts and rights, giving precisely the rooks. The contractions of $\sum_i y_i$ with every variable vanish since $\Omega\mathbf1=0$. On introducing $e^{-\sum y_i^2/2}$ against $\prod f(y_i)$, Gaussian square completion gives updated covariance $\Gamma$ and factor $\det(I+z\Omega)^{-1/2}$, as displayed. Wick convergence below justifies the formal operations for the small norms in use.

For $|z|\le 3/2$, $\|\Gamma\|_{\rm op}\le C\sigma$, $\max_{ij}|\Gamma_{ij}|\le C/d$, and both absolute row and column sums are at most $C_a$. To see the last assertion, each nonzero shore block of $\Omega^t$ is an alternating stochastic product of $F,F^{\mathsf T}$ minus $J$; its absolute row sums are at most two. Sum the first $\lceil 8/a\rceil+10$ powers by this fact and the remaining powers by the row-norm bound $\sqrt{n/d}\,\sigma^{t-1}$. For $t\ge2$ an individual entry costs $\sigma^{t-2}/d$ by the two endpoint Euclidean norms.

One may use extra independent circular Gaussian noise in (A3): holomorphic moments are determined by the complex symmetric pseudo-covariance $\Gamma$. Choose a realization with Hermitian covariance $2b I$ where $b>\|\Gamma\|_{\rm op}$ and $b=O(\sigma)$; the real covariance is
\[
 \tfrac12\begin{pmatrix}2b I+\Re\Gamma&\Im\Gamma\\
                    \Im\Gamma&2b I-\Re\Gamma\end{pmatrix}.
\]
Its eigenvalues lie in $[b/2,3b/2]$. These bounds remain true when site blocks of the real covariance are Schur multiplied by a positive semidefinite correlation matrix: the Schur map is positive and unital. The representation applies as well to symmetric, nonnormal complex pseudo-covariances. For $\sigma=0$ the relevant identities at the unperturbed matrix follow directly or by continuity.

For a set $S$ of distinct sites write $w(S)$ for the joint cumulant of $g(\xi_i),i\in S$. The moment--cumulant identity gives the \emph{hard-core} partition function $Z=\sum_{\mathcal C}\prod_{S\in\mathcal C}w(S)$ over unordered pairwise disjoint nonempty supports and the empty family. For $v=|S|\ge2$ its activity is exactly
\[
 w(S)=\sum_{\tau\ {\rm tree\ on}\ S}\prod_{ij\in\tau}\Gamma_{ij}
 \int_{[0,1]^{v-1}}\mathbb E\prod_{i\in S} g^{(\deg_\tau i)}(\eta_i)\,du .
 \tag{A4}
\]
In the forest interpolation formula \cite[Theorems~II.1 and III.1]{AR}, let $S_{ij}(u)$ be the minimum parameter on the tree path between $i$ and $j$ (diagonal one); the covariances of $\eta$ are the original site blocks times $S_{ij}(u)$. This matrix is the integral of the component-equivalence matrices in thresholded forests and is therefore a correlation matrix. To prove (A4) for polynomials, the cumulant selects connected Wick pairings. Give the nonloop slot-pairs independent continuous uniform priorities. Mark their unique maximum spanning tree. Conditional on its priorities an omitted nonloop $ij$ must have priority below the minimum on its tree path, giving exactly $S_{ij}(u)$. Loops have factor one. Selecting the incident distinguished slots produces the derivatives at each site; tree neighbors distinguish the incident slots and there is no extra local factorial. Summing and integrating recovers each connected pairing once. For the entire $g$ and its derivatives use Taylor truncation: the absolute power-series majorants at each coordinate are bounded by $C_k e^{C|w|^2}$ at any fixed derivative order. Gaussian exponential integrability follows from the small operator norm for each finite system, uniformly in the weakening; this proves the limit including singular covariance cases.

Gaussian H\"older \cite[Theorem~1(i)]{CDP} applies to the absolute
derivatives with $p_i=3$ at each site. Indeed the real covariance
is at most $(3b/2)I$, while each diagonal site block is at least
$(b/2)I$, even after the forest weakening. Cauchy's estimate at radius $\sqrt{k}$, together with the third-order zero at zero for $g$, gives
\[
 |g^{(k)}(w)|\le C^{k+1}\sqrt{k!}\,|w|^{(3-k)_+}e^{C|w|^2}.
\]
For $k\le2$ divide by the known zero before applying Cauchy; for $k\ge3$ use $k!k^{-k/2}e^{Ck}\le C'^k\sqrt{k!}$. Gaussian absolute moments at a site give $\|g^{(k)}(\eta_i)\|_{p_i}\le C^{k+1}\sqrt{k!}\,\sigma^{(3-k)_+/2}$. On a tree $\sum_i(3-\deg_\tau i)_+\ge v+2$. Sum labels outward fixing a prescribed root, dropping distinctness for this absolute bound. The row sums cost $C_a^{v-1}$. By Pr\"ufer coding, the sum of $\prod_i\sqrt{k_i!}$ over labeled trees divided by $(v-1)!$ is at most $[\sum_{j\ge0}\sqrt{(j+1)!}/j!]^v$. Thus the rooted total for all $|S|=v$, even with weight $e^{2v}$, is at most $(C_a\sqrt{\sigma})^v\sigma$.

There is a complementary bound for fixed $v$. For $E$ paired edges the sum of slot/valence multiplicities before labels is at most
\[
 (2E-1)!!\,[x^{2E}]\left(\sum_{h\ge3}|[w^h]g(w)|x^h\right)^v
 \le (Cv)^{C(E+1)}
\]
by evaluation at $x=\sqrt{E/v}$ and the Gaussian-type series majorant. A rooted spanning tree of the pairing graph costs $C_a^{v-1}$; each of the other $q=E-v+1$ edges costs $C/d$. Always $q\ge2$ and $v\le2(q-1)$, including a singleton whose nonzero Wick degree must be even and at least four.

\paragraph{Finite, enumerable connected truncation.}
Fix an integer $h$ sufficiently large in terms of $a,m$. Discard supports with more than $8h$ sites using (A4), and on smaller supports discard diagrams with $q\ge h$ using the fixed-site bound and the geometric tail in $E$. The rooted absolute errors, including $e^{2v}$, are at most $C_{a,h}\ell^{C_h}d^{-h}$. The full rooted sum is $o(1)$: for example separate the fixed small supports through $16$ with bound $O_a(d^{-2})$ and the larger tail using (A4). If $\sum_{S\ni i}|w(S)|e^{2|S|}<1/10$, removing a site gives $|Z_U/Z_{U\setminus\{i\}}-1|<1/5$ by induction on $|U|$: group the configurations by the unique support containing $i$ and use the earlier site ratios along its other sites. In particular $Z$ is nonzero and $|\partial\log Z/\partial w(S)|=|Z_{\bar S}/Z|\le e^{|S|}$. Interpolate linearly between exact and truncated activities to bound their log difference by $O_{a,h}(n\ell^{C_h}d^{-h})$.

Next weight each remaining diagram by $u^q$. On $|u|\le d/C_{a,h}$ the rooted weighted sum is still small, by the fixed-site bound and $q<h$. Thus the log of the gas there is $O(n)$ by the same induction. Its terms with total degree in $u$ at least $h$ cost $O_{a,h}(n/d^h)$ at $u=1$. For every retained monomial the support-intersection graph is connected: on setting all other activity indeterminates to zero disconnected groups factor, and their mixed log coefficient vanishes. Repeated occurrences of the same support are counted as overlapping. Enumerate the finite set of slot pairings and site-equality patterns using ordinary Taylor expansion of $\log(1+y)$ to degree $h-1$. Remove inequalities among the surviving labels by partition-lattice M\"obius inversion. The result consists of connected sums with at most $3h$ factors $\Gamma_{ij}$, allowing loops. This is a finite rational construction, not a summation over actual vertex labels by the sampler.

Replace each propagator by its first $M=2h+5$ powers of $z\Omega$. The error matrix has max entry $O(C^M\sigma^{M-1}/d)$ and operator norm $O(C^M\sigma^{M+1})$. For an error edge not a bridge choose a spanning tree avoiding it and use the max entry; for a bridge separate the two rooted sides, whose entry suprema are $O_{a,h}(1)$, and use the operator norm between the two vectors. In either case the free-root factor is at most $2n$ and the total error is $O_{a,h}(n\ell^{C_h}/d^h)$. This is done \emph{after} label inequalities are removed. Expand each power into alternating bipartite paths of $B$ and its transpose and each $B=F-J$; new internal vertices are unrestricted. The determinant half-log has terms $z^{2k}\operatorname{tr}[(B^{\mathsf T}B)^k]/(2k)$ for $1\le k<h$, with tail $O_h(U\sigma^{2h-2})$. These are connected cycles. We have constructed $P_A$ with
\[
 \sup_{|z|\le3/2}|\log R_B(z)-P_A(z)|\le C_{a,h} n\ell^{C_h}/d^h .
 \tag{A5}
\]
One may slightly enlarge the fixed disk first when invoking Cauchy at its boundary. Taking a fixed integer $h>(m+5)/a$ large enough for the preceding
truncations makes this error $O(n^{-m-4})$, since the strict inequality
absorbs the fixed power of $\ell$.

\paragraph{The real Gamma tilt.}
For complex zero-sum $B$, $|r_k(B)|\le\|B\|^k r_k(I-J)$: write $k!r_k(B)=\langle u,B^{\otimes k}u\rangle$ for the indicator $u$ of ordered injective $k$-tuples and project on both sides by $(I-J)^{\otimes k}$. Also $\sum_k n^k r_k(I-J)y^k/(n)_k=\operatorname{per}(J+y(I-J))/\operatorname{per}J\le e^{Cny^2}$ for $0\le y\le1/2$: expanding $(1-y)J+yI$ gives $(1-y)^n\sum_{k=0}^n(ny/(1-y))^k/k!$. Hence the signed Gamma mass outside a fixed small band $I$ about one is exponentially small: for $k<cn$ use the Gamma$(n+1-k,n)$ tail after reweighting by $X^{-k}$; for $k\ge cn$ extract $2^{-cn}$ in the tensor bound at $2\|B\|$. Here $\|B\|=o(1)$ and $c>0$ can be chosen smaller than the bandwidth. On real $I$, $R_B(1/x)>0$ by (A3) and zero-freeness connected to $z=0$; the van der Waerden bound $\operatorname{per}F/\operatorname{per}J\ge1$
for doubly stochastic $F$ \cite[Fact~2.2]{DW} ensures the discarded absolute tail is negligible relatively. Replace $\log R_B(1/x)$ by $P_A(1/x)$ there.

Write $L(x)=P_A(1/x)$. The determinant's quadratic term is $U/(2x^2)$. Its higher terms have size $O(U\sigma^2)$ on a fixed larger band; the gas log is $O_a(n/d^2+n(C_a\sqrt{\sigma})^{17}\sigma)$. Consequently $L(x)=U/(2x^2)+E(x)$ with $\sup_I|E^{(j)}|\le C_{a,h}n\ell^{C_h}/d^2$, $j\le3$, by Cauchy on a smaller fixed band. For formal scalar $s$ let
\[
 t=\frac{sP_A'(1/(1-t))}{n(1-t)},\qquad
 \Phi(s)=n\{\log(1-t)+t\}+sP_A(1/(1-t)).
\]
On $|s|\le d/C_{a,h}$ this is a contraction on a fixed small disk in $t$, since $|P_A'|+|P_A''|=O_a(n/d)$ there. $\Phi$ is analytic and bounded by $O(n)$, so evaluating its degree-$(h-1)$ Taylor polynomial about zero at $s=1$ incurs error $O_{a,h}(n/d^h)$. The coefficients are obtained by Lagrange inversion or truncated rational power-series arithmetic: $\Phi'(s)=P_A(1/(1-t(s)))$ and, for $j\ge2$,
\[
 [s^j]\Phi=\frac{[y^{j-2}](P_A'(1/(1-y)))^j(1-y)^{-j-1}}{j(j-1)n^{j-1}} .
\]
Join $j$ connected graphs by $j-1$ constant $J$ edges, each joining named opposite-shore vertices of consecutive graphs, to implement $n^{1-j}$ exactly without identifying vertices. This constructs $\Psi_A$.

At $s=1$ put $x_* =1-t=1-U/n+O(\ell^{C_h}/d^2)$. Changing rate to $n/x_*$ gives correction, beyond $e^{\Phi(1)}$,
\[
 x_*\,\mathbb E[ e^{G(Y)}\mathbf1_{\{x_*Y\in I\}}],\quad
 Y\sim\operatorname{Gamma}(n+1,n),\quad
 G(Y)=L(x_*Y)-L(x_*)-x_*L'(x_*)(Y-1).
\]
Here $L'(x_*)=n(1-1/x_*)$. On the retained band $|G|\le C(n/d)(Y-1)^2$. Its mean there equals $\tfrac12 x_*^2 L''(x_*)(1/n+2/n^2)+O(1/(d\sqrt n))$ since the centered third absolute moment is $O(n^{-3/2})$. The log moment differs from its mean by $O(1/d^2)$, using $\mathbb E[(Y-1)^4 e^{C(n/d)(Y-1)^2}\mathbf1_{\{x_*Y\in I\}}]\le C/n^2$ from Gaussian tail bounds for the Gamma density \emph{on this band}. Tails of the ordinary moments are exponentially small. Thus $\log x_*=-U/n+O(\ell^{C_h}/d^2)$ and the curvature contributes $3U/(2n)+O(\ell^{C_h}/d^2+1/(d\sqrt n))$. This gives (A1), including the sign of its common correction. One cannot charge an unspecified graph-dependent $O(1/d)$ in a comparison of two path laws requiring $o(1)$ total error.

%% file: incidence-v2.tex
\section{Matching bias and uniform regular boards}
\label{sec:incidence}
For this section write $U_d$ for the uniform law on the $N_d$ simple
$d$-regular boards on the two prescribed labelled shores, $W(A)=\operatorname{per}A$,
$m_d=\mathbb E_{U_d}W$, and $\widehat U_d(A)=W(A)U_d(A)/m_d$ for the
perfect-matching-biased law. Write $t_d=\|U_d-\widehat U_d\|_{\rm TV}$
and $V_d=n!(d/n)^n$. We give the comparison used in
Section~\ref{sec:sharp} and prove the estimates that make its
total loss small.

\begin{proposition}\label{prop:inc-sum}
There is an absolute constant $C$ such that for each sufficiently
large fixed $c$,
\[
             \sum_{d=c+1}^n t_d\le C/c+o(1).
\]
\end{proposition}

\paragraph{Thinning a marked incidence.}
Counting incidences $(A,M)$ with $A$ a $d$-board and $M$ one of its
matchings gives $N_d m_d=N_{d-1}m_{n-d+1}$, by deleting $M$.
At $A$ choose a uniform matching $M$, put $T=A-M$, and retain the step
with probability
\[
 \min\{1,W(A)/m_d\}\min\{1,m_{n-d+1}/W(K_{n,n}-T)\}.
\]
Starting from any subprobability dominated by $U_d$, the first factor
discards mass at most $t_d$, and the surviving marked incidence is
dominated pointwise by the uniform incidence. Its $T$ marginal is
therefore bounded by $U_{d-1}(T)W(K_{n,n}-T)/m_{n-d+1}$.
The second factor discards at most $t_{n-d+1}$ and restores domination
by $U_{d-1}$. Each particular matching transition now has probability
at most $1/m_d$. To bound the total mass discarded, we split the degrees into three ranges. We will show that for fixed large $c$, with $D_0=\lfloor n^{1/10}\rfloor$ and
$R=\lceil\sqrt n\,\ell^{B_0}\rceil$ for a sufficiently large fixed $B_0$,
\[
 \sum_{c<d\le D_0}t_d\le C/c+o(1),\qquad
 \sum_{D_0<d<R}t_d=o(1),\qquad \sum_{R\le d\le n}t_d=o(1).
\]
The cutoff $D_0$ is internal to this incidence proof.
\paragraph{Sparse strip.}
For $c\le d\le D_0$, enumeration of simple bipartite boards with
prescribed sparse margins and forbidden cells gives
\begin{align}
 m_d&=n!d^{2n}\frac{((d-1)n)!}{(nd)!}
                      \exp[-1/2+O(d^3/n)],\notag\\[-1mm]
 t_d&\le C\{d^{-2}+d^{3/2}/\sqrt n+(nd)^{-1/4}\}.\label{eq:inc-sparse}
\end{align}
For details, in the formulas of Greenhill et al.\ \cite[Theorems~2.1--2.2]{GHIM}, let
$k_i,l_j\in\{d,d-1,d-2\}$, $s=\sum k_i=\sum l_j=\Theta(nd)$,
$S_2=\sum(k_i)_2$, $T_2=\sum(l_j)_2$, and
$F_X=\sum_{ij\in X} k_i l_j$ for a forbidden board $X$ of maximum
degree two. Their enumeration in this range reduces uniformly to
\[
 \frac{s!}{\prod k_i!\prod l_j!}
 \exp[-S_2T_2/(2s^2)-F_X/s+O(d^3/n)].
\]
Indeed $\max_i k_i+\max_j l_j=O(d)=o(s/\log s)$ and
$d^2=o(s^{2/3})$. Their forbidden parameter is $O(d^2)=o(s)$,
$F_X=O(nd^2)=o(s^{5/3})$, and $O(d^2)F_X=o(s^2)$.
In particular $F_X^2/s^3=O(d/n)$ and $d^2F_X/s^2=O(d^2/n)$,
both within the stated error.
For one compulsory matching apply the formula to its complement after
decrementing its endpoint degrees by one. For two specified matchings
with $j$ common edges set $s=n(d-2)+j$ and $u=(d-1)j/s$.
Directly $S_2/s=T_2/s=d-3+u$ and
$F_X/s=2(d-2)-(d-3)u$, giving a net exponential relative to the
unrestricted count of $\exp(-u^2/2+O(d^3/n))$. There are
$(n!)^2 h_{n-j}/j!$ pairs where $h_m$ is the fraction of derangements
of $m$ objects. Set $x=(d-1)^{-2}$, $s_0=n(d-2)$ and let $K$ have
mass $\binom{s_0+j}{j}(1-x)^{s_0+1}x^j$. Extracting the factorials
and using Stirling yields
\[
 \mathbb E_{U_d}(\operatorname{per}A)^2/m_d^2
 =(1-x)^{-1/2}(1+O(d^3/n))
 \mathbb E[\mathbf1_{K\le n}e h_{n-K}e^{-u(K)^2/2}].
\]
Here $\mathbb EK=n/d+O(1)$, $\operatorname{Var}K=O(n/d)$, $K>n/2$
has exponentially small probability, $u(n/d)=1/(d-1)$ and
$|u'|=O(1/n)$. The expectation is $e^{-x/2}+O(1/\sqrt{nd})$.
Since $(1-x)^{-1/2}e^{-x/2}=1+O(x^2)$, total variation is bounded
by half the coefficient of variation, as required. Stirling in the
first line gives
$\log(m_d/(L_d\sqrt{n/d}))=O(d^{-1}+d^3/n)$ also for $2\le d<c$:
only the one-mark enumeration is used there. At $d=1$, $m_1=L_1=1$.

\paragraph{Moderate strip.}
Take $D_0<d<R=\lceil\sqrt n\,\ell^{B_0}\rceil$, $B_0$ fixed sufficiently
large, and $p=d/n$, $\tau=1/(nd^{0.9})+d/n^2+p^3$.
We use the bipartite edge estimate of Liebenau--Wormald
\cite[preprint v1, Theorems~1.1 and~1.5]{LW} to show that for any
fixed embedded simple pattern $F$
with $h$ edges, degrees $h_v$, and $w(F)=\sum_v\binom{h_v}{2}$,
\[
 \Pr_{U_d}(F\subset A)
 =\frac{\prod_v(d)_{h_v}}{(nd)^h}\exp\{w(F)/n+O_F(\tau)\}.
 \tag{I1}\label{eq:inc-pins}
\]
Here we need only unrestricted margins. After a bounded number of
decrements the margins $s_i,t_j$ have common total $m=nd-O(1)$,
deviations $O_F(1)$ and variances $O_F(1/n)$. In the notation of
\href{https://arxiv.org/abs/2006.15797v1}{arXiv:2006.15797v1}
take $\phi=.51$. The density tends to zero, $d$ dominates every
fixed power of $\log n$, and the remaining growth condition on equal
shores reduces to $d^{-(3-5\phi)}=o(1)$. The resulting edge marginal is
\[
 q_{ij}=\frac{s_it_j}{m}
 \left(1+O_F\left(\frac1{nd}+\frac1{nd^{.96}}\right)\right).
\]
Deleting a present edge bijects the boards containing it with the
boards omitting it at the decremented margins. Thus for each edge $e$
the reduced count divided by the preceding count is exactly
$q_e^{\rm before}/(1-q_e^{\rm after})$. Multiply these ratios successively,
then multiply by the probability of avoiding $F$ in the final reduced
law. In that law any two fixed pins have probability
$p^2(1+O_F(1/d+p))$ and three cost $O_F(p^3)$ by the same ratios
and union bounds. Thus log avoidance is
$-\sum_{e\in F}q_e^{\rm final}-hp^2/2+O_F(p^3+p^2/d)$.
The inverse denominators cancel the quadratic term.
In $\sum(q_e^{\rm after}-q_e^{\rm final})$ each later shared endpoint
contributes $1/n$, giving $w(F)/n+O_F(\tau)$. In particular
disjoint patterns factor to relative $1+O_F(\tau)$.

For connected unicyclic $F$ let $Y_F=\operatorname{inj}(F,A)/d^h$.
Its mean is $1-w(F)/d+O_F(d^{-2}+n^{-1}+\tau)$ and its variance is
$O_F(\tau+(nd)^{-1}+d^{-4})$. Indeed disjoint placements use \eqref{eq:inc-pins};
shared vertices but no edges change the normalized weight by
$O_F(1/d)$ on an $O_F(1/n)$ fraction (merge the vertex falling
factorials). For $j\ge1$ shared edges on $u$ shared vertices the
joint bound is $O_F(n^{j-u}/d^j)$; either $u\ge j+1$, or the
common graph contains the cycle, hence $j\ge4$ and $u\ge j$.
The absolute mean deviation from $m_F=1-w(F)/d$ is summable $o(1)$
over this strip, since in particular $\sum\sqrt\tau=o(1)$.

For $\widehat U_d$, delete the distinguished matching to obtain a $(d-1)$-board
tilted by its number of \emph{complement} matchings, then add its
conditional uniform complement matching. The tilt density is at most
$2$ by Br\'egman/van der Waerden since $p\log n=o(1)$.
For fixed $j$ disjoint available pins the complement matching probability
is $n^{-j}(1+O_j(p+1/n))$: switching two matched rows gives $n-O(d)$
available switches out of a pin; the unique reverse insertion fails
only if a forbidden cross-edge is present, with probability $O(d/n)$
by the two-pin upper $O(n^{-2})$ (the same upper applies after deleting
a matched row and column). The part of $Y_F$ with no new edge is thus
within summable absolute-mean error of $1-[w(F)+h]/d$.
For one specified edge marked, let $Y_e$ be its contribution. Under
the untilted remainder the first two moments of $dY_e$ give
$\mathbb E(dY_e-1)^2=O_F(1/d+p)$. To see this, disjoint embeddings in
the second moment contribute at most $1+O_F(1/d+p)$ by \eqref{eq:inc-pins} and the
two-mark bound. An overlap on $u$ vertices, $j$ old edges and $k=0,1$
common marks costs $O_F(n^{j+k-u}/d^j)$: if cyclic, $j\ge3$, otherwise
$u\ge j+k+1$. The first moment is $1+O_F(1/d+p)$ by the one-mark
estimate and a conditional absence probability $1-O_F(p)$ on the marked
cell. The nonnegative squared-error bound survives the bounded tilt.
Hence each singleton mark adds $1/d$ with summable absolute-mean error
$O_F(d^{-1}\sqrt{1/d+p})$. Terms with two or more marks cost
$O_F(d^{-2})$. This proves the same $m_F$ centering under both laws.

Apply the finite connected-template expansion of the log rook polynomial
before its Gamma averaging, at a fixed order $s>30$ (enlarge the order
if necessary so $\sum n\ell^{O(s)}/d^s=o(1)$). In each template delete
the $j$ constant $J$ edges; if $h'$ components remain, $j\ge h'-1$.
Expand homomorphisms into collision partitions, retaining tree
homomorphism terms exactly ($nd^e$), and cyclic simple injections.
A single unicyclic injection is replaced by $m_F$ after normalizing
by its number of distinct edges; retain the original further powers
of $1/d$ for repeated edges. Rank at least two costs $O_F(1/n)$ in
absolute mean by \eqref{eq:inc-pins} or the planted-mark decomposition. With $w\ge2$
cyclic components the remaining tree factors supply at most $n^{1-w}$;
two normalized spanning unicyclic counts have bounded joint mean
by the overlap argument above, and each further one is at most $n/d$.
Thus these terms cost $O_F(1/n)$. Only finitely many templates are
involved. Let $P_0$ be the resulting deterministic polynomial and set
\[
 c_d=\log\mathbb E[\mathbf1_{X\in I}\exp P_0(1/X)],\qquad
 X\sim\operatorname{Gamma}(n+1,n),\quad I=[1-1/(2\ell),1+1/(2\ell)]
\]
(shape, rate). On healthy boards the finite polynomial $P_A$ approximates
the actual log rook polynomial on the inverse window. The discarded signed Gamma integral is $e^{-\Omega(n/\ell^2)}$ in
absolute value, negligible in log since $\operatorname{per}A/V_d\ge1$.
Indeed, in the tensor bound of Appendix~\ref{an:appendix}, split the
rook degrees at $k=n/(8\ell)$. At or below the split the reweighted
$\operatorname{Gamma}(n+1-k,n)$ law has mass $e^{-\Omega(n/\ell^2)}$
outside $I$. Above it, using $2\sigma$ in place of
$\sigma=\|A/d-J\|_{\rm op}$ gains a factor $2^{-n/(8\ell)}$.
The total majorant in either case is at most
$\exp(O(n\sigma^2))=\exp(o(n/\ell^2))$ since $d>D_0$.
Theorem~B of Tikhomirov and Youssef \cite{TY} for the directed
loops-allowed model gives the required centered singular bound with
arbitrarily high polynomial confidence under $U_d$; the planted
remainder density bound transfers it to $\widehat U_d$. Bad events have
polynomial log cost. Sandwiching the two positive integrals by
$\exp(\pm\sup_I|P_A(1/x)-P_0(1/x)|)$ gives
\[
 \sum_{D_0<d<R}(\mathbb E_{U_d}+\mathbb E_{\widehat U_d})
     |\log(\operatorname{per}A/V_d)-c_d|=o(1).\tag{I2}\label{eq:inc-common}
\]
This log argument does not require positive exponential moment control
of the error on the exceptional boards.

\paragraph{Dense strip.}
For $R\le d\le n$ let $z=d(d-1)/(n-1)$,
$c_{ij}=|N(i)\cap N(j)|$,
$W=\sum_{i<j}(c_{ij}-z)^2$, and put
\[
 w_*=(n/2)(d-z)(d-1)(1-(d-1)/(n-2)).
\]
In this strip we use the stronger spectral event
$\|A-dJ\|_{\rm op}\le C\sqrt d$. Under $U_d$ it holds with any
prescribed polynomial failure bound, choosing $C$ accordingly.
Apply \cite[Theorem~B]{TY} up to $n/2$ and to the complement above
$n/2$, using the deterministic bound $n-d$ if $n-d<n^{1/10}$.

The event has the same guarantee under $U_d$ conditioned on any fixed
perfect matching. Indeed, mixing these conditional laws over a uniform
matching gives $\widehat U_d$. For $d\ge n/2$ its density relative to
$U_d$ is at most $n^{O(1)}$ by Br\'egman and van der Waerden.
For $d<n/2$ apply this comparison to the complement of the remainder
after deleting the matching. This complement has degree $n-d+1$. Reinstating the
permutation changes the centered norm by at most one. Choose the
initial failure exponent large enough to absorb these polynomial
losses. Since column permutations preserve the centered norm, every
fixed matching gives exactly the same failure probability as the mixture.

Under $U_d$ or $U_d$ conditional on a fixed planted matching, resplit
the exclusive columns of a uniformly chosen row pair into equal halves
(subject to the at most two exclusive pins). This gives an exchangeable
pair $W,W'$. Let $2t$ be the exclusive-set size, $b_k$ its overlap
with row $k$, $D_k=c_{ik}-c_{jk}$. Then
$W'-W=\sum_{k\ne i,j}((D_k')^2-D_k^2)/2$; the subtracted half
averaged over pairs is $2W/n$. Unpinned,
$\mathbb E[(D'_k)^2]=b_k(2t-b_k)/(2t-1)$. Its sum differs from
$2t(d-1)(1-(d-1)/(n-2))$ by $O(d)$ on the good spectral event:
the squared deviations of the $b_k$ from their mean total $O(dt)$
by applying the centered board to the exclusive-set indicator.

Suppose $r\le2$ exclusive columns are forced, $r_L$ of them to row $i$.
Let $r_k$ count how many of these $r$ columns belong to $N(k)$. For $t>2$
put $M=2t-r$, $h=t-r_L$ and $b'=b_k-r_k$. Row $i$ receives a
uniform $h$-subset of the $M$ remaining columns. The conditional
variance of $D'_k$ is therefore
\[
 \frac{b'(M-b')}{M-1}\frac{4h(M-h)}{M^2}.
\]
The first factor changes from its unpinned value by
$O(r_k+b_k^2/t^2)$ and the second is $1+O(t^{-2})$.
The conditional mean has magnitude at most $r_k+O(b_k/t)$.
Thus the second moment changes by $O(r_k+b_k/t)$, totaling $O(d)$
since $\sum_k r_k=r(d-1)$ and $\sum_k b_k=2t(d-1)$ over $k\ne i,j$.
For $t\le2$ use $(D'_k)^2\le4b_k$ directly.

Averaging $t=d-c_{ij}$ over row pairs gives $d-z$, so the drift is
$-2(W-w_*)/n+O(d)$. When both endpoints satisfy the stronger spectral
bound, $|W'-W|=O(d^2)$ by applying the centered board to the
difference of the two neighborhood indicators. Both endpoints have the
same law by exchangeability. Their exceptional contributions are
negligible since $W,W'$ and $w_*$ are polynomially bounded.
The identity
$-\mathbb E[(W-w_*)(W'-W)]=\mathbb E[(W'-W)^2]/2$
now yields $\mathbb E|W-w_*|=O(nd+\sqrt{n}\,d^2)$ under both laws.

The quartic signed log rook expansion has only one graph-dependent
term on the Gamma window, namely $x^{-4}W/(2d^4)$. Indeed, with
$B_A=A/d-J$, the trace quartic equals
$[nd^2+2W+n(n-1)z^2]/d^4-1$. By the quartic expansion derived before
the comparison of row-pair means in the proof of Lemma~\ref{lem:high-scalar}, the remainder is
$O(n\ell^{C_0}/d^3+n^{-10})$ on the spectral event.
Replacing $W$ by $w_*$ in the truncated positive integral therefore
costs $O(n\ell^{C_0}/d^3+\sqrt n/d^2+n^{-10})$ in mean absolute
log error, increasing $C_0$ to at least two if needed. This gives
\eqref{eq:inc-common} also over $R\le d\le n$ with summed bound
$O(\ell^{C_0-2B_0}+\ell^{-B_0})+o(1)=o(1)$ for $B_0>C_0$.

\paragraph{From the three strips to total variation.}
Write $h=\log(W(A)/V_d)$ and $M_d=\log(m_d/V_d)$.
Relative entropy in both directions gives
$\mathbb E_{U_d}h\le M_d\le\mathbb E_{\widehat U_d}h$.
Since $|e^x-1|\le(1+e^x)|x|$,
$2t_d\le(\mathbb E_{U_d}+\mathbb E_{\widehat U_d})|h-M_d|$.
The common centers in \eqref{eq:inc-common} thus prove the two upper-strip
claims; \eqref{eq:inc-sparse} proves the first since
$\sum_{d\le D_0}d^{3/2}/\sqrt n=O(n^{-1/4})$ and
$\sum_{d\le D_0}(nd)^{-1/4}=O(n^{-7/40})$.
This proves Proposition~\ref{prop:inc-sum}.

%% file: paper.bbl
\begin{thebibliography}{99}
\bibitem{KKMP}
L. Kopfov\'a, M. Kwan, R. Montgomery and K. Petrova,
Asymptotic probabilities in random Latin squares,
\href{https://arxiv.org/abs/2611.24564v2}{arXiv:2611.24564v2} (2026).
\bibitem{ADRS}
Y. Alimohammadi, P. Diaconis, M. Roghani and A. Saberi,
Sequential importance sampling for estimating expectations over
the space of perfect matchings,
\href{https://arxiv.org/abs/2107.00850v2}{arXiv:2107.00850v2} (2022).
\bibitem{Mejia}
D. S. Mejia, The $1/n$ correction for Latin rectangles with a linear number of rows and a decoupling criterion for Latin squares,
\href{https://doi.org/10.5281/zenodo.24620696}{Zenodo, v1} (2026).
\bibitem{JM}
M.~T. Jacobson and P. Matthews,
Generating uniformly distributed random Latin squares,
\emph{J. Combin. Des.} \textbf{4} (1996), 405--437.
\bibitem{JSV}
M. Jerrum, A. Sinclair and E. Vigoda,
\href{https://www.math.cmu.edu/~af1p/Teaching/Markov_Chain_Mixing/Papers/permanent.pdf}{A polynomial-time approximation algorithm for the permanent of a matrix with nonnegative entries},
\emph{J. ACM} \textbf{51} (2004), 671--697.
\bibitem{BSVV}
I. Bez\'akov\'a, D. \v Stefankovi\v c, V. V. Vazirani and E. Vigoda,
\href{https://www.cs.rit.edu/~ib/Papers/BezakovaStefankovicVaziraniVigodaSICOMP08.pdf}{Accelerating simulated annealing for the permanent and combinatorial counting problems},
\emph{SIAM J. Comput.} \textbf{37} (2008), 1429--1454.
\bibitem{CVY}
X. Chen, E. Vigoda and X. Yang,
Faster FPRAS for the permanent via restricted Poincar\'e inequalities and coupled flows,
\href{https://arxiv.org/abs/2608.26599v1}{arXiv:2608.26599v1} (2026).
\bibitem{CGVY}
X. Chen, H. Guo, E. Vigoda and X. Yang,
An $\widetilde O(n^3)$-time FPRAS for the permanent,
\href{https://arxiv.org/abs/2609.20717v2}{arXiv:2609.20717v2} (2026).
\bibitem{HuberPM}
M. Huber, Exact sampling from perfect matchings of dense nearly regular bipartite graphs,
\href{https://arxiv.org/abs/math/0310059v1}{arXiv:math/0310059v1} (2003).
\bibitem{GLMP}
A. G\"obel, J. Liu, P. Manurangsi and M. Pappik,
Perfect sampling from rapidly mixing Markov chains, Theorem~2,
\href{https://arxiv.org/abs/2410.00882v2}{arXiv:2410.00882v2} (2024).
\bibitem{Gurvits}
L. Gurvits, Van der Waerden/Schrijver--Valiant like conjectures and stable
(homogeneous) polynomials: one theorem for all,
\emph{Electron. J. Combin.} \textbf{15} (2008), R66.
See \href{https://arxiv.org/abs/0711.3496v2}{arXiv:0711.3496v2},
Corollary~2.7(b), (16).
\bibitem{LS}
M. Laurent and A. Schrijver, On Leonid Gurvits's proof for permanents,
\emph{Amer. Math. Monthly} \textbf{117} (2010), 903--911, esp.\ (6).
\href{https://doi.org/10.4169/000298910X523380}{doi:10.4169/000298910X523380}.
\bibitem{DW}
A. Divoux and S. Wang, The maximum number of Hamiltonian cycles in
tournaments, Section~3, \href{https://arxiv.org/abs/2610.23755v1}{arXiv:2610.23755v1} (2026).
\bibitem{GHIM}
C. Greenhill, M. Hasheminezhad, I. Iliffe and B.~D. McKay,
Asymptotic enumeration of constrained bipartite, directed and oriented graphs
by degree sequence, Theorems~2.1--2.2,
\href{https://arxiv.org/abs/2601.04822v1}{arXiv:2601.04822v1} (2026).
\bibitem{LW}
A. Liebenau and N. Wormald, Asymptotic enumeration of digraphs and bipartite graphs
by degree sequence, \emph{Random Structures Algorithms} (2023).
\href{https://doi.org/10.1002/rsa.21105}{doi:10.1002/rsa.21105}.
See \href{https://arxiv.org/abs/2006.15797v1}{arXiv:2006.15797v1},
Theorems~1.1 and~1.5 (bipartite case).
\bibitem{Huber}
M. Huber, Nearly optimal Bernoulli factories for linear functions,
\emph{Combin. Probab. Comput.} \textbf{25} (2016), 577--591.
See \href{https://arxiv.org/abs/1308.1562v2}{arXiv:1308.1562v2},
Sections~2.2--2.3, Lemmas~1--2.
\bibitem{Tropp}
J.~A. Tropp, User-friendly tail bounds for sums of random matrices,
\emph{Found. Comput. Math.} \textbf{12} (2012), 389--434,
Theorem~7.1 and Remark~7.3 (matrix Azuma and rectangular dilation).
\href{https://doi.org/10.1007/s10208-011-9099-z}{doi:10.1007/s10208-011-9099-z}.
\bibitem{AR}
A. Abdesselam and V. Rivasseau, Trees, forests and jungles: a botanical garden for cluster expansions,
\emph{Lecture Notes in Physics} \textbf{446} (1995).
\href{https://arxiv.org/abs/hep-th/9409094}{arXiv:hep-th/9409094}.
\bibitem{CDP}
W.-K. Chen, N. Dafnis and G. Paouris, Improved H\"older and reverse H\"older inequalities for Gaussian random vectors,
\emph{Adv. Math.} \textbf{280} (2015), Theorem~1.
\href{https://arxiv.org/abs/1306.2410}{arXiv:1306.2410}.

\bibitem{DeSalvo}
S. DeSalvo, Exact sampling algorithms for Latin squares and Sudoku matrices
via probabilistic divide-and-conquer, \href{https://arxiv.org/abs/1502.00235v2}{arXiv:1502.00235v2} (2016).
\bibitem{CM}
E.~R. Canfield and B.~D. McKay, Asymptotic enumeration of dense
$0$--$1$ matrices with equal row sums and equal column sums,
\emph{Electron. J. Combin.} \textbf{12} (2005), R29.
\href{https://doi.org/10.37236/1926}{doi:10.37236/1926}.
\bibitem{TY}
K. Tikhomirov and P. Youssef, The spectral gap of dense random regular graphs,
\emph{Ann. Probab.} \textbf{47} (2019), 362--419;
\href{https://arxiv.org/abs/1610.01765v2}{arXiv:1610.01765v2}.
\bibitem{GKW}
C. Greenhill, J.~H. Kim and N.~C. Wormald, Hamiltonian decompositions of random bipartite regular graphs, proof of Corollary~1.1, equation~(1), \href{https://users.monash.edu.au/~nwormald/papers/hambip.pdf}{author's paper}.
\end{thebibliography}
